\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[a4paper,textwidth=6.8in,textheight=9in,headheight=14pt,
            headsep=.50in,footskip=11mm,centering]{geometry}
\usepackage[nopatch=footnote,expansion=false]{microtype}
\usepackage{needspace}
\usepackage{tikz}
\usepackage[unicode]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Stable minimal hypersurfaces with screw symmetry (expanded edition)},
  bookmarksdepth=2,
  pdfsubject={A sharp Bernstein theorem in hypersurface dimension seven},
  pdfkeywords={stable minimal hypersurfaces, screw motions, Bernstein problem, volume growth}}

\numberwithin{equation}{section}
\newtheorem{mainresult}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\seeitem}[2]{\hyperref[#2]{\textbf{#1~\ref*{#2}}}}
\definecolor{ink}{RGB}{24,79,93}
\newcommand{\proofpart}[1]{\par\needspace{3\baselineskip}\noindent\textbf{#1}\enspace\ignorespaces}
\allowdisplaybreaks
\title[Stable minimal hypersurfaces with screw symmetry]
{Stable minimal hypersurfaces with screw symmetry}

\author[M. Zhao]{Mingfeng Zhao}
\address{School of Mathematics, Southwestern University of Finance
	and Economics, Chengdu, China.}
\email{mingfengzhao@swufe.edu.cn}

\date{}

\begin{document}

\begin{abstract}
In this paper, we study the rigidity of stable minimal hypersurfaces in
Euclidean space which are invariant under a one-parameter group of screw
motions with nonzero pitch. We prove that every connected, properly embedded
stable minimal hypersurface in $\mathbb{R}^8$ without boundary and with
such a symmetry is a hyperplane. Moreover, for each $n\geq8$ and any prescribed screw motion
of the above form, we construct a nonflat, properly embedded stable minimal
hypersurface in $\mathbb{R}^{n+1}$ with Euclidean volume growth.
\end{abstract}

\maketitle

\section{Introduction}\label{sec-intro}

In this paper, we are concerned with the following question. Under what
conditions does the invariance of a stable minimal hypersurface under a
one-parameter group of screw motions imply that the hypersurface is a
hyperplane? Throughout this paper, $n$ denotes the dimension of the
hypersurface.

Let $X:M^n\longrightarrow\mathbb{R}^{n+1}$ be a two-sided minimal immersion.
We denote by $A$ and $d\mu$ the second fundamental form and the volume
element of $M$, respectively. Recall that $M$ is stable if
\begin{align}\label{eq-stability}
    Q_M(\varphi):=\int_M\bigl(|\nabla_M\varphi|^2-|A|^2\varphi^2\bigr)\,d\mu
    \geq0\qquad\textnormal{for every }\varphi\in C_c^\infty(M).
\end{align}
Here the integral is taken over the domain of the immersion. We use the
convention $\Delta=\operatorname{div}\nabla$.

The stable Bernstein problem is to determine the dimensions in which every
complete two-sided stable minimal hypersurface without boundary in Euclidean
space is a hyperplane. For $n=2$, this was proved independently by
do Carmo and Peng~\cite{dCP}, Fischer-Colbrie and Schoen~\cite{FCS}, and
Pogorelov~\cite{Pog}. In higher dimensions, an important role is played
by the identity of Simons~\cite{Sim} relating $\Delta|A|^2$,
$|\nabla A|^2$ and $|A|^4$. Under the assumption of Euclidean volume
growth, Schoen, Simon and Yau~\cite{SSY} established the result for
$n\leq5$. For $n=6$, Schoen and Simon~\cite{SS} treated the embedded
case under an area bound.

Without any growth assumption, the result was established by Chodosh
and Li~\cite{CL} for $n=3$, Chodosh, Li, Minter and Stryker~\cite{CLMS}
for $n=4$, Mazet~\cite{Maz} for $n=5$, and Hong, Li and
Wang~\cite[Theorem~1.1 and Corollary~1.2]{HLW} for $n=6$.
On the other hand, Bombieri, De Giorgi and Giusti~\cite{BDG} proved that
the Simons cone
\begin{align*}
    \{(x,y)\in\mathbb{R}^4\times\mathbb{R}^4:|x|=|y|\}
\end{align*}
is area minimizing. By the result of Hardt and Simon~\cite{HS}, there
exist smooth nonflat area minimizing hypersurfaces on both sides of this
cone. Hence the conclusion of the stable Bernstein theorem fails in
general when $n=7$. It is therefore of interest to determine whether
the conclusion still holds in this dimension under an additional
symmetry assumption.

\subsection{Screw motions and the main results}

We first introduce some notation. A screw motion consists of a translation
along a fixed direction and a rotation in its orthogonal complement.
Since the pitch is nonzero, we can take the amount of translation as
the parameter of the group.

\begin{definition}[Screw motions and stable screw immersions]\label{def-screw}
Let $2\leq k\leq n$ be even. Fix an invertible skew-symmetric map
$\Omega:\mathbb{R}^k\to\mathbb{R}^k$. In the splitting
\begin{align*}
    \mathbb{R}^{n+1}=\mathbb{R}^{n-k}_y\times\mathbb{R}_z\times\mathbb{R}^k_W
\end{align*}
we use the one-parameter group
\begin{align}\label{eq-action}
    \mathscr S_\tau(y,z,W)=(y,z+\tau,e^{\tau\Omega}W),
    \qquad \tau\in\mathbb{R}.
\end{align}
We put
\begin{align*}
    Z=\partial_z,\qquad K=Z+\Omega W,\qquad
    r=|W|,\qquad \mathcal U=\{r>0\}.
\end{align*}
Thus $K$ generates the group and $r$ is the distance to the
rotation axis $\{W=0\}$. We use the same letter $r$ for its
restriction to a hypersurface.

A \emph{stable screw immersion} is a smooth two-sided minimal immersion
$X:M^n\to\mathbb{R}^{n+1}$ that satisfies \eqref{eq-stability} and
\begin{align*}
    K(X(p))\in dX_p(T_pM)\quad\textnormal{for all }p\in M.
\end{align*}
We require $M$ to be connected, complete and without boundary.
\end{definition}

In particular, when $k=2$, by identifying $\mathbb{R}^2$ with
$\mathbb{C}$ and taking $\tau=at$, $\Omega W=iW/a$, $a\ne0$,
we obtain the usual screw motion
\[
 (y,z,W)\longmapsto(y,z+at,e^{it}W).
\]
In general, by an orthogonal change of coordinates, we can write
$\Omega$ as a block diagonal matrix with blocks of the form
\[
 \omega_i\begin{pmatrix}0&-1\\1&0\end{pmatrix},
 \qquad \omega_i>0,\quad i=1,\ldots,k/2 .
\]
Thus the angle of rotation in the $i$-th plane is $\omega_i\tau$.
If, for instance, $\omega_1/\omega_2$ is irrational, the rotations
have no common nonzero period. Indeed, the existence of such a period
$\tau$ would imply that $\omega_i\tau=2\pi l_i$, $i=1,2$, for
some nonzero integers $l_1,l_2$, which gives
$\omega_1/\omega_2=l_1/l_2$, a contradiction. Denoting the smallest
and largest speeds by $\omega_{\min}$ and $\omega_{\max}$, respectively,
we have
\begin{align*}
    \omega_{\min}r\leq|\Omega W|\leq\omega_{\max}r,\qquad
    |K|^2=1+|\Omega W|^2.
\end{align*}

Our main result is the following theorem.

\begin{mainresult}[Embedded rigidity]\label{thm-screw-flat}
Let $M^7\subset\mathbb{R}^8$ be a connected, smooth, properly embedded
stable minimal hypersurface without boundary. Suppose that
$\mathscr S_\tau M=M$ for every $\tau\in\mathbb{R}$, where
$k\in\{2,4,6\}$ in \eqref{eq-action}. Then
\begin{align*}
    M=\{(y,z,W):v\cdot y=c\}
    \quad\textnormal{for some }v\in\mathbb{S}^{6-k},\quad c\in\mathbb{R}.
\end{align*}
\end{mainresult}

Let $B_R^M(p)$ and $B_R^{\mathbb{R}^{n+1}}(p)$ denote the intrinsic
and Euclidean balls of radius $R$ centered at $p$, respectively,
and let $\omega_n$ denote the volume of the unit ball in
$\mathbb{R}^n$. As an immediate consequence of
\seeitem{Theorem}{thm-screw-flat}, we have
\begin{align*}
    |B_R^M(p)|=\mathcal H^7(M\cap B_R^{\mathbb{R}^8}(p))=\omega_7R^7
    \qquad\textnormal{for all }p\in M,\ R>0.
\end{align*}
We remark that no a priori estimate on either of the above volumes
is required in \seeitem{Theorem}{thm-screw-flat}.

The following result shows that the dimension restriction in
\seeitem{Theorem}{thm-screw-flat} is optimal.

\begin{proposition}[Sharpness]\label{prp-sharp}
Let $n\geq8$. Fix any $k$ and $\Omega$ as in \eqref{eq-action}.
There is a nonflat, smooth, properly embedded stable minimal hypersurface
$M^n\subset\mathbb{R}^{n+1}$ invariant under every $\mathscr S_\tau$.
It is connected, two-sided and without boundary. Both its intrinsic
and extrinsic volumes have Euclidean growth.
\end{proposition}

The examples in \seeitem{Proposition}{prp-sharp} are products of a
seven-dimensional area minimizing hypersurface and $\mathbb R^{n-7}$.
They are invariant under the rotations and the axial translations
separately.

\subsection{Volume growth and the assumption of embeddedness}

In connection with the stable Bernstein problem,
Chodosh~\cite[Open Question~5]{Chodosh} asked whether every complete
two-sided stable minimal immersion has Euclidean volume growth. For
any two points $p,q\in M$ and any piecewise smooth curve $\gamma$
joining $p$ to $q$, we have
\begin{align*}
    |X(q)-X(p)|\leq\int|(X\circ\gamma)'|
    =\int|\gamma'|_g.
\end{align*}
Taking the infimum over all such curves, we obtain
$|X(q)-X(p)|\leq d_M(p,q)$. Consequently,
\begin{align*}
    X(B_R^M(p))\subset B_R^{\mathbb{R}^{n+1}}(X(p)).
\end{align*}
The reverse inclusion, even after intersecting the ball on the right
with $X(M)$, need not hold, since two points on different sheets may
have small Euclidean distance and large intrinsic distance.

For $n\geq7$, Zhao~\cite[Theorem~1.1]{Zhao} gave a negative answer
to the above question of Chodosh by constructing proper stable minimal
immersions for which both volumes grow like $R^{n+1}$. In dimension
seven, the immersion in~\cite[Section~1.3]{Zhao} has the form
\begin{align*}
    (y,s,\theta)\longmapsto
    \bigl(y,s+a\theta,F(y,s)e^{i\theta}\bigr),\qquad y\in\mathbb{R}^5.
\end{align*}
\phantomsection\label{calc-1}%
Here $a>0$ and increasing $\theta$ by $t$ translates the axial
coordinate by $at$ and rotates the last two coordinates by $t$.
Thus the image has the symmetry in \eqref{eq-action} with $k=2$.
However, by~\cite[Theorem~1.1(b)]{Zhao} there are double points,
and at every double point the two sheets intersect transversely.
This shows why the assumption of embeddedness in
\seeitem{Theorem}{thm-screw-flat} is essential.

In higher codimension, Tsai, Tsui, Wan and Wang~\cite[Theorem~1.1]{TTWW}
proved stability of certain embedded helicoids. Their stable examples
have dimension $\ell+1$ in $\mathbb{R}^{2\ell+1}$, with $\ell\geq3$.
In the present paper, we consider only the case of hypersurfaces.

\subsection{Outline of the argument}

For a sequence $R_j\to\infty$, an upper bound on
$R_j^{-7}\mathcal H^7(M\cap B_{2R_j}^{\mathbb R^8}(0))$ would give
a uniform local area bound for the dilations $R_j^{-1}M$ in $B_2(0)$.
In the absence of such a bound, we study the immersions on pointed
domains of the parameter manifolds. This retains the distinction
between different sheets of the limit.

If $\nu$ is a local unit normal, the invariance
of $M$ under $\mathscr S_\tau$ implies that
\begin{align*}
    \langle\nu,Z\rangle=-\langle\nu,\Omega W\rangle.
\end{align*}
After a dilation by $R_j^{-1}$, the corresponding tangent vector
field is $R_j^{-1}Z+\Omega W$ in the new coordinates. Hence the
limiting immersion is tangent to the rotation field $\Omega W$.
It remains to determine the effect of translation in the $Z$ direction.

There are two further difficulties even if we know that the limiting
immersion is flat. First, the immersion may be a multiple covering of
a hyperplane with the rotation axis removed. Secondly, the domains
on which the immersions converge may omit a portion of the intrinsic
ball of positive volume. We shall deal with these two difficulties
separately in \textbf{Sections~\ref{sec-cover} and~\ref{sec-volume}}.

\subsection{Some preliminary identities}\label{sec-identities}

We recall the identities used below and fix our sign conventions. Let
$e_1,\ldots,e_n$ be a local orthonormal frame on $M$ such that
$\nabla_{e_i}e_j=0$ at the point under consideration. Such a frame
can be obtained by parallel translation along radial geodesics.
In the following computations we first take covariant derivatives
and then evaluate the resulting expressions at this point.

We denote by $D$ the Euclidean connection and write
$\nabla_i=\nabla_{e_i}$. Identifying the tangent vectors with their
images under $dX$ and using the summation convention, we have
\begin{align*}
    S=A_{ij}A_{ij},\quad (A^2)_{ij}=A_{ik}A_{kj},\quad
    A:H=A_{ij}H_{ij},\quad |Av|^2=(A^2)_{ij}v_i v_j.
\end{align*}
We use $A$ both as a symmetric bilinear form and as the associated
self-adjoint linear map. In an orthonormal frame their matrices agree.

Let $A_{ij}=\langle D_i e_j,\nu\rangle$. Decomposing $D_i e_j$
into its tangential and normal components gives the Gauss formula.
Moreover, differentiating $\langle\nu,e_j\rangle=0$ and
$\langle\nu,\nu\rangle=1$ gives the Weingarten formula. Thus we have
\begin{align*}
    D_i e_j=\nabla_i e_j+A_{ij}\nu,\qquad D_i\nu=-A_{ij}e_j.
\end{align*}
Thus the vector-valued covariant Hessian of $X$ is $A_{ij}\nu$.
Its trace is $\Delta X=(\operatorname{tr}A)\nu$, which vanishes
by minimality. More generally, for an ambient smooth function $\Phi$,
the chain rule gives
\begin{align*}
    \nabla^2_{ij}(\Phi\circ X)
    =D^2\Phi(e_i,e_j)+\langle D\Phi,\nu\rangle A_{ij}.
\end{align*}
For a constant vector $a$, take $\Phi(x)=a\cdot x$. Then
$\nabla(a\cdot X)=a^\top=a-\langle a,\nu\rangle\nu$ and
$\Delta(a\cdot X)=0$.

\phantomsection\label{calc-2}%
For the normal variation with initial velocity $\varphi\nu$,
$\varphi\in C_c^\infty(M)$, the second variation formula
\cite[Theorem~23.4]{Chodosh} gives
\begin{align*}
    \delta^2\operatorname{Area}(\varphi\nu)
       =\int_M\big(|\nabla\varphi|^2-
         (S+\operatorname{Ric}_{\mathbb R^{n+1}}(\nu,\nu))\varphi^2\big)
       =Q_M(\varphi).
\end{align*}
Here the ambient Ricci tensor vanishes. The intrinsic Ricci tensor
which occurs in the Bochner formula below is in general nonzero.

\phantomsection\label{calc-3}For the curvature tensor we use the convention
\begin{align*}
    R(U,V)T=\nabla_U\nabla_V T-\nabla_V\nabla_U T-\nabla_{[U,V]}T,\qquad
    R_{ijk\ell}=\langle R(e_i,e_j)e_k,e_\ell\rangle.
\end{align*}
With this convention the Gauss and Codazzi equations read
\begin{align*}
    R_{ijk\ell}=A_{jk}A_{i\ell}-A_{ik}A_{j\ell},
    \qquad \nabla_i A_{jk}=\nabla_j A_{ik}.
\end{align*}
Since $A$ is symmetric, $\nabla A$ is symmetric in all three
indices. Taking traces and using $\operatorname{tr}A=0$ gives
\begin{align*}
    \operatorname{Ric}_{jk}=\sum_i R_{ijki}
      =(\operatorname{tr}A)A_{jk}-(A^2)_{jk}=-(A^2)_{jk},
    \qquad
    \sum_i\nabla_i A_{ij}=\nabla_j\operatorname{tr}A=0.
\end{align*}

Differentiating $D_i\nu=-A_{ij}e_j$ once more, summing over $i$
and applying the last identity, we have
\begin{align*}
    \Delta\nu=-(\nabla_i A_{ij})e_j-A_{ij}A_{ij}\nu=-S\nu.
\end{align*}
Hence, for any constant vector $a\in\mathbb{R}^{n+1}$, we obtain
\[
    (\Delta+S)\langle a,\nu\rangle=0.
\]
We will apply this Jacobi equation with $a=Z$ in
\textbf{Section~\ref{sec-translates}}.

\phantomsection\label{calc-4}%
We use Simons' identity~\cite{Sim} in the scalar form
\cite[equation~(4.3)]{HLW} and the Bochner formula for a smooth
function $b$. With the above sign convention they read
\begin{align*}
    \tfrac12\Delta S&=|\nabla A|^2-S^2,\\
    \tfrac12\Delta|\nabla b|^2
       &=|\nabla^2 b|^2+\langle\nabla b,\nabla\Delta b\rangle
          -|A\nabla b|^2.
\end{align*}
Let $\delta$ be the formal adjoint of $d$ and let $\Delta$ on
tensors denote the trace of the second covariant derivative. For a
one-form $\alpha$, the Weitzenb\"ock formula
\cite[Theorem~1.1]{Petersen} gives
\begin{align*}
    (d\delta+\delta d)\alpha=-\Delta\alpha+
      \operatorname{Ric}(\alpha^\sharp,\cdot)
      =-\Delta\alpha-A^2(\alpha^\sharp,\cdot).
\end{align*}
Consequently, if $\alpha$ has compact support, pairing with $\alpha$
and integrating gives
\begin{align*}
    \int_M (|d\alpha|^2+|\delta\alpha|^2)
       =\int_M (|\nabla\alpha|^2-|A\alpha^\sharp|^2).
\end{align*}
In \seeitem{Lemma}{lem-forms} we shall use stability to control the
last term.

This paper is organized as follows. In
\textbf{Sections~\ref{sec-potentials}--\ref{sec-factor}}, we establish a weighted
estimate for the solutions of a Poisson equation and apply it to
six-dimensional factors which may be incomplete along the rotation
axis. In \textbf{Section~\ref{sec-geometry}}, we derive curvature estimates
and study the convergence of the rescaled immersions. In
\textbf{Section~\ref{sec-translates}}, by comparing the limiting immersion
with its axial translates, we show that a nonflat limit gives rise
to a transverse intersection. In \textbf{Section~\ref{sec-cover}}, we exclude
nontrivial coverings by means of an $L^2$ estimate for the Hessian.
In \textbf{Section~\ref{sec-volume}}, we estimate the energy required to
separate two subsets of an intrinsic ball and determine the volume
of the entire ball. Finally, we give the proofs of
\seeitem{Theorem}{thm-screw-flat} and \seeitem{Proposition}{prp-sharp}
in \textbf{Sections~\ref{sec-rigidity} and~\ref{sec-sharp}}, respectively.
An \hyperref[calc-index]{index of the computations} is included at
the end of the paper.

	\smallskip
\noindent\textbf{Declaration of AI usage.}
ChatGPT 6.3 Astra was used to help explore the proof.
ChatGPT also helped combine the arguments and edit the exposition.
The author takes full responsibility for the contents of the paper.

\section{A weighted curvature estimate for the Poisson equation}\label{sec-potentials}

In this section we establish a weighted curvature estimate for complete stable
minimal hypersurfaces of dimension seven. Let $G$ be the solution of
$-\Delta G=h$ defined below. We are going to show that, for $p>1$
sufficiently close to $1$, the integral of $G^p|A|^4$ can be estimated
in terms of $h$ and $G$, with a constant independent of the hypersurface.
In \textbf{Section~\ref{sec-axis}} we will apply this fact first to the limiting
immersions off the rotation axis and then to their six-dimensional factors.

Throughout this section we take $\Delta=\operatorname{div}\nabla$. We use
scalar functions in the stability inequality and integrate with respect
to the induced volume on the parameter manifold.

\Needspace{6\baselineskip}
\begin{definition}[Energy potentials]\label{def-poisson}
Let $L^n$ be a smooth minimal immersion without boundary in Euclidean space, with
$n\geq3$. Let $\mathcal D(L)$ be the Hilbert completion of $C_c^\infty(L)$ in the
norm $\|\nabla u\|_2$. Put $2^*=2n/(n-2)$. For $\gamma=2(n-1)/(n-2)$, the
Michael--Simon Sobolev inequality~\cite{MS} applied to $|u|^\gamma$ gives
\begin{align*}
    \|u\|_{2^*}^{\gamma}
    \leq C_n\int |u|^{\gamma-1}|\nabla u|
    \leq C_n\|u\|_{2^*}^{\gamma-1}\|\nabla u\|_2.
\end{align*}
Here and in the following we denote $(\int_L|u|^q\,d\mu)^{1/q}$
by $\|u\|_q$ for $1\leq q<\infty$. Indeed, since the immersion is
minimal, the Michael--Simon inequality gives
$\|w\|_{n/(n-1)}\leq C_n\int|\nabla w|$. Taking $w=|u|^\gamma$, we have
\begin{align*}
    \frac{n}{n-1}\gamma=\frac{2n}{n-2}=2^*,\qquad
    2(\gamma-1)=\frac{2n}{n-2}=2^*.
\end{align*}
Thus the norm on the left is $\|u\|_{2^*}^\gamma$, and
$\||u|^{\gamma-1}\|_2=\|u\|_{2^*}^{\gamma-1}$ in the
Cauchy--Schwarz inequality. Absorbing $\gamma$ into $C_n$ and
dividing by $\|u\|_{2^*}^{\gamma-1}$ when $u\ne0$, we obtain
$\|u\|_{2^*}\leq C_n\|\nabla u\|_2$.

Consequently, if $\{u_i\}$ is a Cauchy sequence in the energy norm,
then it converges in $L^{2^*}(L)$. Moreover, if $u_i\to0$ in
$L^{2^*}(L)$, then for every smooth compactly supported vector field
$Y$, integration by parts gives
$\int\langle\nabla u_i,Y\rangle=-\int u_i\operatorname{div}Y\to0$.
Hence the $L^2$ limit of $\nabla u_i$ is zero. It follows that we
can identify $\mathcal D(L)$ with a subspace of $L^{2^*}(L)$.

Given a continuous linear functional $h$ on $\mathcal D(L)$, we denote
by $R_Lh$ the unique element satisfying
\begin{align*}
    R_Lh\in\mathcal D(L),\qquad
    \int\langle\nabla R_Lh,\nabla\varphi\rangle=h(\varphi)
    \quad(\varphi\in\mathcal D(L)).
\end{align*}
The existence of $R_Lh$ follows from the Riesz representation theorem.
In particular, if $h\in C_c^\infty(L)$, then $R_Lh$ is the weak
solution of $-\Delta R_Lh=h$ in this space. Indeed, since the conjugate
exponent of $2^*$ is $2n/(n+2)$, we have
\begin{align*}
    \left|\int h\varphi\right|
    \leq \|h\|_{2n/(n+2)}\|\varphi\|_{2^*}
    \leq C_n\|h\|_{2n/(n+2)}\|\nabla\varphi\|_2.
\end{align*}
Taking the difference of any two solutions as a test function, we obtain
the uniqueness. We point out that in defining $\mathcal D(L)$ we
require finite gradient energy and approximation by compactly supported
test functions. The additional condition $u\in L^2(L)$ occurring in
the definition of $W^{1,2}(L)$ is unnecessary here.

For a hypersurface write $A$ for its second fundamental form and $S=|A|^2$. Scalar
stability means $\int S u^2\leq\int|\nabla u|^2$ for every $u\in C_c^\infty(L)$. The
inequality extends by completion to $\mathcal D(L)$.
\end{definition}

To verify the last assertion, let $u_i\in C_c^\infty(L)$ converge to
$u$ in $\mathcal D(L)$. By the stability inequality we have
$\|\sqrt S(u_i-u_j)\|_2\leq\|\nabla(u_i-u_j)\|_2$.
Since $S$ is locally bounded and $u_i\to u$ in $L^2_{\rm loc}(L)$,
the $L^2$ limit of $\sqrt S\,u_i$ must be $\sqrt S\,u$.
Letting $i\longrightarrow\infty$ in the stability inequality for $u_i$ proves
the assertion.

In applying this inequality we will take powers of $R_Lh$ as test
functions. For this purpose we first establish the following lemma.

\Needspace{6\baselineskip}
\begin{lemma}[Positive potentials and powers]\label{lem-positive}
Suppose $L$ in \seeitem{Definition}{def-poisson} is connected. Let $0\leq h\in
C_c^\infty(L)$ be nonzero and $G=R_Lh$. Then $G$ is smooth, positive and bounded. For
every $1<p<2$,
\begin{align*}
    G^{p/2}\in\mathcal D(L),\qquad
    \int G^p|\nabla\log G|^2\leq \frac{1}{p-1}\int hG^{p-1}.
\end{align*}
The map $R_L$ preserves order for continuous functionals ordered on nonnegative compact tests.
\end{lemma}

\Needspace{3\baselineskip}
\begin{proof}
We first show that if $u\in\mathcal D(L)$ and $T$ is a Lipschitz
function on $\mathbb{R}$ satisfying $T(0)=0$, then
$T(u)\in\mathcal D(L)$. Let $u_i\in C_c^\infty(L)$ converge to
$u$ in $\mathcal D(L)$. For any compact set $K\subset L$, we have
\begin{align*}
    \|u_i-u\|_{L^2(K)}
    \leq |K|^{1/2-1/2^*}\|u_i-u\|_{2^*}
    = |K|^{1/n}\|u_i-u\|_{2^*}.
\end{align*}
By the Sobolev inequality in \seeitem{Definition}{def-poisson} we have
$u_i\to u$ in $L^2(K)$, which implies that the limit of the
gradients is the distributional gradient of $u$. On the other hand,
since $T$ is Lipschitz, we have
\begin{align*}
    \|\nabla T(u_i)\|_2\leq\operatorname{Lip}(T)\|\nabla u_i\|_2,\qquad
    \|T(u_i)-T(u)\|_{2^*}\leq\operatorname{Lip}(T)\|u_i-u\|_{2^*}.
\end{align*}
Since $T(0)=0$, each $T(u_i)$ has compact support and can be
approximated by smooth functions in local coordinates. The first
inequality gives a weakly convergent subsequence in $\mathcal D(L)$,
and the second implies that its weak limit is $T(u)$, as asserted.
In particular, if $u\geq0$, then by taking $T(s)=s_+$ and smoothing
with nonnegative kernels we obtain nonnegative smooth compactly supported
functions converging weakly to $u$ in $\mathcal D(L)$.

Now let $\ell$ be a continuous linear functional which is nonnegative
on nonnegative compact tests. It follows from the above argument that
$\ell(u)\geq0$ for every nonnegative $u\in\mathcal D(L)$. Taking
$U=R_L\ell$ and $U_-=\max\{-U,0\}$, we obtain
\begin{align*}
    0\leq\ell(U_-)=\int\langle\nabla U,\nabla U_-\rangle
    =-\|\nabla U_-\|_2^2.
\end{align*}
Hence $U_-=0$, that is, $U\geq0$. Applying this conclusion to the
difference of two ordered functionals, we see that $R_L$ preserves
order. In particular, $G\geq0$. By interior regularity, $G$ is
smooth. Since $\Delta G=-h\leq0$, $h\not\equiv0$ and $L$ is
connected, the strong minimum principle implies that $G>0$ on $L$.
For any $k>\max_{\operatorname{supp}h}G$, we have
\[
 \|\nabla(G-k)_+\|_2^2=\int h(G-k)_+=0.
\]
Consequently $G\leq k$ on $L$. Here we have used the chain rule
$\nabla U_-=-\mathbf1_{\{U<0\}}\nabla U$ and
$\nabla(G-k)_+=\mathbf1_{\{G>k\}}\nabla G$ almost everywhere.
In both arguments the Sobolev inequality implies that a function in
$\mathcal D(L)$ with zero gradient has zero $L^{2^*}$ norm.

It remains to prove the assertions concerning $G^{p/2}$. Fix
$1<p<2$. Since $G$ may take arbitrarily small values at infinity,
we first consider $(G+\delta)^{p-1}-\delta^{p-1}$, where $\delta>0$.
The function $s\mapsto(s+\delta)^{p-1}-\delta^{p-1}$ on the positive
half-line extends by zero to a Lipschitz function on $\mathbb{R}$.
Hence we may use it with $s=G$ as a test function and obtain
\begin{align*}
    (p-1)\int (G+\delta)^{p-2}|\nabla G|^2
    =\int h\big((G+\delta)^{p-1}-\delta^{p-1}\big)
    \leq\int hG^{p-1}.
\end{align*}
For the last inequality put $q=p-1$. On $t>0$ the derivative of
$(t+\delta)^q-t^q$ is $q((t+\delta)^{q-1}-t^{q-1})\leq0$.
Hence $(t+\delta)^q-t^q$ is nonincreasing in $t$ and attains
its maximum $\delta^q$ at $t=0$. Taking $t=G$, we have $(G+\delta)^q-\delta^q\leq G^q$.
Since $p-2<0$, $(G+\delta)^{p-2}$ increases to $G^{p-2}$ as
$\delta\downarrow0$. By the monotone convergence theorem and the
identity $G^{p-2}|\nabla G|^2=G^p|\nabla\log G|^2$, we obtain the
desired integral inequality. Moreover, putting
$u_\delta=(G+\delta)^{p/2}-\delta^{p/2}$, we have
\begin{align*}
    \|u_\delta\|_{\mathcal D(L)}^2
    =\frac{p^2}{4}\int (G+\delta)^{p-2}|\nabla G|^2
    \leq \frac{p^2}{4(p-1)}\int h G^{p-1}.
\end{align*}
Hence a subsequence converges weakly in $\mathcal D(L)$, and therefore
weakly in $L^{2^*}(L)$. Since $u_\delta\to G^{p/2}$ uniformly on
compact subsets of $L$, the weak limit must be $G^{p/2}$. This
proves that $G^{p/2}\in\mathcal D(L)$.
\end{proof}

By the above lemma we have $\int G^p|\nabla\log G|^2<\infty$ for
all $1<p<2$. In the following proposition we estimate
$\int G^p|\nabla\log G|^4$ and $\int G^p|\nabla^2\log G|^2$
together with the corresponding curvature integrals. In view of the
identities in \textbf{Subsection~\ref{sec-identities}}, each of these estimates
involves the others. We shall see that, after normalization, the
coefficient $p-1$ in the weighted divergence formula makes the
integral involving $(p-1)|\nabla\log G|^2$ small.

\Needspace{6\baselineskip}
\begin{proposition}[Weighted curvature and Hessian estimate]\label{prp-fourth}
There are constants $1<p_0<2$ and $C<\infty$ with the following property. Let $L^7$
be a smooth connected complete scalar-stable minimal hypersurface immersed without
boundary in $\mathbb{R}^8$. For $0\leq h\in C_c^\infty(L)$ nonzero, set $G=R_L h$ as
in \seeitem{Definition}{def-poisson} and $b=\log G$. If $1<p<p_0$, then
\begin{align}\label{e1}
    \int_L G^p\big(|\nabla A|^2+S^2+|\nabla^2 b|^2+|\nabla b|^4\big)
    \leq C\int_L G^{p-2} h^2.
\end{align}
\end{proposition}

\Needspace{3\baselineskip}
\begin{proof}
By \seeitem{Lemma}{lem-positive} we have $G>0$ on $L$. In the
following we use the notation
\begin{align*}
    v=\nabla b,\quad P=|v|^2,\quad H=\nabla^2 b,\quad F=h/G.
\end{align*}
Since $-\Delta G=h$, we have $\Delta b=-P-F$. Let $\chi$ be any
compactly supported Lipschitz function on $L$ and put $w=\chi^2G^p$.

We first claim that there exist $1<p_0<2$ and $C<\infty$,
independent of $L,h,\chi$, such that for all $1<p<p_0$ we have
\begin{align}\label{e2}
    \int w (|\nabla A|^2+S^2+|H|^2+P^2)
    \leq C\left(\int w F^2+\int G^p(S+P)|\nabla\chi|^2\right).
\end{align}
We proceed by contradiction. If the above assertion is false, then
for each $j\geq2$ there exists a counterexample to \eqref{e2} with
$1<p<1+1/j$ and $C=j$. In particular the left hand side is
positive. Since both sides are homogeneous of degree two in $\chi$,
by multiplying $\chi$ by a constant we may assume that the left hand
side is equal to one. Consequently, as $j\longrightarrow\infty$, we have
\begin{align*}
    \varepsilon^2:=\int w F^2+\int G^p(S+P)|\nabla\chi|^2=o(1).
\end{align*}
Denoting $\int w|Z|^2$ by $\|Z\|_w^2$, we have, more precisely,
\begin{align*}
    \|\nabla A\|_w^2+\|S\|_w^2+\|H\|_w^2+\|P\|_w^2=1,\qquad
    \|F\|_w\leq\varepsilon<j^{-1/2}.
\end{align*}
In particular each of the four norms on the left is bounded by one.
Here and in the following $o(1)$ denotes a quantity tending to zero
along this sequence. The hypersurfaces may vary with $j$, and we
make no convergence assumption on them.

\proofpart{Step~1.}\phantomsection\label{calc-5}%
We show that the integrals of $w\Delta S$ and $w\Delta P$ both tend
to zero. Differentiating $\log G$ and $w$, we obtain
\begin{align*}
    \Delta\log G&=G^{-1}\Delta G-G^{-2}|\nabla G|^2=-F-P,\\
    \nabla w&=2\chi G^p\nabla\chi+p wv.
\end{align*}
Hence for any smooth function $Z$, integrating
$\operatorname{div}(wZv)$ over $L$ gives
\begin{align*}
    0=\int w\,v\cdot\nabla Z
      +\int wZ\big((p-1)P-F\big)
      +2\int G^p\chi Z\,v\cdot\nabla\chi.
\end{align*}
Here we have used the compact support of $\chi$, and the equality
for Lipschitz functions follows by smooth approximation. Since
$\operatorname{div}v=-P-F$, taking $Z=S,P,F$ respectively in the
above equality, we obtain
\begin{align}\label{e3}
    \int w\,v\cdot\nabla Z
    =\int wZ\{(1-p)P+F\}
    -2\int G^p\chi Z\,v\cdot\nabla\chi=o(1).
\end{align}
Indeed, by the Cauchy--Schwarz inequality the sum of the absolute
values on the right is at most
$\|Z\|_w((p-1)\|P\|_w+3\varepsilon)$. To see this, we write
$G^p=G^{p/2}G^{p/2}$ in the last integral and obtain
\begin{align*}
    \int |G^{p/2}\chi Z|\,G^{p/2}|v||\nabla\chi|
    \leq \|Z\|_w\left(\int G^p P|\nabla\chi|^2\right)^{1/2}
    \leq\varepsilon\|Z\|_w.
\end{align*}
For the other two terms we use $\|P\|_w\leq1$ and
$\|F\|_w\leq\varepsilon$. In particular, when $Z=F$, we obtain
\eqref{e3} without estimating $\nabla F$ separately.
On the other hand, for $Z=S,P$, integration by parts gives
\begin{align*}
    \int w\Delta Z=-p\int w\,v\cdot\nabla Z
          -2\int G^p\chi\langle\nabla\chi,\nabla Z\rangle.
\end{align*}
The inequalities $|\nabla S|\leq2\sqrt S|\nabla A|$ and
$|\nabla P|\leq2\sqrt P|H|$ bound the last term by
$4\varepsilon\|\nabla A\|_w$ and $4\varepsilon\|H\|_w$, respectively. Hence both
integrals of $w\Delta Z$ tend to zero. We shall also use
\begin{align*}
    \left|\int G^p\chi\langle A^2v,\nabla\chi\rangle\right|
    \leq \|S\|_w\left(\int G^p P|\nabla\chi|^2\right)^{1/2}
    \leq\varepsilon,
\end{align*}
since $|A^2v|\leq S\sqrt P$.

For example the factor $4$ for $Z=S$ arises from
$\nabla_k S=2\sum_{i,\ell}A_{i\ell}\nabla_k A_{i\ell}$ and
\begin{align*}
    2\int G^p|\chi|\,|\nabla\chi|\,|\nabla S|
    \leq 4\left(\int G^p S|\nabla\chi|^2\right)^{1/2}\|\nabla A\|_w.
\end{align*}
For $Z=P$ use $\nabla P=2Hv$ instead.

We now apply the preceding estimates to the equations for $S$ and
$P$. For simplicity, let
\begin{align*}
    I=\int wP^2,\quad J=\int wSP,\quad K=\int w|Av|^2,\quad L_4=\int wS^2.
\end{align*}
These quantities are bounded, since $0\leq K\leq J\leq\sqrt{I L_4}$. The Simons
identity~\cite{Sim} and the Bochner identity with $\mathrm{Ric}=-A^2$ read
\begin{align*}
    \tfrac12\Delta S=|\nabla A|^2-S^2,\qquad
    \tfrac12\Delta P=|H|^2-|Av|^2-\langle v,\nabla(P+F)\rangle.
\end{align*}
Multiplying the above equations by $w$, integrating over $L$ and
using \eqref{e3} together with $2H(v,v)=v\cdot\nabla P$, we obtain
\begin{align}\label{e4}
    \int w|\nabla A|^2=L_4+o(1),\quad
    \int w|H|^2=K+o(1),\quad \int w H(v,v)=o(1).
\end{align}
Since $\operatorname{tr}H=-P-F$, we can eliminate the term $-P$
in the trace without changing the value of $Hv$. To this end we put
\begin{align*}
    E=H+\tfrac16(Pg-v^\flat\otimes v^\flat),\qquad X=\int w|E|^2.
\end{align*}
Here $g$ is the induced metric and $v^\flat$ is dual to $v$. The added tensor annihilates $v$. Since
$|Pg-v^\flat\otimes v^\flat|^2=6P^2$, we get
\begin{align*}
    X=\int w|H|^2+\tfrac13\int w\big(P\Delta b-H(v,v)\big)+I/6.
\end{align*}
Indeed, if $v\ne0$, we choose the first vector of an orthonormal
basis parallel to $v$. In this basis we have
$Pg-v^\flat\otimes v^\flat=\operatorname{diag}(0,P,P,P,P,P,P)$.
Its trace is $6P$ and its squared norm is $6P^2$. Adding one
sixth of this tensor makes $\operatorname{tr}E=-F$ while leaving
$Ev=Hv$. Expanding $|H+(\cdots)/6|^2$ gives cross coefficient
$2/6=1/3$ and last coefficient $6/36=1/6$.
Substituting $\Delta b=-P-F$ into the above equality and using
$|\int wPF|\leq\varepsilon$ and \eqref{e4}, we obtain
\begin{align}\label{e5}
    X=K-I/6+o(1).
\end{align}

\proofpart{Step~2.}\phantomsection\label{calc-6}%
We are going to estimate $L_4$ in terms of $J$, and $J$ in terms
of $X$ and $I$. For this purpose we first estimate the gradients
of $\sqrt S$ and $\sqrt P$. At any point where $A\ne0$, we choose
an orthonormal frame diagonalizing $A$ and denote $\nabla_k A_{ij}$
by $a_{ijk}$. By the Codazzi equations this tensor is fully symmetric.
Since $\sum_i a_{iik}=0$, we have
\begin{align*}
    \big(\partial_k |A|\big)^2\leq\sum_i a_{iik}^2
    \leq7\sum_{i\ne k}a_{iik}^2.
\end{align*}
The first inequality is Cauchy--Schwarz applied to
$\partial_k |A|=\sum_i A_{ii}a_{iik}/|A|$.
The second follows from
\begin{align*}
    a_{kkk}^2=\left(\sum_{i\ne k}a_{iik}\right)^2
    \leq6\sum_{i\ne k}a_{iik}^2.
\end{align*}
In particular $\sum_{i\ne k}a_{iik}^2\geq
\frac17\sum_i a_{iik}^2$.
For $i\ne k$ the full sum for $|\nabla A|^2$ counts two further permutations of $a_{iik}$. Thus
\begin{align*}
    |\nabla A|^2
    \geq\sum_{i,k}a_{iik}^2+2\sum_{k}\sum_{i\ne k}a_{iik}^2
    \geq\tfrac97|\nabla\sqrt S|^2.
\end{align*}
On $P>0$ we have
\begin{align*}
    |\nabla\sqrt P|^2=|H(v/\sqrt P)|^2=|E(v/\sqrt P)|^2\leq |E|^2.
\end{align*}
The gradients of the two norms vanish almost everywhere on their respective zero sets.

Taking $\chi G^{p/2}\sqrt Z$ as a test function in the stability
inequality, where $Z=S$ or $Z=P$, we can now use the above gradient
estimates. Indeed, this function is Lipschitz with compact support and
is therefore admissible by local smoothing. Its gradient is given by
\begin{align*}
    G^{p/2}\left(\chi\nabla\sqrt Z+
                    \tfrac p2\chi\sqrt Z\,v+\sqrt Z\,\nabla\chi\right).
\end{align*}
In the first cross term use $2\sqrt Z\,\nabla\sqrt Z=\nabla Z$.
Grouping the three terms containing $\nabla\chi$ yields
\begin{align*}
    \int wSZ\leq\int w|\nabla\sqrt Z|^2
          +\tfrac{p^2}{4}\int wPZ+\tfrac p2\int w\,v\cdot\nabla Z
          +\mathcal E_Z,
\end{align*}
where
\begin{align*}
    \mathcal E_Z=\int G^p Z|\nabla\chi|^2
      +\int G^p\chi\langle\nabla\chi,\nabla Z+pZv\rangle.
\end{align*}
By Cauchy--Schwarz,
\begin{align*}
    |\mathcal E_Z|\leq \varepsilon^2+
      2\varepsilon\|\nabla\sqrt Z\|_w+p\varepsilon\|Z\|_w=o(1).
\end{align*}
Since $p\to1$, applying \eqref{e3} and \eqref{e4} with the above
estimates for the two gradients yields
\begin{align}\label{e6}
    L_4\leq\tfrac79 L_4+\tfrac14 J+o(1),\quad
    J\leq X+\tfrac14 I+o(1),\quad
    L_4\leq\tfrac98 J+o(1).
\end{align}
For clarity, the two gradient terms have been bounded by
$(7/9)\int w|\nabla A|^2$ and $\int w|E|^2$, respectively.
Moving $(7/9)L_4$ to the left leaves $(2/9)L_4$, so solving
for $L_4$ gives the factor $(9/2)(1/4)=9/8$.

\proofpart{Step~3.}\phantomsection\label{calc-7}%
We claim that $X\to0$ and $I\to0$. In view of \eqref{e5} and
\eqref{e6}, it suffices to obtain one further relation between $K,J,L_4$
and $X$. By minimality and the Codazzi equations, we have
\begin{align*}
    \nabla_i(A_{i\ell}A_{\ell j})
    =A_{i\ell}\nabla_j A_{i\ell}=\tfrac12\nabla_j S
\end{align*}
with summation over repeated indices. Hence
$\operatorname{div}(A^2v)=\tfrac12 v\cdot\nabla S+A^2:H$.
Multiplying this equality by $w$, integrating by parts and using
\eqref{e3} and the estimate in \textbf{Step~1} for the term involving
$\nabla\chi$, we obtain
\begin{align*}
    \int w A^2:H
    &=-pK-\tfrac12\int w\,v\cdot\nabla S
            -2\int G^p\chi\langle A^2v,\nabla\chi\rangle\\
    &=-K+o(1).
\end{align*}
Here the colon denotes the metric contraction. Each principal curvature $\kappa_i$ satisfies
$\kappa_i^2=(\sum_{j\ne i}\kappa_j)^2\leq6(S-\kappa_i^2)$.
Consequently $|A^2|^2=\sum_i\kappa_i^4\leq(6/7)S^2$. Since $A^2:(Pg-v^\flat\otimes v^\flat)=PS-|Av|^2$, we obtain
\begin{align*}
    \tfrac76 K-\tfrac16 J
    =-\int w A^2:E+o(1)\leq\sqrt{\tfrac67 L_4X}+o(1).
\end{align*}
Indeed, $\kappa_i^2\leq6S/7$ implies
$\sum_i\kappa_i^4\leq(6S/7)\sum_i\kappa_i^2$.
Moreover, $\int w A^2:E=-K+(J-K)/6+o(1)$, which gives the two
coefficients on the left. On the right we have applied the
Cauchy--Schwarz inequality and the above estimate of $\|A^2\|_w$.
By \eqref{e5} and \eqref{e6} we have the following lower bound for
the left hand side,
\begin{align*}
    \tfrac76(X+I/6)-\tfrac16(X+I/4)+o(1)
    =X+\tfrac{11}{72}I+o(1).
\end{align*}
On the other hand, substituting $L_4\leq(9/8)(X+I/4)+o(1)$
on the right hand side, we obtain
\begin{align*}
    X+\tfrac{11}{72}I
    \leq\sqrt{\tfrac{27}{28}(X+I/4)X}+o(1)
    \leq\sqrt{\tfrac{27}{28}}\,(X+I/8)+o(1).
\end{align*}
Here $(6/7)(9/8)=27/28$ and
$(X+I/8)^2-X(X+I/4)=I^2/64\geq0$.
Any error tending to zero inside a square root still contributes
$o(1)$, since $|\sqrt a-\sqrt b|\leq\sqrt{|a-b|}$ for $a,b\geq0$.
With $\theta=\sqrt{27/28}<1$ we have proved
\begin{align*}
    (1-\theta)X+\left(\tfrac{11}{72}-\tfrac{\theta}{8}\right)I
    \leq o(1).
\end{align*}
Since both coefficients are positive and $X,I\geq0$, we must have
$X,I\to0$. It follows successively from \eqref{e5} and \eqref{e6}
that $K,J,L_4\to0$. By \eqref{e4} the left hand side of \eqref{e2}
is equal to $2L_4+K+I+o(1)$, which tends to zero. This contradicts
the assumption that the left hand side is equal to one and proves
\eqref{e2}.

\proofpart{Step~4.}
It remains to deduce \eqref{e1} from \eqref{e2}. Since
$G^{p/2}\in\mathcal D(L)$ by \seeitem{Lemma}{lem-positive},
the stability inequality gives
\begin{align*}
    \int G^p S\leq\int|\nabla G^{p/2}|^2
    =\tfrac{p^2}{4}\int G^p P<\infty.
\end{align*}
Let $\chi_R$ be an intrinsic distance cutoff equal to one on $B_R$
and zero outside $B_{2R}$, with $0\leq\chi_R\leq1$ and
$|\nabla\chi_R|\leq2/R$. By completeness, $\chi_R$ has compact
support. Taking $\chi=\chi_R$ in \eqref{e2}, we see that the last
term on the right is bounded by $4R^{-2}\int G^p(S+P)\to0$.
Since $G^pF^2=G^{p-2}h^2$ and $h$ has compact support, letting
$R\longrightarrow\infty$ and applying Fatou's lemma on the left yields \eqref{e1}.
\end{proof}

\Needspace{7\baselineskip}

\section{Estimates for limiting immersions away from the rotation axis}\label{sec-axis}

In this section we study the limiting immersions obtained by removing the
rotation axis. Since a curve of finite length in the induced metric may
approach the axis, the completeness assumption in
\seeitem{Proposition}{prp-fourth} need no longer hold. We are going to
show that the estimate in that proposition still holds on such a limit.
For this purpose we first establish an approximation result for Sobolev
functions, which will also be used in studying the equation
$(1-\Delta)u=q$.

To begin, let us consider the punctured plane. Given $0<\epsilon<1$,
the length of a radial segment from $r=\epsilon$ to $r=1$ is
$1-\epsilon$ in the Euclidean metric. If we divide the metric by
$r^2$, the length of the same segment is
$\int_\epsilon^1 dr/r=|\log\epsilon|\longrightarrow\infty$ as $\epsilon\to0$.
On the other hand, the function $\log(r/\epsilon)/|\log\epsilon|$
increases from zero to one on this annulus, and its Dirichlet integral
in the Euclidean metric is
\begin{align*}
    2\pi\int_\epsilon^1\frac{r\,dr}{r^2|\log\epsilon|^2}
    =\frac{2\pi}{|\log\epsilon|}\longrightarrow0.
\end{align*}
In view of these two observations, we shall use the metric $r^{-2}g$
to obtain compact support and a function of $\log r$ to estimate
the Dirichlet integral in the original metric $g$. Since we have
no bound on the number of sheets or on the volume of an annulus, we
cannot apply the above polar coordinate calculation directly. We will
obtain the required estimate by integration by parts.

\Needspace{6\baselineskip}
\begin{definition}[Immersed limits away from the axis]\label{def-limit}
In $\mathbb{R}^m\times\mathbb{R}^k_W$ let $k\in\{2,4,6\}$, $m+k-1\geq3$, and $r=|W|$.
A rotational immersion off the axis is a smooth connected immersed hypersurface
$X:L\to\{r>0\}$ without boundary satisfying the following conditions. The vector
$(0,\Omega W)$ is tangent everywhere for a fixed invertible skew-symmetric endomorphism
$\Omega$ of $\mathbb{R}^k$. The metric $r^{-2}g$ is complete, where $g$ is the
induced metric. The angular paths need not close on the parameter manifold.

In the case of ambient dimension eight, we say that $X$ is a smooth
limit of complete stable hypersurfaces if there exist smooth complete
two-sided stable minimal immersions $X_j:L_j^7\to\mathbb{R}^8$,
where each $L_j$ is connected and has no boundary, relatively compact
open domains $D_j$ increasing to $L$, and smooth embeddings
$\Phi_j:D_j\to L_j$ such that
\begin{align*}
    X_j\circ\Phi_j\longrightarrow X\qquad\textnormal{in }C^\infty_{\mathrm{loc}}(L).
\end{align*}
We emphasize that the embeddings $\Phi_j$ are defined on the parameter
manifolds. In particular, if $x_1\ne x_2$ and $X(x_1)=X(x_2)$,
then $\Phi_j(x_1)\ne\Phi_j(x_2)$ for all sufficiently large $j$.
Since the components of the induced metric are inner products of first
derivatives, we also have $\Phi_j^*g_j\to g$ smoothly on compact
subsets. Thus, given a test function with support in $D_j$, we can
transport it by $\Phi_j$ and extend it by zero on $L_j$. Convergence
of the images as subsets of the ambient space alone would leave this
operation ambiguous.
\end{definition}

In the following lemma we denote by $W^{1,2}_0$ the closure of
$C_c^\infty$ with respect to the norm
$(\int |u|^2+|\nabla u|^2)^{1/2}$. We show that every function
in $W^{1,2}$ can be approximated in this norm by functions vanishing
in a neighborhood of the missing axis.

\Needspace{6\baselineskip}
\begin{lemma}[Cutting off at the axis]\label{lem-dense}
Let $L$ be a minimal immersion as in \seeitem{Definition}{def-limit}. There exist
compactly supported Lipschitz functions $0\leq\eta_i\leq1$ tending locally uniformly to
one such that
\[
 \int u^2|\nabla\eta_i|^2\to0
\]
simultaneously for any fixed finite list of $u\in W^{1,2}(L,g)$. Consequently
$W^{1,2}_0(L,g)=W^{1,2}(L,g)$.
Every locally Sobolev function with gradient in $L^2$ and finite $L^{2^*}$ norm
belongs to $\mathcal D(L)$ of \seeitem{Definition}{def-poisson}.
\end{lemma}

\Needspace{3\baselineskip}
\begin{proof}
We first claim that $t=\log r$ is subharmonic on $L$.
Let $\nu_W$ be the $W$ component of a local unit normal and put
$\nu_r=\nu_W\cdot W/r$. Since $L$ is minimal, we have
$\Delta W=0$. Projecting the ambient gradients of $W_i$ and $r$
onto the tangent plane, we obtain
\begin{align*}
    \Delta r^2=2\sum_{i=1}^k|\nabla W_i|^2=2(k-|\nu_W|^2),
    \qquad |\nabla r|^2=1-\nu_r^2.
\end{align*}
In fact, for the coordinate vector $E_i$ in the $W$-space we have
$|\nabla W_i|^2=|E_i-\langle E_i,\nu\rangle\nu|^2
=1-\langle E_i,\nu\rangle^2$. For $r$ replace $E_i$ by $W/r$.
Since $\Delta(W_i^2)=2W_i\Delta W_i+2|\nabla W_i|^2$, summation
gives the first identity. Now $t=\tfrac12\log r^2$, so
\begin{align*}
    \nabla t=\frac{\nabla r}{r},\qquad
    \Delta t=\frac{\Delta(r^2)}{2r^2}
              -\frac{|\nabla(r^2)|^2}{2r^4},\qquad
    |\nabla(r^2)|^2=4r^2|\nabla r|^2.
\end{align*}
It follows that $|\nabla t|\leq 1/r$ and
\begin{align*}
    \Delta t=\frac{\Delta r^2}{2r^2}-\frac{2|\nabla r|^2}{r^2}
    =\frac{k-2-|\nu_W|^2+2\nu_r^2}{r^2}\geq0.
\end{align*}
Indeed, if $k=2$, then $\Omega W$ spans the orthogonal complement
of $W$ in the rotating plane. Since $(0,\Omega W)$ is tangent to
$L$, we must have $|\nu_W|^2=\nu_r^2$. Hence the numerator in
the last expression is equal to $\nu_r^2$. If $k\geq4$, then
$|\nu_W|\leq1$ implies that the numerator is at least $k-3$.
This proves our claim. We have used the tangency assumption for this
sign only in the case $k=2$.

\phantomsection\label{calc-8}%
We now construct the cutoff functions. For each $H\geq2$ let
$\xi_H$ be a smooth nondecreasing function equal to zero on
$(-\infty,-2H]$ and one on $[0,\infty)$, satisfying
\begin{align*}
    0\leq\xi_H'\leq C/H,\qquad
    \xi_H''\geq-(C/H)\mathbf1_{[-1,0]}.
\end{align*}
To construct such a function, we first choose a smooth function which
increases from zero to one on $[-2H,-2H+1]$, equals one up to
$-1$, decreases to zero on $[-1,0]$ and vanishes elsewhere.
We use fixed functions on the two transition intervals. Integrating
from $-\infty$ to $t$ and dividing by the total integral, which
is at least $2H-2$, we obtain the desired $\xi_H$.
For simplicity we still denote $\xi_H(\log r)$ by $\xi_H$.
Then $\xi_H\to1$ locally uniformly, and by the above claim we have
\begin{align*}
    \Delta\xi_H=\xi_H'\Delta t+\xi_H''|\nabla t|^2
    \geq-(C'/H)\mathbf1_{\{e^{-1}\leq r\leq1\}}.
\end{align*}
Indeed $\xi_H'\Delta t\geq0$, and on the only interval where
$\xi_H''$ may be negative, $e^{-1}\leq r\leq1$ gives
$|\nabla t|^2\leq e^2$. For fixed $|t|\leq T$, the estimate
$0\leq1-\xi_H(t)\leq CT/H$ follows by integrating the bound on
$\xi_H'$ between $t$ and zero when $t<0$.

Given $u\in W^{1,2}(L,g)$, we are going to show that
$\int u^2|\nabla\xi_H|^2\to0$. Since $\xi_H$ may have noncompact
support, we introduce a second cutoff. Denote by $\ell$ the distance
from a fixed point in the complete metric $r^{-2}g$ and put
$\alpha_D=\min\{1,(2-\ell/D)_+\}$. Its slope in this metric is at
most $1/D$, so in particular $|\nabla\alpha_D|_g\leq2/(Dr)$.
Multiplying $\Delta\xi_H$ by $\alpha_D\xi_Hu^2$ and integrating
by parts, we obtain
\begin{align*}
    \int \alpha_D u^2|\nabla\xi_H|^2
    &=-\int\alpha_D\xi_H u^2\Delta\xi_H
      -2\int\alpha_D\xi_H u\langle\nabla u,\nabla\xi_H\rangle\\
    &\quad-\int\xi_Hu^2\langle\nabla\alpha_D,\nabla\xi_H\rangle.
\end{align*}
To check the metric factors, put $\bar g=r^{-2}g$. Then
$\bar g^{-1}=r^2g^{-1}$, so for any function $a$,
$|da|_{\bar g}=r|da|_g$. This gives
$|d\alpha_D|_g\leq1/(Dr)$ almost everywhere. Its support is
contained in a compact $\bar g$-ball by completeness. The formula
above uses
\begin{align*}
    d(\alpha_D\xi_H u^2)=
    \xi_H u^2\,d\alpha_D+\alpha_D u^2\,d\xi_H
    +2\alpha_D\xi_H u\,du.
\end{align*}
The test belongs to $W^{1,1}$, since $u,du\in L^2$ imply
$u^2,u\,du\in L^1$. Local smoothing justifies the identity.
On $\{\xi_H>0\}$, $r\geq e^{-2H}$, so for fixed $H$
$|\nabla\xi_H|\leq Ce^{2H}/H$ and
$|\nabla\alpha_D|\leq2e^{2H}/D$. The last integral is bounded by
$Ce^{4H}\|u\|_2^2/(HD)$, and the first integral is bounded above
by $C'\|u\|_2^2/H$. Since $u^2,|u||\nabla u|\in L^1$, the
above gradient bound for fixed $H$ allows us to apply the dominated
convergence theorem to the remaining integrals. Letting $D\longrightarrow\infty$,
we obtain
\begin{align*}
    Z_H:=\int u^2|\nabla\xi_H|^2
    \leq (C'/H)\|u\|_2^2+2\int\xi_H|u|\,|\nabla u|\,|\nabla\xi_H|.
\end{align*}
The integral on the right is at most $\sqrt{Z_H}\|\nabla u\|_2$.
Using $2ab\leq a^2/2+2b^2$ gives
\begin{align*}
    Z_H\leq \frac{2C'}H\|u\|_2^2+4\|\nabla u\|_2^2.
\end{align*}
Thus $Z_H$ is bounded independently of $H$. To prove that
$Z_H\to0$, we fix $J>0$ and divide the integral into two parts
according as $r<e^{-J}$ or $r\geq e^{-J}$. Applying the
Cauchy--Schwarz inequality on the former set and using
$|\nabla\xi_H|\leq Ce^J/H$ on the latter, we obtain
\begin{align*}
    \int\xi_H|u|\,|\nabla u|\,|\nabla\xi_H|
    \leq\sqrt{Z_H}\|\nabla u\|_{L^2(r<e^{-J})}
     +\frac{Ce^J}{H}\|u\|_2\|\nabla u\|_2.
\end{align*}
With $M_u=\sup_{H\geq2}\sqrt{Z_H}<\infty$ we therefore have
\begin{align*}
    \limsup_{H\longrightarrow\infty} Z_H\leq
    2M_u\|\nabla u\|_{L^2(r<e^{-J})}.
\end{align*}
Since $r>0$ at every point of $L$, the characteristic functions
of $\{r<e^{-J}\}$ converge pointwise to zero as $J\longrightarrow\infty$.
Moreover, $|\nabla u|^2$ is integrable. Hence by the dominated
convergence theorem the right hand side tends to zero, which proves
that $Z_H\to0$. By first taking $H\longrightarrow\infty$ and then $J\longrightarrow\infty$
we avoid any assumption on the volume near the axis.

It remains to choose $D$ as a function of $H$. The factor $\xi_H$
vanishes near the axis, whereas $\alpha_D$ has compact support.
Since $\|u\xi_H\,d\alpha_D\|_2\leq2e^{2H}\|u\|_2/D$, it suffices
to take $D/e^{2H}\longrightarrow\infty$. In particular, taking $D=e^{3H}$
and $\eta_H=\alpha_D\xi_H$, we have $\eta_H\to1$ locally
uniformly and
\begin{align*}
    \|u\,d\eta_H\|_2\leq\sqrt{Z_H}+2e^{-H}\|u\|_2\longrightarrow0.
\end{align*}
The same cutoffs work for every member of a finite list. In particular,
\begin{align*}
    \|\eta_H u-u\|_{W^{1,2}}\leq
    \|(1-\eta_H)u\|_2+\|(1-\eta_H)du\|_2+\|u\,d\eta_H\|_2\longrightarrow0
\end{align*}
by dominated convergence in the first two terms. Smoothing the compactly supported
products in charts proves the claimed density.

Finally suppose only that $u$ is locally Sobolev, $du\in L^2$ and $u\in L^{2^*}$.
Set $u_\delta=\operatorname{sgn}(u)(|u|-\delta)_+$ for $\delta>0$. Then
\begin{align*}
    |u_\delta|^2\leq\delta^{2-2^*}|u|^{2^*},\qquad
    \nabla u_\delta=\mathbf1_{\{|u|>\delta\}}\nabla u\quad\textnormal{a.e.}
\end{align*}
Hence $u_\delta\in W^{1,2}(L)$. By what we have just proved, we can
approximate $u_\delta$ in this norm by smooth compactly supported
functions. By \seeitem{Definition}{def-poisson} these functions also
converge in $L^{2^*}$, and local $L^2$ convergence implies that
the limit is $u_\delta$. Thus $u_\delta\in\mathcal D(L)$.
Since the weak gradient of $u$ vanishes almost everywhere on
$\{u=0\}$, letting $\delta\downarrow0$ and applying the dominated
convergence theorem, we obtain $\nabla u_\delta\to\nabla u$ in
$L^2$ and $u_\delta\to u$ in $L^{2^*}$. This proves the last
assertion.
\end{proof}

We shall use the following estimate twice. Applied to $du$, it
bounds the Hessian of a solution of $(1-\Delta)u=q$. Applied to
the part of a one-form orthogonal to gradients, it will give the
energy estimate in \textbf{Section~\ref{sec-volume}}.

\begin{lemma}[An estimate for one-forms]\label{lem-forms}
Let $M^n$ be a connected complete scalar-stable minimal hypersurface immersed
without boundary in $\mathbb R^{n+1}$, $n\geq3$. Suppose that the
one-form $\beta$ and its distributional derivatives $d\beta$ and
$\delta\beta$ belong to $L^2$, where $\delta$ is the formal adjoint
of $d$. Then $\beta\in W^{1,2}$ and
\begin{align}\label{eq-hodge}
    \|\nabla\beta\|_2^2&\leq n\big(\|d\beta\|_2^2+\|\delta\beta\|_2^2\big),\\
    \|\beta\|_{2^*}^2&\leq C_n\big(\|d\beta\|_2^2+\|\delta\beta\|_2^2\big),
    \qquad 2^*=\frac{2n}{n-2}.\notag
\end{align}
\end{lemma}

\begin{proof}
First assume that $\beta$ is smooth with compact support.
Denote by $a_1,\ldots,a_n$ the principal curvatures. Since
$\sum_i a_i=0$ by minimality, for each $1\leq i\leq n$ we have
\begin{align*}
    a_i^2=\left(\sum_{j\ne i} a_j\right)^2
          \leq(n-1)(|A|^2-a_i^2).
\end{align*}
Consequently $na_i^2\leq(n-1)|A|^2$ for all $1\leq i\leq n$.
Let $\beta^\sharp$ be the vector metrically dual to $\beta$.
Writing $\beta^\sharp=\sum_i\beta_i e_i$ with respect to an
orthonormal frame of principal directions, we obtain
\begin{align*}
    |A\beta^\sharp|^2=\sum_i a_i^2\beta_i^2
    \leq (1-1/n)|A|^2\sum_i\beta_i^2
    =(1-1/n)|A|^2|\beta|^2.
\end{align*}
Combining the above inequality with the integrated Weitzenb\"ock
identity, the Gauss equation and the stability inequality, we obtain
\begin{align*}
    \|d\beta\|_2^2+\|\delta\beta\|_2^2
    &=\int_M\left(|\nabla\beta|^2-|A\beta^\sharp|^2\right)\\
    &\geq\int_M|\nabla\beta|^2-
          \left(1-\frac1n\right)\int_M\big|d|\beta|\big|^2
    \geq\frac1n\int_M|\nabla\beta|^2.
\end{align*}
Here in the first inequality we have used $|\beta|$ as a test
function in the stability inequality by smooth approximation. To
verify the last inequality, observe that at any point where
$\beta\ne0$, differentiating $|\beta|^2$ yields
\begin{align*}
    \big|d|\beta|\big|^2
     =\sum_i\frac{\langle\nabla_{e_i}\beta,\beta\rangle^2}{|\beta|^2}
     \leq |\nabla\beta|^2.
\end{align*}
Since the weak derivative of a Lipschitz function vanishes almost
everywhere on its zero set, the inequality
$\big|d|\beta|\big|^2\leq|\nabla\beta|^2$ holds almost everywhere
on $M$. The first inequality now follows. By the Sobolev inequality
in \seeitem{Definition}{def-poisson} we also have
\begin{align*}
    \|\beta\|_{2^*}^2\leq C_n\big\|d|\beta|\big\|_2^2
                   \leq C_n\|\nabla\beta\|_2^2.
\end{align*}

For the general case, we first show that
$\beta\in W^{1,2}_{\mathrm{loc}}$. In fact, the principal symbol
of $d+\delta$, up to a factor $i$, is
$\xi\wedge-\iota_{\xi^\sharp}$, where $\iota$ denotes contraction.
Since wedging twice by $\xi$ or contracting twice by $\xi^\sharp$
gives zero, to compute the square we only need to consider the two
mixed terms. For any differential form $\omega$ we have
\begin{align*}
    \iota_{\xi^\sharp}(\xi\wedge\omega)
    =|\xi|^2\omega-\xi\wedge\iota_{\xi^\sharp}\omega.
\end{align*}
Hence $(\xi\wedge-\iota_{\xi^\sharp})^2=-|\xi|^2I$, which implies
the ellipticity of $d+\delta$ on the full bundle of differential
forms. Considering $\beta$ as a form with only a degree-one component,
we know that both components $\delta\beta$ and $d\beta$ of
$(d+\delta)\beta$ belong to $L^2$ by assumption. Hence the
assertion follows from interior elliptic regularity.

Fix $p\in M$. For each positive integer $j$, let $\eta_j$ be a distance cutoff
equal to one on $B_j(p)$ and zero outside $B_{2j}(p)$, with
$|d\eta_j|\leq2/j$. Since $\eta_j\beta$ has compact support and
belongs to $W^{1,2}$, by smooth approximation we can apply the
inequality just proved to $\eta_j\beta$. By the product rule for
weak derivatives we have
\begin{align*}
    d(\eta_j\beta)=\eta_jd\beta+d\eta_j\wedge\beta,\qquad
    \delta(\eta_j\beta)=\eta_j\delta\beta-\iota_{\nabla\eta_j}\beta.
\end{align*}
In particular, since $|d\eta_j|\leq2/j$, we have
\begin{align*}
    \|d\eta_j\wedge\beta\|_2+\|\iota_{\nabla\eta_j}\beta\|_2
    \leq 4j^{-1}\|\beta\|_2.
\end{align*}
Since $\beta\in L^2$, the right hand side tends to zero as
$j\longrightarrow\infty$. On the other hand, by the dominated convergence
theorem, $\eta_jd\beta\to d\beta$ and
$\eta_j\delta\beta\to\delta\beta$ in $L^2$. Since
$\nabla(\eta_j\beta)=\nabla\beta$ on $B_j(p)$, we obtain
\begin{align*}
    \int_{B_j(p)}|\nabla\beta|^2
    \leq n\big(\|d(\eta_j\beta)\|_2^2+\|\delta(\eta_j\beta)\|_2^2\big).
\end{align*}
Letting $j\to\infty$ and applying Fatou's lemma also to
$|\eta_j\beta|^{2^*}$ proves both assertions.
\end{proof}

We now apply \seeitem{Lemma}{lem-dense} to two equations. In the case of
$-\Delta G=h$, we will use the characterization of $\mathcal D(L)$
to identify the limiting potential. In the case of $(1-\Delta)u=q$,
the equality $W^{1,2}_0=W^{1,2}$ will imply the uniqueness of the
limiting solution.

\Needspace{6\baselineskip}
\begin{proposition}[Two estimates inherited from complete hypersurfaces]\label{prp-inherit}
Suppose $L^7$ in \seeitem{Definition}{def-limit} is obtained by smooth convergence on
compact domains from complete stable hypersurfaces. Then $L$ is minimal and scalar
stable. For $0\leq h\in C_c^\infty(L)$ nonzero, let $G=R_Lh$ as in
\seeitem{Definition}{def-poisson}. For $1<p<p_0$ with $p_0$ as in
\seeitem{Proposition}{prp-fourth}, the same constant $C$ gives
\begin{align}\label{e7}
    \int_L G^p\big(|\nabla A|^2+S^2+|\nabla^2\log G|^2+|\nabla\log G|^4\big)
    \leq C\int_L G^{p-2}h^2.
\end{align}
Moreover, every $u\in W^{1,2}(L)$ with distributional $\Delta u\in L^2(L)$ satisfies $\nabla^2u\in L^2(L)$ and
\begin{align}\label{e8}
    \int_L|\nabla^2u|^2\leq 7\int_L |u-\Delta u|^2.
\end{align}
\end{proposition}

\Needspace{3\baselineskip}
\begin{proof}
Since $X_j\circ\Phi_j\to X$ smoothly on compact subsets, $L$
is minimal. Given $\varphi\in C_c^\infty(L)$, we have
$\operatorname{supp}\varphi\subset D_j$ for all sufficiently large
$j$. Applying stability on $L_j$ to $\varphi\circ\Phi_j^{-1}$
extended by zero and letting $j\longrightarrow\infty$, we obtain scalar
stability on $L$.

We first prove \eqref{e7}. Denote by $h_j$ the function on $L_j$
obtained from $h$ in the same manner and put $G_j=R_{L_j}h_j$.
By the Sobolev inequality in \seeitem{Definition}{def-poisson}, we have
\begin{align*}
    \|\nabla G_j\|_2^2=\int h_jG_j
    \leq\|h_j\|_{14/9}\|G_j\|_{14/5}
    \leq C\|h_j\|_{14/9}\|\nabla G_j\|_2.
\end{align*}
Here $(14/5)^{-1}+(14/9)^{-1}=1$ and $14/5=2^*$ in dimension
seven. Since $\operatorname{supp}h$ is compact, we have
$\|h_j\|_{14/9}\to\|h\|_{14/9}$. Dividing by
$\|\nabla G_j\|_2$ and applying the Sobolev inequality once more,
we see that $\|\nabla G_j\|_2$ and $\|G_j\|_{14/5}$ are uniformly
bounded.

We claim that a subsequence of $G_j\circ\Phi_j$ converges smoothly
on compact subsets of $L$. To prove the claim, let $U\Subset U'$
be relatively compact open sets in a coordinate neighborhood of $L$,
that is, $\overline U$ is compact in $U'$ and $\overline{U'}$
is compact in the coordinate neighborhood. For the metric
$g_j'=\Phi_j^*g_j$ we have
\begin{align*}
    \Delta_{g_j'}u=(\det g_j')^{-1/2}
      \partial_a\big((\det g_j')^{1/2}(g_j')^{ab}\partial_bu\big).
\end{align*}
The coefficients converge smoothly, and the inverse metrics have
eigenvalues bounded above and away from zero on $\overline{U'}$
when both patches are taken in a larger chart. The interior estimates
for this uniformly elliptic equation give, for integers $m\geq0$,
\begin{align*}
    \|G_j\circ\Phi_j\|_{W^{m+2,2}(U)}
    \leq C_{m,U,U'}\big(
      \|h\|_{W^{m,2}(U')}+\|G_j\circ\Phi_j\|_{L^2(U')}\big).
\end{align*}
These are local coordinate norms. The last norm is bounded by
H\"older on $U'$ and the global $L^{14/5}$ bound, since the
volume densities on the patch are uniformly comparable.
For each nonnegative integer $l$, we choose $m$ such that
$m+2>l+1+7/2$. By the Sobolev embedding theorem we obtain uniform
$C^{l+1}$ estimates on smaller coordinate neighborhoods. Hence by
compactness in $C^l$ and a diagonal argument over $l$ and a
countable exhaustion of $L$, the claim follows. We shall use the
same argument for the operator $1-\Delta$ below.

Let $\widetilde G$ denote the limit of this subsequence. Then
$-\Delta\widetilde G=h$ on $L$. By exhaustion we have
$\nabla\widetilde G\in L^2$ and $\widetilde G\in L^{14/5}$.
Hence by \seeitem{Lemma}{lem-dense} we have
$\widetilde G\in\mathcal D(L)$, which implies that
$\widetilde G=R_Lh=G$. By \seeitem{Lemma}{lem-positive}, $G$
has a positive minimum on $\operatorname{supp}h$. It follows that
\begin{align*}
    \lim_{j\longrightarrow\infty}\int_{L_j}G_j^{p-2}h_j^2=\int_L G^{p-2}h^2.
\end{align*}
Indeed, after transport the integrands are supported on the same
compact set. If the minimum of $G$ on this set is $m_h>0$, then
$G_j\circ\Phi_j\geq m_h/2$ there for all sufficiently large $j$.
This gives the required upper bound for the negative power $p-2$.
On the other hand, the integrand on the left hand side of \eqref{e1}
is nonnegative. Hence for any compact domain in $L$ we may restrict
the integral on $L_j$ to the image of this domain under $\Phi_j$.
Letting $j\longrightarrow\infty$ and then exhausting $L$, we obtain \eqref{e7}.

\phantomsection\label{calc-9}%
We next prove \eqref{e8}. To begin, let $q\in C_c^\infty(L)$ be
real-valued and denote by $q_j$ its transport to $L_j$.
We consider the weak solution of $(1-\Delta)u_j=q_j$ in
$W^{1,2}(L_j)$. Since the bilinear form
\begin{align*}
    (u,v)\longmapsto\int_{L_j}(uv+\langle\nabla u,\nabla v\rangle)
\end{align*}
is the Hilbert space inner product and $v\mapsto\int q_jv$ has norm
at most $\|q_j\|_2$, the Riesz representation theorem and interior
elliptic regularity give a unique smooth solution satisfying
$\|u_j\|_{W^{1,2}}\leq\|q_j\|_2$. Taking $u_j$ as a test function
and using $\Delta u_j=u_j-q_j$, we obtain
\begin{align*}
    \|q_j\|_2^2=\|u_j\|_2^2+2\|\nabla u_j\|_2^2+\|\Delta u_j\|_2^2.
\end{align*}
Indeed $\int q_j u_j=\|u_j\|_2^2+\|\nabla u_j\|_2^2$ is the weak
equation with test $u_j$. Hence
$\int u_j\Delta u_j=\int u_j(u_j-q_j)=-\|\nabla u_j\|_2^2$.
Thus the cross term in the expansion of $\|u_j-\Delta u_j\|_2^2$
is $-2\int u_j\Delta u_j=2\|\nabla u_j\|_2^2$. In particular,
this computation requires no integration by parts at infinity.

We now apply \seeitem{Lemma}{lem-forms} on the complete hypersurface
$L_j$. For $\beta=du_j$ we have
\begin{align*}
    \|\beta\|_2=\|\nabla u_j\|_2<\infty,\qquad
    d\beta=0,\qquad \delta\beta=-\Delta u_j=q_j-u_j\in L^2.
\end{align*}
Thus \eqref{eq-hodge} with $n=7$ gives
\begin{align*}
    \|\nabla^2u_j\|_2^2=\|\nabla\beta\|_2^2
       \leq7\|\Delta u_j\|_2^2\leq7\|q_j\|_2^2.
\end{align*}
Here we use completeness before passing to the limit. On $L$ the
identity $W^{1,2}_0=W^{1,2}$ by itself gives no approximation in
the norm $\|u\|_2+\|\Delta u\|_2$.

We now show that the equation $(1-\Delta)u=q$ on $L$ has at
most one solution in $W^{1,2}(L)$. Suppose that $w$ is the
difference of two solutions. By \seeitem{Lemma}{lem-dense} there
exist $\varphi_i\in C_c^\infty(L)$ such that
$\varphi_i\to w$ in $W^{1,2}(L)$. Consequently,
\begin{align*}
    0=\lim_i\int_L(w\varphi_i+\langle dw,d\varphi_i\rangle)
      =\|w\|_2^2+\|dw\|_2^2.
\end{align*}
This uniqueness will also allow us to apply the estimate in
\textbf{Section~\ref{sec-cover}} to functions whose Laplacian is given only
in the sense of distributions.

By the compactness argument used in proving \eqref{e7}, a subsequence
of $u_j\circ\Phi_j$ converges smoothly on compact subsets to a
solution of $(1-\Delta)u=q$. Since $\|q_j\|_2\to\|q\|_2$, by
exhaustion we obtain $\|\nabla^2u\|_2\leq\sqrt7\|q\|_2$ and
$\|u\|_{W^{1,2}}\leq\|q\|_2$.

For an arbitrary $q\in L^2(L)$, we choose $q_i\in C_c^\infty(L)$
converging to $q$ in $L^2$. Applying the above two estimates to
the differences of the corresponding solutions, we obtain convergence
in $W^{1,2}$ and convergence of their Hessians in $L^2$. By
distributional differentiation the latter limit is the Hessian of
the limiting solution. Finally, given $u$ as in the proposition, we
take $q=u-\Delta u$. By uniqueness the solution we have constructed
must coincide with $u$, which proves \eqref{e8}.
\end{proof}

Suppose now that the seven-dimensional hypersurface is the product
of a six-dimensional hypersurface $N$ and a line. The following lemma
allows us to apply the weighted estimate to $N$ itself even though
its induced metric may be incomplete at the axis.

\Needspace{6\baselineskip}
\begin{lemma}[The estimate on a six-dimensional factor]\label{lem-product}
Let $N^6$ be a connected smooth minimal hypersurface immersed without boundary in
$\mathbb{R}^7=\mathbb R^{7-k}\times\mathbb R^k$. Suppose that $N$
and $N\times\mathbb R$ are rotational immersions off the axis and
that $N\times\mathbb R$ is a smooth limit of complete stable
hypersurfaces as in \seeitem{Definition}{def-limit}. The product
line is perpendicular to $\mathbb R^7$.
Then $N$ is scalar stable. For every $1<p<p_0$ as in \seeitem{Proposition}{prp-fourth}
and every nonzero $0\leq h\in C_c^\infty(N)$, the potential $G=R_Nh$ of
\seeitem{Definition}{def-poisson} satisfies, for a universal constant $C$,
\begin{align}\label{e9}
    \int_N G^p\big(|\nabla A|^2+S^2+|\nabla^2\log G|^2+|\nabla\log G|^4\big)
    \leq C\int_N G^{p-2}h^2.
\end{align}
\end{lemma}

\Needspace{3\baselineskip}
\begin{proof}
Let $M=N\times\mathbb{R}_z$. Then the second fundamental form of
$M$ is $A_N\oplus0$. By the hypotheses on $M$ in
\seeitem{Definition}{def-limit}, its conformal metric is complete
and it admits the required approximation. Thus by
\seeitem{Proposition}{prp-inherit}, $M$ is scalar stable and satisfies \eqref{e7}.

We first pass the stability inequality to $N$. Given
$v\in C_c^\infty(N)$ and $0\ne\beta\in C_c^\infty(\mathbb{R})$, we
take $v(x)\beta(z/L)$ as a test function on $M$. Dividing the
resulting inequality by $L\int_{\mathbb{R}}\beta^2$, we obtain
\begin{align*}
    \int_N S_Nv^2\leq\int_N|\nabla_Nv|^2
    +\frac{\int_{\mathbb{R}}|\beta'|^2}{L^2\int_{\mathbb{R}}\beta^2}\int_Nv^2.
\end{align*}
For this computation, if $w(x,z)=v(x)\beta(z/L)$, then
\begin{align*}
    \int_M S_Mw^2&=L\|\beta\|_2^2\int_N S_N v^2,\\
    \int_M|\nabla_Mw|^2
    &=L\|\beta\|_2^2\int_N|\nabla_Nv|^2
      +L^{-1}\|\beta'\|_2^2\int_N v^2.
\end{align*}
Indeed, $\partial_z w=L^{-1}v\beta'(z/L)$, and $z=Ls$
gives $dz=L\,ds$. Hence the term coming from differentiation in
$z$, after division, has a factor $L^{-2}$. Letting $L\longrightarrow\infty$,
we obtain the stability inequality on $N$.

\phantomsection\label{calc-10}%
We now prove \eqref{e9}. If we multiply $G$ by a
cutoff in the $z$ variable, the second derivative of the cutoff
introduces a term of undetermined sign in the equation. To preserve
the nonnegativity of the source, we multiply $h$ by the cutoff
before solving the equation. More precisely, for $L\geq1$ let
$0\leq\beta_L\leq1$ be smooth in $z$, nondecreasing in $L$,
equal to one for $|z|\leq L$ and zero for $|z|\geq L+1$. Put
\[
 U_L=R_M(h\beta_L).
\]
For example, take $\beta_L(z)=\beta_0(|z|-L)$, where
$\beta_0$ is a smooth nonincreasing function equal to one on
$(-\infty,0]$ and zero on $[1,\infty)$. It is constant near
$z=0$, so the absolute value causes no loss of smoothness.
By \seeitem{Lemma}{lem-positive}, $U_L>0$ and $U_L$ is
nondecreasing with respect to $L$.

We claim that $U_L(x,z)\leq G(x)$ for all $(x,z)\in M$.
Indeed, since $-\Delta_M G=h\geq h\beta_L$, $G$ is a positive
supersolution on $M$. However, $G$ need not have finite energy
on $M$, so we first compare the two functions on bounded domains.

To prove the comparison, solve the Dirichlet problem for $h\beta_L$ with zero boundary
values on a smooth relatively compact domain $D\subset M$. The solution $U_{L,D}$
satisfies $U_{L,D}\leq G$ by the maximum principle. Its extension by zero is the
orthogonal projection of $U_L$ in $\mathcal D(M)$ onto the closure of
$C_c^\infty(D)$. Indeed the weak equations agree on every test in $D$. Along an
increasing smooth exhaustion these subspaces have dense union. Thus $U_{L,D}\to U_L$ in
energy and in $L^{14/5}(M)$. An almost everywhere convergent subsequence gives $U_L\leq
G$ almost everywhere, hence everywhere by continuity. The argument applies to any smooth
nonnegative supersolution and also on $N$.

Since $U_L$ is nondecreasing and bounded above by $G$, interior
elliptic estimates imply that $U_L$ converges smoothly on compact
subsets to a function $U$. We show that $U(x,z)=G(x)$.
For any fixed $t\in\mathbb{R}$, translation by $t$ in the $z$
direction preserves the product metric and the energy space. Comparing
the translated sources, we obtain, for all sufficiently large $L$,
\begin{align*}
    U_{L-|t|-2}(x,z)\leq U_L(x,z+t)\leq U_{L+|t|+2}(x,z).
\end{align*}
For the first inequality, positivity of $\beta_{L-|t|-2}(z)$
implies $|z|<L-|t|-1$, hence $|z+t|<L$ and
$\beta_L(z+t)=1$. For the second, positivity of
$\beta_L(z+t)$ gives $|z|<L+1+|t|$, where the larger cutoff
equals one. The solution operator commutes with translations since
the change of variables $z\mapsto z+t$ preserves the weak equation
and its solution is unique.
Letting $L\longrightarrow\infty$ in the above inequalities, we have
$U(x,z+t)=U(x,z)$ for all $t\in\mathbb{R}$. Hence $U$ is
independent of $z$. Since $\beta_L=1$ on every fixed compact
interval for all sufficiently large $L$, we obtain
$-\Delta_N U=h$. Applying the above Dirichlet comparison on $N$
gives $G\leq U$. On the other hand, $U_L\leq G$ implies $U\leq G$.
Consequently $U=G$.

Furthermore, for fixed $|s|<1$, taking $t=sL$ in the comparison
of the sources, we obtain, for all sufficiently large $L$,
\begin{align*}
    U_{L(1-|s|)-2}(x,z)\leq U_L(x,z+sL)\leq U_{L(1+|s|)+2}(x,z).
\end{align*}
Both outer terms converge to $G(x)$. The middle term also converges smoothly on compact
sets by interior estimates, since the translated source there is eventually $h(x)$.

We now apply \eqref{e7} to
$U_L$, and divide both sides by $2L$. By the change of variables
$z=sL$, the average over $[-L,L]$ becomes
$\tfrac12\int_{-1}^1 ds$. For each $|s|<1$ the distance from
$sL$ to the nearer endpoint is $(1-|s|)L\longrightarrow\infty$.
Hence the above comparison gives the limit of the potential for
almost every $s\in[-1,1]$, and convergence at $s=\pm1$ is
unnecessary. Since $p-2<0$, to pass to the limit on the right hand
side we still need a positive lower bound for $U_L$ on the support
of $h\beta_L$, including the two end intervals.

Choose nonzero smooth bumps $0\leq b_\pm\leq1$ supported in $(2,3)$ and $(-3,-2)$,
respectively. For $L\geq3$ and $0\leq z\leq L+1$, $\beta_L(z+t)=1$ on
$\operatorname{supp}b_-$. For $-L-1\leq z\leq0$ this holds on
$\operatorname{supp}b_+$. Translation and order preservation give
\begin{align*}
    U_L(x,z)\geq c_h:=
    \min_{\substack{x'\in\operatorname{supp}h\\ \sigma\in\{+,-\}}}
    R_M(hb_\sigma)(x',0)>0
    \qquad(x\in\operatorname{supp}h,\ |z|\leq L+1).
\end{align*}
For instance, when $0\leq z\leq L+1$ and $-3<t<-2$, one has
$-L\leq-3<z+t<L-1$. Hence the translated source
$h(x)\beta_L(z+t)$ dominates $h(x)b_-(t)$ for all $t$.
Evaluate the comparison of their potentials at $t=0$. Reflecting
the two intervals gives the other bound. The fixed positive minimum
therefore controls even the unit-width transition at each end.
Here positivity follows from \seeitem{Lemma}{lem-positive} and compactness. After setting $z=sL$ we have
\begin{align*}
    U_L(x,sL)^{p-2} h(x)^2\beta_L(sL)^2
    \leq c_h^{p-2}h(x)^2\mathbf1_{[-2,2]}(s).
\end{align*}
For $|s|<1$ the left side tends to $G(x)^{p-2}h(x)^2$, and for $|s|>1$ it eventually
vanishes. Dominated convergence yields
\begin{align*}
    \lim_{L\longrightarrow\infty}\frac1{2L}\int_M U_L^{p-2}(h\beta_L)^2
    =\frac12\int_{-1}^1 ds\int_N G^{p-2}h^2
    =\int_N G^{p-2}h^2.
\end{align*}
On the left hand side, since the integrand is nonnegative, it suffices
to integrate over $|z|<L$. For any fixed $|s|<1$ the derivatives
at $(x,sL)$ are those of $U_L(x,z+sL)$ at $(x,0)$.
Since these translated functions converge smoothly to $G(x)$, all
derivatives involving the line direction tend to zero. Moreover,
$A_M=A_N\oplus0$, so the curvature terms are precisely those of
$N$. Applying Fatou's lemma in $x,s$, we obtain \eqref{e9}.
\end{proof}

\Needspace{7\baselineskip}

\section{Rigidity of the six-dimensional factor}\label{sec-factor}

In this section we prove that the second fundamental form of the
six-dimensional hypersurface $N$ in \seeitem{Lemma}{lem-product}
vanishes identically. Since $N$ may be incomplete after the rotation
axis is removed, we cannot apply the flatness theorem for complete
six-dimensional immersions directly. We shall use the estimate
\eqref{e9} to justify the limiting procedure at the axis.

To explain the main idea, suppose that $S=|A|^2\not\equiv0$, and
denote by $\lambda_*$ the largest number such that
$\lambda_*\int S\varphi^2\leq\int|\nabla\varphi|^2$ for every
$\varphi\in C_c^\infty(N)$. In the following two lemmas we use the
geometry of $N$ to estimate $\int S^2G^p$ in terms of
$\int G^{p-2}(-\Delta G-\mu SG)^2$. We shall see that this estimate
holds even for some $\mu>\lambda_*$.

On the other hand, if there were a positive solution $G$ of
$-\Delta G=\mu SG$ for such a $\mu$, then multiplying the equation
by $\varphi^2/G$ and integrating by parts, we would obtain
\begin{align*}
    \mu\int S\varphi^2
    =\int|\nabla\varphi|^2-
      \int|\nabla\varphi-\varphi\nabla\log G|^2
    \leq\int|\nabla\varphi|^2.
\end{align*}
Indeed, the equality follows by expanding
$\nabla(\varphi^2/G)=2(\varphi/G)\nabla\varphi-
(\varphi^2/G^2)\nabla G$ and completing the square. This contradicts
the definition of $\lambda_*$. In \seeitem{Lemma}{lem-iterate} we
shall use the above estimate to construct an increasing sequence of
positive functions for which the same argument gives a contradiction
upon passing to the limit. In particular, we will not need the
existence of an eigenfunction corresponding to $\lambda_*$.

\Needspace{6\baselineskip}
\subsection{A pointwise inequality}

In this subsection we establish a pointwise inequality which will
enable us to estimate $\lambda^2\int S^2G^p$ in terms of
$\int G^{p-2}(h-\mu SG)^2$, where $-\Delta G=h$ and $h$
is a prescribed compactly supported function. We use the vector field and
test function of Hong, Li and Wang~\cite[Proposition 2.2 and Sections 5--7]{HLW}.

In the application of the following lemma, $B$ and $C$ will be
the same multiples of the second fundamental form and its covariant
derivative, respectively, and $v=\nabla\log G$. In place of
$\nabla^2\log G$ we first consider an arbitrary symmetric matrix
$D$ with prescribed trace. This will allow us to correct the trace
of the Hessian without differentiating the error $h-\mu SG$.
The last term on the left of \eqref{e11} arises from differentiating
$f$ in the stability inequality. By introducing an auxiliary vector
we can complete the squares in $C$ and $D$ separately. Since the
inequality is pointwise, no integration or regularity assumption
enters its proof.

\Needspace{6\baselineskip}
\begin{lemma}[The six-dimensional tensor inequality]\label{lem-algebra}
In a six-dimensional Euclidean space let $B$ be a symmetric trace-free matrix and
$C$ a fully symmetric trace-free three-tensor. Set $C(B)_k=\sum_{ij}C_{ijk}B_{ij}$.
For a vector $v$ put
\[
 Q=|B|^2,\qquad P=|v|^2,\qquad f^2=3Q+2P,
\]
and assume $f^2>0$. Fix $0\leq\zeta\leq1$ and put
$a=9+46\zeta$, $b=38+28\zeta$.
Let $D$ be symmetric with $\operatorname{tr}D=-P-\zeta Q$.
Then there is a universal $c_0>0$ such that
\begin{equation}\label{e11}
 \begin{aligned}
 &72|D|^2-66D(v,v)+72 B^2:D
       -2a\, C(B)\cdot v+b(|C|^2-Q^2)\\
 &\quad+\big((64-12\zeta)Q-3P\big)\zeta Q
       +16\big((1-\zeta/2)Q-P/4\big)f^2\\
 &\quad-16\frac{|3C(B)+2Dv|^2}{f^2}
 \ \geq\ c_0\big(|C|^2+|D|^2+f^4\big).
 \end{aligned}
\end{equation}
Here $B^2:D$ denotes the Hilbert--Schmidt pairing.
\end{lemma}

\Needspace{3\baselineskip}
\begin{proof}
Denote the left hand side of \eqref{e11} by $\mathcal P$ and put
$Y=3C(B)+2Dv$. For any vector $u$, let $\mathcal P_u$ be the
expression obtained from $\mathcal P$ by replacing its last term
by $16f^2|u|^2-32Y\cdot u$. Then we have
\begin{align*}
    \mathcal P_u=\mathcal P+16f^2\left|u-\frac{Y}{f^2}\right|^2,
    \qquad \mathcal P=\min_u\mathcal P_u.
\end{align*}
Hence it suffices to establish the desired lower bound for
$\mathcal P_u$ uniformly in $u$. In the following we put
$U=|u|^2$, $V=v\cdot u$ and $w=av+48u$. Since
\[
 -32Y\cdot u=-96C(B)\cdot u-64Dv\cdot u,
\]
the sum of the terms linear in $C$ is $-2C(B)\cdot w$.
In particular, there is no term involving both $C$ and $D$.

\proofpart{Step~1.}\phantomsection\label{calc-11}%
We first complete the squares in $C$ and $D$, taking into account
their trace conditions. Denote by $g$ the Euclidean metric. The
symmetric trace-free part of $B\otimes w$ is given by
\begin{align*}
    T(w)_{ijk}=\frac{B_{ij}w_k+B_{jk}w_i+B_{ki}w_j}{3}
    -\frac{g_{ij}(Bw)_k+g_{jk}(Bw)_i+g_{ki}(Bw)_j}{12}.
\end{align*}
Indeed, tracing the two numerators over $i,j$ gives $2Bw$ and $8Bw$, respectively.
To see the second coefficient, the first metric term contributes
$6(Bw)_k$ and each of the other two contributes $(Bw)_k$.
The factor $1/12$ therefore cancels the trace $2Bw/3$ of the
symmetrized first term. Moreover, if $E$ is any symmetric trace-free
three-tensor, then by symmetry the three contractions of $E$ with
the first numerator are equal, whereas those with the second numerator
all vanish. Consequently,
\[
 E:T(w)=\sum_{ijk}E_{ijk}B_{ij}w_k.
\]
Take $E=T(w)$. Pairing the first numerator with $B_{ij}w_k$
gives three terms. The first is $\sum_{ijk} B_{ij}^2 w_k^2=Q|w|^2$.
The second is
\begin{align*}
    \sum_{ijk} B_{jk}w_i B_{ij}w_k
    =\sum_j\Big(\sum_i B_{ij}w_i\Big)\Big(\sum_k B_{jk}w_k\Big)
    =\sum_j(Bw)_j^2=|Bw|^2.
\end{align*}
Interchanging $i$ and $j$, we obtain the same value for the third term.
In the second numerator the term containing $g_{ij}$ vanishes
because $\operatorname{tr}B=0$. The term containing $g_{jk}$
is $\sum_{ij}(Bw)_iB_{ij}w_j=|Bw|^2$, and the term with
$g_{ki}$ gives the same value.
Since $T(w)$ is symmetric and trace-free, contracting with $B_{ij}w_k$ gives
\begin{align*}
    |T(w)|^2=\frac{Q|w|^2+2|Bw|^2}{3}-\frac{2|Bw|^2}{12}
    =\tfrac13 Q|w|^2+\tfrac12|Bw|^2.
\end{align*}
Likewise $C:T(w)=C(B)\cdot w$. Thus the terms involving $C$ are
\begin{align*}
    b|C|^2-2C(B)\cdot w
    =b|C-T(w)/b|^2-|T(w)|^2/b.
\end{align*}

We next consider the terms involving $D$. Let
$\alpha=11/12$, $\beta=8/9$ and
\begin{align*}
    K=B^2-\alpha v\otimes v-\tfrac{\beta}{2}(v\otimes u+u\otimes v).
\end{align*}
Then $72 D:K=72B^2:D-66D(v,v)-64Dv\cdot u$.
Here $D:(v\otimes u)=D:(u\otimes v)=Dv\cdot u$ by symmetry.
For any symmetric matrix $M$, the orthogonal decomposition into its
trace-free part $M_0$ and a multiple of $g$ gives
\begin{align*}
    M=M_0+\tfrac16(\operatorname{tr}M)g,\qquad
    |M|^2=|M_0|^2+\tfrac16(\operatorname{tr}M)^2.
\end{align*}
Indeed, $M_0:g=0$ and $|g|^2=6$. Applying this decomposition to
$M=D+K/2$ and using the prescribed value of $\operatorname{tr}D$,
we obtain, since $72/6=12$,
\begin{align*}
    72|D|^2+72D:K
    &=72|D+K/2|^2-18|K|^2\\
    &=72|(D+K/2)_0|^2-18|K|^2\\
    &\quad+12(-P-\zeta Q+\operatorname{tr}K/2)^2.
\end{align*}
The identities $|v\otimes u+u\otimes v|^2=2(PU+V^2)$ and
$B^2:(v\otimes u)=Bv\cdot Bu$ give
\begin{align*}
    \operatorname{tr}K&=Q-\alpha P-\beta V,\\
    |K|^2&=\operatorname{tr}(B^4)+\alpha^2P^2+
       \tfrac{\beta^2}{2}(PU+V^2)\\
    &\quad-2\alpha|Bv|^2-2\beta Bv\cdot Bu+2\alpha\beta PV.
\end{align*}
For the cross term in the last summand, use
$(x\otimes y):(z\otimes t)=(x\cdot z)(y\cdot t)$. This gives
$(v\otimes v):(v\otimes u+u\otimes v)=2PV$.
The same rule gives $2PU+2V^2$ for the squared norm above.

\proofpart{Step~2.}
We claim that $\operatorname{tr}(B^4)\leq7Q^2/10$. Let
$b_1,\ldots,b_6$ be the eigenvalues of $B$. Since
$\sum_i b_i=0$, we have
$b_i^2=(\sum_{j\ne i}b_j)^2\leq5(Q-b_i^2)$, that is,
$b_i^2\leq5Q/6$ for all $i$. Summing $b_i^4\leq(5Q/6)b_i^2$
would give $\operatorname{tr}(B^4)\leq5Q^2/6$, which is insufficient
in view of the coefficient $-18$ of $\operatorname{tr}(B^4)$
in $-18|K|^2$.

To improve this estimate, for $i\ne j$ we add
$c(b_i^2+b_j^2)+dQ$ to $b_i b_j$ and choose $c,d$ so that the
sum over $j\ne i$ vanishes for every $i$. This sum is equal to
\[
 -b_i^2+c(4b_i^2+Q)+5dQ.
\]
Equating both coefficients to zero gives $c=1/4$ and $d=-1/20$.
Accordingly, we put
\begin{align*}
    L_{ij}=b_i b_j+(b_i^2+b_j^2)/4-Q/20,\qquad i\ne j.
\end{align*}
Each row sums to zero, since
\begin{align*}
    \sum_{j\ne i} L_{ij}
    =-b_i^2+\tfrac14(5b_i^2+Q-b_i^2)-\tfrac14 Q=0.
\end{align*}
By symmetry the column sums also vanish. Summing over ordered pairs gives
\begin{align*}
    0\leq\sum_{i\ne j}L_{ij}^2
    &=\sum_{i\ne j}b_i b_j L_{ij}\\
    &=Q^2-\sum_i b_i^4-\tfrac12\sum_i b_i^4+\tfrac1{20}Q^2
    =\tfrac{21}{20}Q^2-\tfrac32\sum_i b_i^4.
\end{align*}
It follows that $\operatorname{tr}(B^4)\leq7Q^2/10$, as claimed.
Here the first equality follows from the vanishing of the row and
column sums, which implies
$\sum_{i\ne j}L_{ij}(b_i^2+b_j^2)=\sum_{i\ne j}L_{ij}=0$.
The three sums needed in the second equality are
\begin{align*}
    \sum_{i\ne j} b_i^2 b_j^2&=\sum_i b_i^2(Q-b_i^2)=Q^2-\sum_i b_i^4,\\
    \sum_{i\ne j} b_i^3 b_j&=\sum_i b_i^3(-b_i)=-\sum_i b_i^4,\\
    \sum_{i\ne j} b_i b_j&=\sum_i b_i(-b_i)=-Q.
\end{align*}
The middle sum occurs twice, once for each order of the exponents.

\proofpart{Step~3.}\phantomsection\label{calc-12}%
We now show that after subtracting $b|C-T(w)/b|^2$ and
$72|(D+K/2)_0|^2$ from $\mathcal P_u$, the remaining expression
is bounded below by a positive constant times
$Q^2+P^2+PU+Q(P+U)$. By the calculation in \textbf{Step~1}, we have
\begin{align*}
    -P-\zeta Q+\tfrac12\operatorname{tr}K
    =(\tfrac12-\zeta)Q-(1+\tfrac\alpha2)P-\tfrac\beta2 V.
\end{align*}
For simplicity, put $m=1/2-\zeta$ and $l=1+\alpha/2=35/24$
in the following calculation. The remaining expression is equal to
$-|T(w)|^2/b+R_1+R_2+R_3$, where $R_1$ consists of the terms
in $\mathcal P_u$ independent of $C,D$, $R_2$ comes from the
trace, and $R_3=-18|K|^2$. More precisely,
\begin{align*}
    R_1={}&-bQ^2+(64-12\zeta)\zeta Q^2-3\zeta PQ\\
          &+(48-24\zeta)Q^2+(20-16\zeta)PQ-8P^2+48QU+32PU,\\
    R_2={}&12(mQ-lP-\beta V/2)^2\\
        ={}&12m^2Q^2+12l^2P^2+3\beta^2V^2\\
           &-24mlPQ-12m\beta QV+12l\beta PV,\\
    R_3={}&-18\operatorname{tr}(B^4)-18\alpha^2P^2-9\beta^2(PU+V^2)\\
          &+36\alpha|Bv|^2+36\beta Bv\cdot Bu-36\alpha\beta PV.
\end{align*}
For example, the second line of $R_1$ is the expansion of
$16((1-\zeta/2)Q-P/4+U)(3Q+2P)$.
The following list gives the coefficients of the mixed terms in the sum.
\begin{align*}
    PQ&\colon\quad 20-19\zeta-24ml
         =20-19\zeta-35(1/2-\zeta)=5/2+16\zeta,\\
    QV&\colon\quad -12m\beta=(16/3)(2\zeta-1),\\
    PV&\colon\quad 12l\beta-36\alpha\beta
          =(8/9)(35/2-33)=-124/9,\\
    PU&\colon\quad 32-9\beta^2=224/9,\qquad
    V^2\colon\quad 3\beta^2-9\beta^2=-128/27.
\end{align*}
Since $36\alpha=33$ and $36\beta=32$, applying \textbf{Step~2} to the
term $-18\operatorname{tr}(B^4)$, we conclude that the remaining
expression is bounded below by
\begin{align*}
    &\tfrac25 Q^2+\tfrac{115}{48}P^2-\tfrac{124}{9}PV
           +\tfrac{224}{9}PU-\tfrac{128}{27}V^2\\
    &\quad+Q\big((\tfrac52+16\zeta)P
         +\tfrac{16}{3}(2\zeta-1)V+48U\big)
         +33|Bv|^2+32 Bv\cdot Bu-\frac{|T(w)|^2}{b}.
\end{align*}
For example, the coefficients of $Q^2$ and $P^2$ are, respectively,
\begin{align*}
    -b+(64-12\zeta)\zeta+48-24\zeta-18\cdot\tfrac7{10}
      +12(1/2-\zeta)^2&=\tfrac25,\\
    -18\alpha^2+12(1+\alpha/2)^2-8&=\tfrac{115}{48}.
\end{align*}
We consider the two lines of this lower bound separately. Since
$V^2\leq PU$ and $224/9-128/27=544/27$, the first line, after
subtracting $2Q^2/5$, is bounded below by
\begin{align*}
    \tfrac{115}{48}P^2-2\cdot\tfrac{62}{9}P\sqrt{PU}
        +\tfrac{544}{27}PU.
\end{align*}
This quadratic form in $P$ and $\sqrt{PU}$ has positive determinant,
\begin{align*}
    \tfrac{115}{48}\cdot\tfrac{544}{27}-(\tfrac{62}{9})^2=\tfrac{22}{27}>0.
\end{align*}
Its first diagonal entry $115/48$ is positive, so both eigenvalues
are positive. Taking the smaller eigenvalue as $c$, we see that
this line is at least $2Q^2/5+c(P^2+PU)$.

We next estimate the second line. Suppose first that $Q>0$ and put
$t_i=b_i^2/Q$. By \textbf{Step~2}, $0\leq t_i\leq5/6$. In an orthonormal
basis of eigenvectors of $B$, we have
\[
 \begin{gathered}
 |Bv|^2=Q\sum_i t_i v_i^2,\qquad
 Bv\cdot Bu=Q\sum_i t_i v_i u_i,\\
 |T(w)|^2=Q\sum_i(1/3+t_i/2)(a v_i+48u_i)^2.
 \end{gathered}
\]
Also $P=\sum_i v_i^2$, $U=\sum_i u_i^2$ and $V=\sum_i v_i u_i$.
Thus the second line of the lower bound is $Q\sum_i q_{t_i}(v_i,u_i)$, where
\begin{align*}
    q_t(x,y)&=A_t x^2+2D_txy+48y^2-\tfrac{H_t}{b}(a x+48y)^2,\\
    A_t&=\tfrac52+16\zeta+33t,\quad
    D_t=\tfrac83(2\zeta-1)+16t,\quad H_t=\tfrac13+t/2.
\end{align*}
We claim that $q_t(x,y)\geq c(x^2+y^2)$ for some $c>0$ independent
of $t$ and $\zeta$ in the indicated ranges. To this end, fix $x,y$.
The function $q_t(x,y)$ is affine in $t$ and concave in $\zeta$.
Indeed, putting $L=ax+48y$, we see that both $L$ and $b$ are
affine in $\zeta$. By the quotient rule and $L''=b''=0$, we have
\begin{align*}
    \left(\frac{L^2}{b}\right)'&=\frac{2LL'}{b}-\frac{L^2 b'}{b^2},\\
    \left(\frac{L^2}{b}\right)''
    &=\frac{2(L')^2}{b}-\frac{4LL'b'}{b^2}+\frac{2L^2(b')^2}{b^3}
    =\frac{2(bL'-Lb')^2}{b^3}\geq0.
\end{align*}
Since $-H_t<0$, the asserted concavity follows. Hence it suffices to
consider the four pairs $(t,\zeta)$ with $t=0,5/6$ and $\zeta=0,1$.
Since $48H_t\leq36<38\leq b$, the coefficient $48(1-48H_t/b)$
of $y^2$ is positive. It remains to verify that the determinant is
positive. Putting $h_0=H_t/b$ and $s=1-48h_0$, we obtain the
following matrix and determinant,
\begin{align*}
    M_t&=
    \begin{pmatrix}
    A_t-h_0a^2&D_t-48h_0a\\
    D_t-48h_0a&48s
    \end{pmatrix},\\
    \det M_t
    &=48s(A_t-h_0a^2)-(D_t-48h_0a)^2\\
    &=48s A_t-D_t^2+96h_0aD_t-48h_0a^2\\
    &=s(48 A_t-D_t^2)-48h_0(a-D_t)^2.
\end{align*}
Here $s+48h_0=1$ cancels the terms quadratic in $h_0$.
Thus the determinant divided by $1-48H_t/b$ is
\begin{align*}
    48 A_t-D_t^2-\frac{48H_t}{b-48H_t}(a-D_t)^2.
\end{align*}
The entries for the four substitutions are
\[
 \begin{array}{c|c|rrrrr}
 t&\zeta&A_t&D_t&a&b&48H_t\\ \hline
 0&0&5/2&-8/3&9&38&16\\
 0&1&37/2&8/3&55&66&16\\
 5/6&0&30&32/3&9&38&36\\
 5/6&1&46&16&55&66&36
 \end{array}
\]
For example, at $(t,\zeta)=(0,1)$ the quotient is
\begin{align*}
    48\cdot\tfrac{37}{2}-(\tfrac83)^2
    -\tfrac{16}{66-16}(55-\tfrac83)^2
    =888-\tfrac{64}{9}-\tfrac8{25}\tfrac{157^2}{9}
    =\tfrac{112}{25}.
\end{align*}
For rows $t=0,5/6$ and columns $\zeta=0,1$, the four values are
\[
 \begin{pmatrix}
 1376/99&112/25\\
 11486/9&634/5
 \end{pmatrix}.
\]
All four forms are positive definite. Indeed, completing the square
in $y$ writes the form as
\begin{align*}
    48s\left(y+\frac{D_t-48h_0a}{48s}x\right)^2
    +\frac{\det M_t}{48s}x^2.
\end{align*}
Let $c>0$ be the smallest of the four least eigenvalues. For $t=0$
and $t=5/6$, by concavity in $\zeta$ the value of $q_t(x,y)$ is
bounded below by the convex combination of its values at $\zeta=0,1$
with weights $1-\zeta,\zeta$. Hence $q_t(x,y)\geq c(x^2+y^2)$
for both values of $t$. Since the dependence on $t$ is affine,
interpolation with weights $1-6t/5,6t/5$ gives the same inequality
for all $0\leq t\leq5/6$, proving the claim. Summing over $i$ gives
the lower bound $cQ(P+U)$ for the second line. If $Q=0$, both
sides of this last inequality vanish. This completes \textbf{Step~3}.

\proofpart{Step~4.}
It remains to estimate $|C|^2$, $|D|^2$ and $f^4$. By Steps 1
and 3, $\mathcal P_u$ is bounded below by the two completed squares
plus a positive multiple of $Q^2+P^2+PU+Q(P+U)$. On the other hand,
from the definitions of $T(w)$ and $K$, we have
\begin{align*}
    |T(w)|^2\leq c_1Q(P+U),\qquad |K|^2\leq c_1(Q^2+P^2+PU)
\end{align*}
for a universal $c_1$. In detail,
\begin{align*}
    |T(w)|^2&\leq (1/3+5/12)Q|w|^2
         \leq \tfrac34 Q(2a^2P+2\cdot48^2U),\\
    |K|&\leq |B^2|+\alpha P+\beta\sqrt{PU}
          \leq Q+\alpha P+\beta\sqrt{PU}.
\end{align*}
Here we have used $a\leq55$ and
$(x+y+z)^2\leq3(x^2+y^2+z^2)$. Since
$D_0=(D+K/2)_0-K_0/2$ and $|K_0|\leq|K|$, the inequalities
\begin{align*}
    |C|^2&\leq2|C-T(w)/b|^2+2|T(w)|^2/b^2,\\
    |D|^2&\leq2|(D+K/2)_0|^2+\tfrac12|K|^2+\tfrac16(\operatorname{tr}D)^2
\end{align*}
imply that $|C|^2+|D|^2$ is bounded above by a universal multiple
of $\mathcal P_u$. Here we have used
$(\operatorname{tr}D)^2\leq2(P^2+Q^2)$. Since $f^4\leq13(Q^2+P^2)$,
the same conclusion holds for $f^4$. Taking $u=Y/f^2$, we obtain
\eqref{e11}.
\end{proof}

\Needspace{6\baselineskip}
\subsection{An estimate with a source}

In this subsection we apply \seeitem{Lemma}{lem-algebra} to the equation
$-\Delta G=h$. Suppose that the stability inequality holds with
coefficient $(1-d)\lambda$. We will show that the weighted integral
of $(h-\mu SG)^2$ gives an upper bound for
$\lambda^2\int S^2G^p$, uniformly for $0\leq\mu\leq\lambda$. In particular, $\mu$ may exceed
$(1-d)\lambda$. The fact that $c_0>0$ in \eqref{e11} will allow
us to choose $d>0$ independently of $\lambda$. This observation
will be essential in the proof of \seeitem{Proposition}{prp-vertical}.

\Needspace{6\baselineskip}
\begin{lemma}[The six-dimensional estimate with a source]\label{lem-residual}
Let $N$ satisfy the hypotheses of \seeitem{Lemma}{lem-product}.
Use the notation of \seeitem{Definition}{def-poisson}.
There are universal constants $p\in(1,2)$, $d\in(0,1)$ and $C<\infty$
with the following property. Suppose $\lambda\geq1$ satisfies
\begin{align*}
    (1-d)\lambda\int S\varphi^2\leq\int|\nabla\varphi|^2
    \qquad(\varphi\in C_c^\infty(N)).
\end{align*}
Let $0\leq\mu\leq\lambda$ and $G=R_N h$ for a nonzero $0\leq h\in C_c^\infty(N)$.
Then
\begin{align}\label{e10}
    \lambda^2\int S^2G^p
    \leq C\int G^{p-2}(h-\mu SG)^2.
\end{align}
\end{lemma}

\Needspace{3\baselineskip}
\begin{proof}
Let $N$ be the rotational immersion of \seeitem{Lemma}{lem-product}.
By \seeitem{Definition}{def-poisson} and \seeitem{Lemma}{lem-positive},
$G$ is smooth and strictly positive on $N$. In the following we
shall choose $p$ in the interval $(1,p_0)$ given by
\seeitem{Proposition}{prp-fourth}. Let $\zeta=\mu/\lambda$ and put
\[
 \begin{gathered}
 b=\log G,\quad v=\nabla b,\quad P=|v|^2,\quad H=\nabla^2b,\\
 F=h/G-\mu S,\quad f=(3\lambda S+2P)^{1/2},\quad
 B=\lambda|\nabla A|^2+|H|^2+f^4 .
 \end{gathered}
\]
Then $\Delta b=G^{-1}\Delta G-P=-P-\mu S-F$.
The parameter $\zeta$ is constant.
In this proof $B$ denotes a scalar sum of nonnegative terms.
Its last term gives
\begin{align*}
    B\geq (3\lambda S+2P)^2\geq9\lambda^2 S^2,\qquad
    G^p F^2=G^{p-2}(h-\mu SG)^2.
\end{align*}
Hence it suffices to show that $\int G^p B\leq C\int G^pF^2$
for some constant $C$ independent of $\lambda$ and $\mu$.

\proofpart{Step~1.}
We first obtain a pointwise lower bound under a prescribed trace
condition. For any symmetric matrix $D$, on the set $\{f>0\}$
we define
\begin{align*}
    T(D)&=\frac{3\lambda\nabla S+4Dv}{2f},\\
    \mathcal P(D)&=72|D|^2-66D(v,v)+72\lambda A^2:D
          +72(\lambda-1)|Av|^2\\
    &\quad-(9+46\zeta)\lambda\langle\nabla S,v\rangle
          +(38+28\zeta)\lambda(|\nabla A|^2-S^2)\\
    &\quad+\big((64-12\zeta)\lambda S-3P\big)\mu S\\
    &\quad+16\big((1-\zeta/2)\lambda S-P/4\big) f^2-16|T(D)|^2.
\end{align*}
Suppose that $\operatorname{tr}D=-P-\mu S$. Since $N$ is minimal,
by the Codazzi equations $\nabla A$ is fully symmetric and trace-free.
Hence we can apply \seeitem{Lemma}{lem-algebra} with the matrix
$\sqrt\lambda\,A$ and the three-tensor $\sqrt\lambda\,\nabla A$.
In the notation of that lemma we have
\begin{align*}
    Q=\lambda S,\qquad \zeta Q=\mu S,\qquad
    C(B)_k=\lambda\sum_{ij}(\nabla_k A_{ij})A_{ij}
          =\tfrac{\lambda}{2}\nabla_k S.
\end{align*}
For example, the last fraction of \eqref{e11} uses
\begin{align*}
    \frac{3C(B)+2Dv}{f}=\frac{(3\lambda/2)\nabla S+2Dv}{f}=T(D)
\end{align*}
with $B$ here understood as the matrix of the tensor lemma.
The term $b(|C|^2-Q^2)$ in that lemma becomes
$(38+28\zeta)(\lambda|\nabla A|^2-\lambda^2 S^2)$.
The difference between $\mathcal P(D)$ and the left side of \eqref{e11} is
\begin{align*}
    72(\lambda-1)|Av|^2+(38+28\zeta)(\lambda^2-\lambda)S^2\geq0.
\end{align*}
Consequently
\begin{align*}
    \mathcal P(D)\geq c_0(\lambda|\nabla A|^2+|D|^2+f^4)
\end{align*}
uniformly in $\lambda,\zeta$ under this trace condition.

\proofpart{Step~2.}\phantomsection\label{calc-13}%
We next express $\mathcal P(H)$ in terms of a divergence and the
quantities occurring in the stability inequality. Since
$\operatorname{div}(Gv)=\Delta G=-h$, differentiation of the weight
$G$ cancels the term $-P$ in $\Delta b$. To use this fact, we
consider the following vector field,
\begin{align*}
    V={}&36\nabla P+72\lambda A^2v+3P v
        +(19+14\zeta)\lambda\nabla S\\
      &-(64-12\zeta)\lambda S v+72 F v.
\end{align*}
Write $\operatorname{div}_G V=G^{-1}\operatorname{div}(GV)
=\operatorname{div}V+\langle v,V\rangle$.
Since $\nabla P=2Hv$, differentiating the definition of $f$ gives
\begin{align*}
    2f\nabla f=3\lambda\nabla S+2\nabla P=3\lambda\nabla S+4Hv,
    \qquad T(H)=\nabla f\quad\textnormal{where } f>0.
\end{align*}
We first compute the contributions of $\langle v,V\rangle$ to
the weighted divergence. By the Bochner identity we have
\begin{align*}
    \tfrac12\Delta P
    &= |H|^2+\langle v,\nabla\Delta b\rangle-|Av|^2\\
    &= |H|^2-2H(v,v)-\mu\langle v,\nabla S\rangle
       -\langle v,\nabla F\rangle-|Av|^2.
\end{align*}
Adding $\langle v,\nabla P\rangle/2=H(v,v)$ leaves a single
$-H(v,v)$. For the matrix term, at a point in a geodesic orthonormal
frame we have
\begin{align*}
    \nabla_i (A_{i\ell}A_{\ell j}v_j)
    &=(\nabla_i A_{i\ell})A_{\ell j}v_j
      + A_{i\ell}(\nabla_i A_{\ell j})v_j
      + A_{i\ell}A_{\ell j}H_{ij}\\
    &=0+\tfrac12\langle\nabla S,v\rangle+A^2:H.
\end{align*}
The first term vanishes by $\nabla_i A_{i\ell}=\nabla_\ell\operatorname{tr}A=0$,
and Codazzi replaces $\nabla_i A_{\ell j}$ by $\nabla_j A_{i\ell}$.
The extra term $\langle v,A^2v\rangle$ equals $|Av|^2$.
Together with Simons' identity this gives
\begin{align*}
    \tfrac12\operatorname{div}_G(\nabla P)
      &= |H|^2-|Av|^2-H(v,v)\\
      &\quad-\mu\langle\nabla S,v\rangle-\langle\nabla F,v\rangle,\\
    \operatorname{div}_G(A^2v)
      &=\tfrac12\langle\nabla S,v\rangle+A^2:H+|Av|^2,\\
    \operatorname{div}_G(\nabla S)
      &=2|\nabla A|^2-2S^2+\langle\nabla S,v\rangle.
\end{align*}
For any scalar $a$,
\begin{align*}
    \operatorname{div}_G(av)=\langle\nabla a,v\rangle+a(\Delta b+P)
    =\langle\nabla a,v\rangle-a(\mu S+F).
\end{align*}
Applying this identity with $a=72F$, we see that the contribution
of $72Fv$ cancels the term $-72\langle\nabla F,v\rangle$ arising
from $36\nabla P$. Similarly, for $a=3P$ we obtain
$6H(v,v)-3P(\mu S+F)$. The coefficient of
$\langle\nabla S,v\rangle$ is therefore
\begin{align*}
    \lambda(-72\zeta+36+19+14\zeta-64+12\zeta)=-\lambda(9+46\zeta).
\end{align*}
For completeness the remaining scalar multiples of $v$ give
\begin{align*}
    \operatorname{div}_G(- (64-12\zeta)\lambda S v)
      &=-(64-12\zeta)\lambda\langle\nabla S,v\rangle\\
      &\quad +(64-12\zeta)\lambda S(\mu S+F),\\
    \operatorname{div}_G(72Fv)
      &=72\langle\nabla F,v\rangle-72F(\mu S+F).
\end{align*}
The coefficients of $H(v,v)$ and $|Av|^2$ are
$-72+6=-66$ and $-72+72\lambda=72(\lambda-1)$, respectively.
The undifferentiated terms from $3Pv$ and the two terms just computed
combine to
\begin{align*}
    \big((64-12\zeta)\lambda S-3P\big)(\mu S+F)-72F(\mu S+F).
\end{align*}
Since the term multiplying $\mu S$ in the first product already
occurs in $\mathcal P(H)$, collecting the above terms gives
\begin{align*}
    &\operatorname{div}_G V+16\big((1-\zeta/2)\lambda S-P/4\big)f^2-16|\nabla f|^2\\
    &\qquad=\mathcal P(H)+F\big((64-12\zeta)\lambda S-3P\big)-72F(\mu S+F).
\end{align*}

\proofpart{Step~3.}\phantomsection\label{calc-14}%
We now remove the trace condition of \textbf{Step~1}. Since
$\operatorname{tr}H=-P-\mu S-F$, we take $D=H+(F/6)g$,
where $g$ denotes the induced metric. Then
$\operatorname{tr}D=\Delta b+F=-P-\mu S$, so the estimate of
\textbf{Step~1} applies to $D$. On the other hand, since $|v|\leq f/\sqrt2$,
$\sqrt{\lambda S}\leq f/\sqrt3$ and
$|\nabla S|\leq2\sqrt S|\nabla A|$, we obtain
\begin{align*}
    |T(H)|\leq C(\sqrt\lambda|\nabla A|+|H|),\qquad
    T(D)-T(H)=\frac{Fv}{3f}.
\end{align*}
Indeed, on $\{f>0\}$ we have
\begin{align*}
    \frac{3\lambda|\nabla S|}{2f}
    \leq 3\sqrt{\lambda}\frac{\sqrt{\lambda S}}{f}|\nabla A|
    \leq \sqrt{3\lambda}|\nabla A|,
    \qquad
    \frac{2|Hv|}{f}\leq\sqrt2 |H|.
\end{align*}
The correction $D-H$ is a pure trace. Set $E=T(D)-T(H)$.
All terms in $\mathcal P$ independent of its argument cancel, leaving
\begin{align*}
    \mathcal P(D)-\mathcal P(H)
    &=72\left(\tfrac F3\operatorname{tr}H+\tfrac{F^2}6\right)
        -11FP+12\lambda FS\\
    &\quad-16\big(2\langle T(H),E\rangle+|E|^2\big).
\end{align*}
Here $g:g=6$, $g(v,v)=P$, $A^2:g=S$, and
$|\operatorname{tr}H|\leq\sqrt6 |H|$.
In particular $|T(D)-T(H)|\leq C|F|$. Using $|D-H|=|F|/\sqrt6$ we obtain
\begin{align*}
    |\mathcal P(D)-\mathcal P(H)|
    &\leq C|F|\big(|H|+P+\lambda S+|T(H)|+|F|\big)\\
    &\leq C|F|(\sqrt B+|F|).
\end{align*}
Moreover, $|D|^2\geq |H|^2/2-F^2/6$. Hence by \textbf{Step~1} we have
$\mathcal P(D)\geq(c_0/2)B-c_0F^2/6$. Substituting this estimate
into the identity in \textbf{Step~2} and using the preceding bound for
$|\mathcal P(D)-\mathcal P(H)|$, we see that the error terms are
bounded by $C(|F|\sqrt B+F^2)$. By Young's inequality,
\begin{align*}
    C|F|\sqrt B\leq \tfrac{c_0}{4}B+\tfrac{C^2}{c_0}F^2
\end{align*}
so the coefficient of $B$ is at least $c_0/4$.
Since $16d\lambda S f^2\leq(16d/3)f^4$, we can choose a universal
$d\in(0,1)$ satisfying $16d/3\leq c_0/8$. Consequently,
\begin{align}\label{e12}
    \operatorname{div}_G V+
    16\big((1-d-\zeta/2)\lambda S-P/4\big)f^2-16|\nabla f|^2
    \geq c B-C F^2.
\end{align}
So far we have proved \eqref{e12} on $\{f>0\}$. On $\{f=0\}$,
both $A$ and $v$ vanish, and their weak derivatives vanish almost
everywhere on this set. The same is true of $f$ and $V$.
Hence \eqref{e12} holds almost everywhere on $N$.

For later use we also observe that $|V|\leq C f(\sqrt B+|F|)$.
Indeed, $|\nabla P|\leq2|H|\sqrt P$ and
$\lambda|\nabla S|\leq2\sqrt{\lambda S}\sqrt\lambda|\nabla A|$.
Both are bounded by $C f\sqrt B$.
The terms involving $A^2v,Sv,Pv$, with their coefficients, have
size at most $C(\lambda S+P)\sqrt P\leq C f^3\leq C f\sqrt B$.
The last term has size $72|F|\sqrt P\leq C f|F|$.

\proofpart{Step~4.}
We are going to integrate \eqref{e12} and apply the stability
inequality. Given a compactly supported Lipschitz function $\phi$,
we take $\sqrt G\phi f$ as a test function. Indeed, since $f$ is
the norm of $(\sqrt{3\lambda}A,\sqrt2 v)$, this function is locally
Lipschitz. By smoothing in charts and using a partition of unity we
obtain convergence in $W^{1,2}$ with supports in a fixed compact
neighborhood. Since $S$ is bounded there, the potential terms also
converge.

To compute the Dirichlet integral of this test function, we put
$q=\sqrt G$ and $\psi=\phi f$. By the product rule we have
\begin{align*}
    |\nabla(q\psi)|^2
    &=q^2|\nabla\psi|^2+2q\psi\langle\nabla q,\nabla\psi\rangle
        +\psi^2|\nabla q|^2\\
    &=q^2|\nabla\psi|^2+\langle\nabla q,\nabla(q\psi^2)\rangle.
\end{align*}
Only $q\psi^2$ needs to have compact support for the integration
by parts. Also $q=e^{b/2}$, so
$\Delta q=q(\Delta b/2+P/4)$. We obtain
\begin{align*}
    \int|\nabla(\sqrt G\phi f)|^2
    &=\int G|\nabla(\phi f)|^2-\int\sqrt G\,\Delta\sqrt G\,\phi^2 f^2,\\
    -\frac{\Delta\sqrt G}{\sqrt G}&=-\tfrac12\Delta b-\tfrac14P
    =P/4+(\mu S+F)/2.
\end{align*}
The stability assumption therefore implies
\begin{align*}
    \int G\big((1-d)\lambda S-P/4-\mu S/2\big)\psi^2
    \leq \int G|\nabla\psi|^2+\tfrac12\int GF\psi^2.
\end{align*}
Use $\mu=\zeta\lambda$ and
\begin{align*}
    |\nabla(\phi f)|^2=\phi^2|\nabla f|^2+f^2|\nabla\phi|^2
      +\phi\langle\nabla(f^2),\nabla\phi\rangle.
\end{align*}
Moving the first term to the left gives
\begin{align*}
    &\int G\phi^2\big\{\big((1-d-\zeta/2)\lambda S-P/4\big)f^2-|\nabla f|^2\big\}\\
    &\quad\leq \int G\big(f^2|\nabla\phi|^2+
     \phi\langle\nabla(f^2),\nabla\phi\rangle+\tfrac12 F\phi^2 f^2\big).
\end{align*}
Multiplying \eqref{e12} by $G\phi^2$ and integrating by parts in
the divergence term, we obtain
\begin{align*}
    \int G\phi^2\operatorname{div}_G V=-2\int G\phi\langle V,\nabla\phi\rangle.
\end{align*}
Multiplying the preceding stability inequality by $16$, we obtain
an upper bound for the integral of the other two terms on the left
of \eqref{e12}. Combining these inequalities with the estimate for
$V$ in \textbf{Step~3} and using $|\nabla(f^2)|\leq 2f|\nabla f|\leq C f\sqrt B$
and $f^2\leq\sqrt B$, we have
\begin{align*}
    c\int G\phi^2 B
    &\leq C\int G(\phi^2 F^2+ f^2|\nabla\phi|^2)\\
    &\quad+C\int G\left\{|\phi|f|\nabla\phi|(\sqrt B+|F|)
                   +\phi^2|F|f^2\right\}.
\end{align*}
In the last line pair $|\phi|\sqrt B$ first with
$f|\nabla\phi|$ and then with $|\phi||F|$.
For the remaining product use
$2|\phi||F| f|\nabla\phi|\leq\phi^2F^2+f^2|\nabla\phi|^2$.
For every $\varepsilon>0$, Young's inequality gives
\begin{align*}
    |\phi|f|\nabla\phi|(\sqrt B+|F|)+\phi^2|F|f^2
    \leq\varepsilon\phi^2B+C_\varepsilon(\phi^2F^2+f^2|\nabla\phi|^2).
\end{align*}
Choosing $\varepsilon>0$ such that $C\varepsilon\leq c/2$,
subtracting $C\varepsilon\int G\phi^2 B$ from both sides and
dividing by the remaining positive coefficient, we obtain
\begin{align*}
    \int G\phi^2 B\leq C\int G(\phi^2 F^2+f^2|\nabla\phi|^2).
\end{align*}
In order to obtain the weight $G^p$ on the left hand side of \eqref{e10}, we take
$\phi=\eta G^{(p-1)/2}$, where $\eta$ is compactly supported
and Lipschitz. Then $G\phi^2=\eta^2G^p$ and
\begin{align*}
    \nabla\phi=G^{(p-1)/2}\big(\nabla\eta+\tfrac{p-1}{2}\eta v\big).
\end{align*}
By $|x+y|^2\leq2|x|^2+2|y|^2$ we get
\begin{align*}
    G f^2|\nabla\phi|^2
    \leq 2G^p f^2|\nabla\eta|^2+\tfrac12(p-1)^2G^p\eta^2Pf^2.
\end{align*}
Since $Pf^2\leq f^4/2$, the additional term is bounded above by
$C(p-1)^2\int G^p\eta^2 B$. Hence we may fix $p>1$ so close
to one that $p<p_0$ in \seeitem{Lemma}{lem-product} and the
coefficient $C(p-1)^2$ is less than $1/2$. Moving this term
to the left hand side, we obtain
\begin{align*}
    \int G^p\eta^2 B\leq C\int G^p(\eta^2 F^2+ f^2|\nabla\eta|^2).
\end{align*}

\proofpart{Step~5.}
It remains to let $\eta$ tend to one. To this end we first show
that $G^{p/2}f\in W^{1,2}(N)$. By \seeitem{Lemma}{lem-positive}
and the stability inequality in \seeitem{Lemma}{lem-product}, we have
\begin{align*}
    \int G^p f^2
    \leq 3\lambda\int|\nabla G^{p/2}|^2+2\int G^pP<\infty.
\end{align*}
Also $|\nabla(G^{p/2}f)|^2\leq C G^p B$.
Indeed,
\begin{align*}
    |\nabla(G^{p/2}f)|^2
    &=G^p|\nabla f+(p/2)fv|^2\\
    &\leq G^p(2|\nabla f|^2+(p^2/2)f^2P)\leq C G^p B.
\end{align*}
To see precisely where the earlier weighted estimate enters, use
\begin{align*}
    B\leq \lambda|\nabla A|^2+|H|^2+18\lambda^2 S^2+8P^2.
\end{align*}
It follows from \eqref{e9} of \seeitem{Lemma}{lem-product} that
$G^p B$ is integrable for every fixed finite $\lambda$, which
proves the assertion. Here we need only the finiteness of the integral.
The constants in the estimate of \textbf{Step~4} are independent of $\lambda$.
Moreover, since $G$ is positive on $\operatorname{supp}h$, the
same estimate \eqref{e9} gives
\begin{align*}
    \int G^p F^2\leq2\int G^{p-2}h^2+2\mu^2\int G^p S^2<\infty.
\end{align*}
Applying \seeitem{Lemma}{lem-dense} to $G^{p/2}f$ on the
rotational immersion of \seeitem{Definition}{def-limit}, we may choose
$\eta_i\to1$ locally uniformly with
\[
    \int_N G^p f^2|\nabla\eta_i|^2
       =\int_N (G^{p/2}f)^2|\nabla\eta_i|^2\longrightarrow0.
\]
Thus Fatou's lemma on the left and the dominated
convergence theorem on the right give \eqref{e10}, since
$B\geq f^4\geq9\lambda^2 S^2$ and $G^pF^2=G^{p-2}(h-\mu SG)^2$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{An iteration argument for the optimal stability constant}

In the preceding subsection we obtained \eqref{e10} for every
$0\leq\mu\leq\lambda$. We are now going to show that if such an
estimate holds on an interval extending beyond the best constant in
the stability inequality, then $S\equiv0$. For this argument we
only need the stability inequality and the properties of positive
potentials in the energy space $\mathcal D(N)$. Recall that
$\|u\|_{\mathcal D(N)}=\|\nabla u\|_2$ and that $R_N k$ denotes
the unique solution of $-\Delta U=k$ in this space.

\Needspace{6\baselineskip}
\begin{lemma}[Continuation using positive iterates]\label{lem-iterate}
Let $N$ be a connected scalar-stable minimal hypersurface of dimension at least three.
Use the notation of \seeitem{Definition}{def-poisson}. Suppose $S\not\equiv0$ and put
\begin{align*}
    \lambda_*=\inf_{\varphi\in C_c^\infty(N),\,\int S\varphi^2>0}
    \frac{\int |\nabla\varphi|^2}{\int S\varphi^2}.
\end{align*}
There are no fixed $1<p<2$, $B<\infty$ and $\Lambda>\lambda_*$
such that for every $0\leq\mu\leq\Lambda$ and every nonzero $0\leq k\in C_c^\infty(N)$
the potential $U=R_N k$ satisfies
\begin{align}\label{e13}
    I(U):=\int S^2 U^p
    \leq B\int U^{p-2}(k-\mu SU)^2.
\end{align}
\end{lemma}

\Needspace{3\baselineskip}
\begin{proof}
We proceed by contradiction. Suppose that \eqref{e13} holds for
some $1<p<2$, $B<\infty$ and $\Lambda>\lambda_*$. Increasing
$B$ if necessary, we may assume that $B\geq1$. By stability
$\lambda_*\geq1$, and by taking a nonzero test function supported
near a point where $S>0$ we obtain $\lambda_*<\infty$.
By the Cauchy--Schwarz inequality and completion, we have
\begin{align*}
    \left|\int S H\varphi\right|
    \leq\left(\int SH^2\right)^{1/2}\left(\int S\varphi^2\right)^{1/2}
    \leq\lambda_*^{-1}\|H\|_{\mathcal D(N)}\|\varphi\|_{\mathcal D(N)}.
\end{align*}
Indeed, if $H_i\in C_c^\infty(N)$ converges to $H$ in energy,
then by the definition of $\lambda_*$,
\begin{align*}
    \|\sqrt S(H_i-H_j)\|_2
    \leq\lambda_*^{-1/2}\|\nabla(H_i-H_j)\|_2.
\end{align*}
Hence $\sqrt S H_i$ has an $L^2$ limit. On each compact subset,
$S$ is bounded and $H_i\to H$ in $L^2$ by the Sobolev inequality.
This identifies the limit with $\sqrt S H$. Taking limits now proves
$\|\sqrt S H\|_2\leq\lambda_*^{-1/2}\|H\|_{\mathcal D(N)}$.
Applying this twice gives the displayed bilinear estimate.
Thus $T(H)=R_N(SH)$ defines a bounded operator on $\mathcal D(N)$
by \seeitem{Definition}{def-poisson}. It has norm at most $\lambda_*^{-1}$
and preserves order by \seeitem{Lemma}{lem-positive}.
Fix a nonzero $0\leq h\in C_c^\infty(N)$. Put $g=R_N h$.
Then $g$ is smooth and positive, so $C_h=\int g^{p-2}h^2<\infty$.
Taking $\mu=0$ in \eqref{e13} gives $I(g)\leq B C_h$.

For each $0\leq\mu<\lambda_*$, the equation
$-\Delta V=h+\mu SV$ in $\mathcal D(N)$ is equivalent to
$V=g+\mu T(V)$. Since $\|T\|\leq\lambda_*^{-1}$, the map
$H\mapsto g+\mu T(H)$ is a contraction with Lipschitz constant
at most $\mu/\lambda_*$. For $\mu>\lambda_*$, we shall estimate
the integrals $I$ of the successive iterates. However, even at the
first iteration, the source $h+\mu Sg$ need no longer have compact
support. We therefore establish the following claim.

\proofpart{Claim~I.}
Let $0\leq H\in\mathcal D(N)$ be smooth with $I(H)<\infty$.
Suppose $0<\mu\leq\Lambda$ and
\[
 U=g+\mu T(H)\geq H .
\]
Then we have
\begin{align}\label{e14}
    I(U)<\infty,\qquad I(U)\leq B\int U^{p-2}\{h+\mu S(H-U)\}^2.
\end{align}
The source $h+\mu SH$ need not have compact support.
We first approximate $U$ by potentials with compactly supported sources.

Local regularity gives smooth $U\geq g>0$.
Set $a=\mu H/U$, so $0\leq a\leq\mu$ and $-\Delta U=h+aSU$.
Choose smooth compactly supported cutoffs $0\leq\theta_j\leq1$
increasing to one and equal to one on an exhaustion by compact sets.
For each $j$ we construct an energy solution $U_j$ of
\begin{align*}
    -\Delta U_j=h+\theta_j a S U_j,\qquad g\leq U_j\leq U.
\end{align*}
The reason for introducing $\theta_j a$ is the following. The error
in \eqref{e13} for $U_j$ will be $h+(\theta_j a-\mu)S U_j$.
When we square the second term and multiply by $U_j^{p-2}$, the
resulting power of $U_j$ is $U_j^p\leq U^p$. Thus, even where
$U_j$ is small, we can estimate this term independently of $j$.

To construct $U_j$, we fix $j$, take $W_0=g$ and put
\[
 W_{m+1}=g+R_N(\theta_j a S W_m).
\]
The map on the right preserves order and sends $U$ to a function at most $U$.
More explicitly, its value at $g$ is at least $g$, and its value at
$U$ satisfies
\begin{align*}
    g+R_N(\theta_j aS U)
    \leq g+R_N(aS U)=g+\mu T(H)=U.
\end{align*}
If $W_{m-1}\leq W_m\leq U$, applying the map to all three terms
proves $W_m\leq W_{m+1}\leq U$.
Hence $g\leq W_m\leq W_{m+1}\leq U$.
For $\varphi\in\mathcal D(N)$ we have
\begin{align*}
    \left|\int\theta_j a S W_m\varphi\right|
    \leq\mu\left(\int SU^2\right)^{1/2}\left(\int S\varphi^2\right)^{1/2}
    \leq\frac{\mu}{\lambda_*}\|U\|_{\mathcal D(N)}\|\varphi\|_{\mathcal D(N)}.
\end{align*}
It follows that $\|W_{m+1}\|_{\mathcal D(N)}\leq
\|g\|_{\mathcal D(N)}+(\mu/\lambda_*)\|U\|_{\mathcal D(N)}$, uniformly in $m,j$.
Indeed, by the defining inner product for $R_N$, the norm of
$W_{m+1}-g$ is the supremum of the left side in the preceding
display over $\|\varphi\|_{\mathcal D(N)}\leq1$.
This bound uses the given upper function $U$ at each step.
It remains uniform in $m$ even if $\mu/\lambda_*>1$.

We now let $m\longrightarrow\infty$. By weak compactness in $\mathcal D(N)$,
a subsequence converges weakly in energy and hence weakly in
$L^2$ on compact subsets. On the other hand, since
$0\leq W_m\leq W_{m+1}\leq U$, the dominated convergence theorem
implies that $W_m$ converges strongly in $L^2$ on every compact
subset to its pointwise limit $U_j$. Consequently, the weak limit
must coincide with $U_j$. Passing to the limit against compactly
supported test functions, we obtain the desired equation for $U_j$.
By interior regularity $U_j$ is smooth.
In fact the iterates converge smoothly on compact sets.
The bound by $U$ first gives local bounds on the right sides of the iteration equations.
Interior $W^{2,q}$ estimates for $q>\dim N$ then give local $C^1$ bounds.
Repeating the interior estimates on smaller domains gives bounds of every order
for the tail of the sequence. The pointwise limit identifies every convergent subsequence.
Comparing the iterations for successive cutoffs also shows $U_j\leq U_{j+1}$.
In fact, the two schemes start at the same $g$, and
$\theta_j a S W\leq\theta_{j+1}a S W'$ whenever $0\leq W\leq W'$.
Induction orders the two iterates at every fixed $m$, after which we
let $m\longrightarrow\infty$.

Let $\widetilde U=\lim_j U_j$.
The same uniform bound gives $\widetilde U\in\mathcal D(N)$.
Compact tests show that $-\Delta\widetilde U=h+aS\widetilde U$.
On each relatively compact patch, $\theta_j=1$ for all sufficiently large $j$.
Since $0\leq U_j\leq U$, interior estimates again give smooth local convergence
to the representative of the weak limit.
Since $a$ is bounded, the above bilinear estimate allows us to
use any function in $\mathcal D(N)$ as a test function in the two
equations. Put $D=U-\widetilde U$. Then $D\geq0$ and
$-\Delta D=aSD$. Taking $D$ itself as a test function would give
$\int|\nabla D|^2=\int aSD^2$, which gives no contradiction when
$\sup a\geq\lambda_*$. We therefore multiply the equation for $D$
by $U$ and the equation for $U$ by $D$. Integrating, we obtain
\begin{align*}
    \int aSDU=\int\langle\nabla D,\nabla U\rangle=\int hD+\int aSUD.
\end{align*}
Since $0\leq a\leq\mu$, the two integrals involving $a$ are finite
by the bilinear estimate. Subtracting them, we obtain $\int hD=0$.
Since $D\geq0$, $h\geq0$ and $h\not\equiv0$, $D$ must vanish at
some point of $\{h>0\}$. Moreover, $\Delta D\leq0$ and $N$ is
connected. By the strong minimum principle we conclude that $D=0$,
that is, $U_j$ increases to $U$.

Now $k_j=h+\theta_j aS U_j$ is smooth, nonnegative, nonzero and
compactly supported. We first apply \eqref{e13} to $U_j=R_Nk_j$,
keeping the source $k_j$ fixed and taking the parameter in
\eqref{e13} to be zero. In this way we prove $I(U)<\infty$
before using this integral to dominate the error term. Indeed,
\begin{align*}
    U_j^{p-2}k_j^2
    \leq 2U_j^{p-2}h^2+2\theta_j^2 a^2 S^2 U_j^p.
\end{align*}
The first power is decreasing as a function of $U_j$, while the
second is increasing. Consequently $g$ controls the first term
and $U$ controls the second.
Since $g\leq U_j\leq U$ and $p<2$,
\begin{align*}
    \int U_j^{p-2}k_j^2
    &\leq2C_h+2\int a^2 S^2 U^p\\
    &=2C_h+2\mu^2\int S^2H^2U^{p-2}
    \leq2C_h+2\mu^2 I(H).
\end{align*}
Here $H^2U^{p-2}\leq H^p$ because $0\leq H\leq U$.
Fatou's lemma gives $I(U)<\infty$.
Next apply \eqref{e13} to $U_j$ with the given $\mu$.
Since $0\leq\theta_j a\leq\mu$,
\begin{align*}
    U_j^{p-2}(k_j-\mu S U_j)^2
    \leq 2g^{p-2}h^2+2\mu^2 S^2U^p.
\end{align*}
Since $I(U)<\infty$, the right hand side is integrable. Moreover,
as $j\longrightarrow\infty$ we have $k_j-\mu SU_j\to h+\mu S(H-U)$.
By the dominated convergence theorem on the right and the monotone
convergence theorem on the left, we obtain \eqref{e14}. This proves
\textbf{Claim~I} without assuming the existence of an inverse above the
stability threshold.

\proofpart{Claim~II.}\phantomsection\label{calc-15}%
For every $0<\nu<\lambda_*$, the solution
$V^{(\nu)}=g+\nu T(V^{(\nu)})$ satisfies $I(V^{(\nu)})<\infty$.

We first choose $0<\mu_0<\lambda_*$ so small that
$2B\mu_0^2<1/2$. For any such $\mu_0$ we take $V_0=g$ and
$V_{j+1}=g+\mu_0T(V_j)$. Since $T$ preserves order, the sequence
is nondecreasing. By \textbf{Claim~I}, $I(V_{j+1})<\infty$ at each step.
Using $0\leq V_{j+1}-V_j\leq V_{j+1}$ and $V_{j+1}\geq g$, we obtain
\[
 I(V_{j+1})\leq 2B C_h+2B\mu_0^2 I(V_{j+1}).
\]
In detail, in \eqref{e14} we set $H=V_j$ and $U=V_{j+1}$.
The inequality $(x-y)^2\leq2x^2+2y^2$ separates the $h$ term
from the difference term. These satisfy
\begin{align*}
    V_{j+1}^{p-2} h^2\leq g^{p-2}h^2,\qquad
    V_{j+1}^{p-2}(V_{j+1}-V_j)^2\leq V_{j+1}^p.
\end{align*}
Since $I(V_{j+1})$ is already known to be finite and
$1-2B\mu_0^2>1/2$, we may subtract the final term and divide.
Thus $I(V_{j+1})\leq4B C_h$ for all $j$.
Since $\mu_0\|T\|<1$, the iterates converge strongly in energy to
$V^{(\mu_0)}=g+\mu_0 T(V^{(\mu_0)})$.
For example, writing $\rho=\mu_0/\lambda_*<1$, we have
\begin{align*}
    \|V_{j+1}-V_j\|_{\mathcal D(N)}
    &\leq \rho^j\|V_1-V_0\|_{\mathcal D(N)},\\
    \|V_{j+m}-V_j\|_{\mathcal D(N)}
    &\leq \frac{\rho^j}{1-\rho}\|V_1-V_0\|_{\mathcal D(N)}
    \qquad(m\geq1).
\end{align*}
The first inequality follows by subtracting two successive recursions,
and the second by summing the geometric series. Completeness gives
a limit, and continuity of $T$ gives the fixed point equation.
Local $L^2$ convergence identifies this energy limit with the increasing
pointwise limit almost everywhere.
The limit is smooth by interior regularity and positive since it dominates $g$.
Monotone convergence gives $I(V^{(\mu_0)})<\infty$.

We next show how to increase the parameter. Choose $\delta>0$
such that $2B\Lambda^2\delta^2<1/2$. Suppose that for some
$0<\nu<\lambda_*$ we have already obtained $V^{(\nu)}$ with
$I(V^{(\nu)})<\infty$. For any
$\nu<\mu\leq\min((1+\delta)\nu,\Lambda)$, we put
\[
 V_0=V^{(\nu)},\qquad V_{j+1}=g+\mu T(V_j).
\]
Since $V_0=g+\nu T(V_0)$, we have
\begin{align*}
    V_1=V_0+(\mu-\nu)T(V_0)
        =(\mu/\nu)V_0-(\mu/\nu-1)g.
\end{align*}
Thus $V_0\leq V_1\leq(\mu/\nu)V_0$.
By order preservation and linearity,
\begin{align*}
    V_j\leq V_{j+1}\leq(1+\delta)V_j,\qquad
    0\leq V_{j+1}-V_j\leq\delta V_{j+1}.
\end{align*}
Here is the induction for the upper bound. If $V_j\leq(1+\delta)V_{j-1}$,
then
\begin{align*}
    V_{j+1}\leq g+(1+\delta)\mu T(V_{j-1})
             =(1+\delta)V_j-\delta g\leq(1+\delta)V_j.
\end{align*}
The lower bound follows from $V_0\leq V_1$ and order preservation.
Subtracting $V_j$ gives $V_{j+1}-V_j\leq\delta V_j\leq\delta V_{j+1}$.
Thus we have improved the previous difference estimate by a factor
of $\delta$, which can be chosen small independently of $\mu$.
Applying \textbf{Claim~I} at each step, we obtain
\begin{align*}
    I(V_{j+1})
    &\leq 2B C_h+2B\mu^2\int S^2 V_{j+1}^{p-2}(V_{j+1}-V_j)^2\\
    &\leq 2B C_h+2B\Lambda^2\delta^2 I(V_{j+1}).
\end{align*}
Consequently $I(V_{j+1})\leq4B C_h$ for all $j$. If $\mu<\lambda_*$,
then by the same contraction argument the sequence converges in energy
to $V^{(\mu)}$, and by monotone convergence $I(V^{(\mu)})<\infty$.
Given any $\mu_0<\nu<\lambda_*$, we divide
$[\log\mu_0,\log\nu]$ into intervals of length at most
$\log(1+\delta)$. Exponentiating their endpoints gives successive
parameters with ratios at most $1+\delta$. Thus after finitely many
applications of the above argument we obtain the assertion for $\nu$.
This proves \textbf{Claim~II}.

We now derive a contradiction. Fix
$\mu\in(\lambda_*,\min(\Lambda,(1+\delta/2)\lambda_*))$.
Choose $\nu\in(\mu_0,\lambda_*)$ sufficiently close to $\lambda_*$
so that $\mu/\nu\leq1+\delta$. By \textbf{Claim~II} we may start with
$V_0=V^{(\nu)}$ and repeat the preceding iteration at this value
of $\mu$. Although $\mu>\lambda_*$, the bound
$I(V_j)\leq4B C_h$ still holds for all the finite iterates. Putting
$V_\infty=\lim_j V_j$, possibly infinite, by the monotone convergence
theorem we obtain
\begin{align*}
    \int_{\{S>0\}} S^2 V_\infty^p
    =\lim_j I(V_j)\leq 4B C_h.
\end{align*}
Thus $V_\infty$ is finite almost everywhere on
$\{S>0\}$. It is positive there because $V_j\geq g>0$.
Thus $V_j/V_{j+1}\to1$ almost everywhere on this set.
On $\{S=0\}$ no convergence of the ratio is needed. It will always
be multiplied by $S$. In particular we need neither global energy
convergence nor an equation for $V_\infty$.
For $\varphi\in C_c^\infty(N)$ test $-\Delta V_{j+1}=h+\mu SV_j$
against $\varphi^2/V_{j+1}$. This is a smooth compact test because
$V_{j+1}\geq g>0$. Dropping the nonnegative contribution
$\int h\varphi^2/V_{j+1}$ and applying the product rule gives
\begin{align*}
    \mu\int S\,\frac{V_j}{V_{j+1}}\,\varphi^2
    &\leq\int\frac{-\Delta V_{j+1}}{V_{j+1}}\varphi^2\\
    &=\int\big(2\varphi\langle\nabla\log V_{j+1},\nabla\varphi\rangle
                   -\varphi^2|\nabla\log V_{j+1}|^2\big)\\
    &=\int|\nabla\varphi|^2-\int|\nabla\varphi-\varphi\nabla\log V_{j+1}|^2.
\end{align*}
Since $0\leq V_j/V_{j+1}\leq1$, the integrand on the left is bounded
by the integrable function $\mu S\varphi^2$, independently of $j$.
Omitting the nonpositive last term on the right and letting $j\longrightarrow\infty$,
by the dominated convergence theorem we obtain
$\mu\int S\varphi^2\leq\int|\nabla\varphi|^2$ for all
$\varphi\in C_c^\infty(N)$. Hence $\mu\leq\lambda_*$, which
contradicts our choice of $\mu$.
\end{proof}

We are now in a position to prove the rigidity result stated at the
beginning of this section.

\Needspace{6\baselineskip}
\begin{proposition}[Rigidity for a line in the limit]\label{prp-vertical}
Let $N$ be as in \seeitem{Lemma}{lem-product}. Its second fundamental form vanishes identically.
\end{proposition}

\Needspace{3\baselineskip}
\begin{proof}
We proceed by contradiction. In the notation of
\seeitem{Definition}{def-poisson} and \seeitem{Definition}{def-limit},
suppose that $S\not\equiv0$. By
\seeitem{Lemma}{lem-product}, $N$ is a connected six-dimensional
scalar-stable minimal hypersurface. Hence the number $\lambda_*$
in \seeitem{Lemma}{lem-iterate} satisfies $\lambda_*\geq1$.
Taking a nonzero smooth test function supported in a relatively compact
ball where $S>0$, we have $\lambda_*<\infty$. Let $d\in(0,1)$
be given by \seeitem{Lemma}{lem-residual} and put
\[
 \lambda=\frac{\lambda_*}{1-d}>\lambda_* .
\]
For every $\varphi\in C_c^\infty(N)$, the definition of the infimum gives
\begin{align*}
    (1-d)\lambda\int S\varphi^2=\lambda_*\int S\varphi^2
    \leq\int|\nabla\varphi|^2.
\end{align*}
Hence \seeitem{Lemma}{lem-residual} applies with this fixed $\lambda$.
Dividing \eqref{e10} by $\lambda^2$, we obtain
\begin{align*}
    \int S^2G^p\leq\frac C{\lambda^2}\int G^{p-2}(h-\mu SG)^2
    \qquad (0\leq\mu\leq\lambda).
\end{align*}
This is precisely \eqref{e13} with $U=G$, $k=h$,
$\Lambda=\lambda$ and $B=C/\lambda^2$.
The constants work for all allowed sources and all parameters in this
interval. Since $\Lambda>\lambda_*$, \seeitem{Lemma}{lem-iterate}
excludes that possibility. Hence $S=|A|^2$ vanishes everywhere.
\end{proof}

\Needspace{7\baselineskip}

\section{Curvature estimates and convergence of the rescaled immersions}\label{sec-geometry}

In this section we study the behavior of a stable screw immersion as
the distance to the rotation axis tends to infinity. Throughout
\textbf{Sections~\ref{sec-geometry}--\ref{sec-cover}} we assume that $n=7$
and that the action is given by \seeitem{Definition}{def-screw}.
In particular, we have $k=2,4$ or $6$.

We first show that there exists some constant $C_\Omega>0$ such
that $(1+r)|A|\leq C_\Omega$. In fact, if the above assertion were
false, by rescaling the immersions at suitably chosen points we would
obtain a nonflat limit having a constant tangent direction. Applying
the result of the preceding section to the corresponding
six-dimensional factor, we would arrive at a contradiction.

Having established the curvature estimate, we shall consider the
immersions obtained by dividing the distances by $R$ and choosing
the initial point on $\{r=R\}$. In this case the rotation field
remains tangent in the limit and the distance to the axis may be
finite. In both arguments we take the pointed limits on the
parameter manifolds, so that we can distinguish two different
sheets even when their images approach each other.

The next compactness lemma treats both the ordinary metric and the
metric used away from the axis. In the latter case completeness is
required only for the conformal metric.

\Needspace{6\baselineskip}
\begin{lemma}[Pointed compactness with curvature bounds]\label{lem-compact}
Let $X_j:(M_j^7,p_j)\to D\subset\mathbb R^8$ be smooth connected
minimal immersions without boundary, with induced metrics $g_j$.
Take either $D=\mathbb R^8$ and $w\equiv1$, or
$D=\mathcal U$ and $w=r$ as in \seeitem{Definition}{def-screw}.
Put $w_j=w\circ X_j$ and $\widehat g_j=w_j^{-2}g_j$. Assume that
$\widehat g_j$ is complete, $X_j(p_j)\to x\in D$, and for each
$H>0$ there is $C_H$ independent of $j$ such that
\[
    \sup_{B_H^{\widehat g_j}(p_j)} w_j|A_{X_j}|_{g_j}\leq C_H
\]
for all sufficiently large $j$. Then a subsequence converges smoothly
on compact sets, via pointed embeddings of exhausting parameter
domains, to a connected minimal immersion $X:(L,p)\to D$ with
$X(p)=x$ and $(w\circ X)^{-2}g$ complete, where $g$ is the
metric induced by $X$. If each $M_j$ satisfies scalar stability
as in \seeitem{Definition}{def-poisson}, then so does the limit.

Moreover, on a minimal immersion with $\overline B_1^g(p)$ compact,
a bound $|A|\leq B$ on $B_1^g(p)$ gives $|\nabla A|(p)\leq C(B)$.
\end{lemma}

\Needspace{3\baselineskip}
\begin{proof}
We first establish the local estimate in the induced metric $g$.
Suppose that $\overline B_1(p)$ is compact and $|A|\leq B$ on
$B_1(p)$. Set $\rho=1/(20(1+B))$. Taking the image of $p$
as the origin, we denote by $\pi$ the composition of the immersion
with the orthogonal projection onto the tangent plane at $p$.
We claim that $d\pi_q$ is invertible and
$\|(d\pi_q)^{-1}\|\leq2$ for all $q\in B_{4\rho}(p)$.

Indeed, $p$ can be joined to any such $q$ by a minimizing
geodesic $\gamma$. A sequence of curves with lengths tending to
$d(p,q)<4\rho$ stays eventually in the compact ball
$\overline B_{4\rho}(p)$. Parametrizing them with constant speed
on $[0,1]$ and using lower semicontinuity of length under uniform
convergence gives a minimizing curve. Taking a unit speed
parametrization and choosing a continuous unit normal along
$\gamma$, by the Weingarten formula
we obtain
\begin{align*}
    \angle(\nu(p),\nu(q))
    \leq \int_\gamma |D_{\gamma'}\nu|\,ds
    \leq B\,d(p,q)\leq 4B\rho<1/5.
\end{align*}
Since the image of any unit vector $w\in T_qM$ is perpendicular
to $\nu(q)$, the absolute value of its component in the direction
$\nu(p)$ is at most the sine of the above angle. Hence
$|d\pi_q(w)|\geq\cos(1/5)>1/2$, which proves our claim.

Given any $v$ in the tangent plane with $|v|<\rho$, we consider
the solution of $\gamma_v'=(d\pi_{\gamma_v})^{-1}v$ with initial
condition $\gamma_v(0)=p$. By the above estimate we have
$|\gamma_v'|\leq 2|v|$ as long as $\gamma_v$ stays in
$B_{4\rho}(p)$. We assert that the solution exists for all
$0\leq t\leq1$. Otherwise, if its maximal forward interval were
$[0,T)$ with $T\leq1$, then $\gamma_v$ would have length at
most $2\rho$ on this interval. By compactness of $\overline B_1(p)$, $\gamma_v(t)$
would converge to some point of $\overline B_{2\rho}(p)$ as
$t\to T^-$. Since $d\pi$ is invertible there, we could extend
the solution beyond $T$, which is a contradiction.

Integrating the above equation after applying $d\pi$, we obtain
$\pi(\gamma_v(t))=tv$ for all $0\leq t\leq1$. Hence, by smooth
dependence on the initial data and the parameter $v$, the mapping
$v\mapsto\gamma_v(1)$ is a smooth section of $\pi$. In particular
we obtain a graph over the disk of radius $\rho$. Moreover, its
parameter domain contains $B_{\rho/2}(p)$. Indeed, a minimizing
geodesic joining $p$ to any point in this ball projects into the
disk. By uniqueness of the lift, the lift of this projection given
by our section must coincide with the original geodesic. Notice
that other sheets may also project onto the same disk.

Denote the height of the above graph by $h$. By direct calculation
we have
\begin{align*}
    g_{ab}=\delta_{ab}+h_a h_b,\qquad
    A_{ab}=\frac{h_{ab}}{\sqrt{1+|Dh|^2}},\qquad
    \sum_{a,b}g^{ab}h_{ab}=0.
\end{align*}
For the graph $v\mapsto(v,h(v))$ the tangent vectors are
$(e_a,h_a)$ and the upward unit normal is
$(-Dh,1)/\sqrt{1+|Dh|^2}$. Their scalar products and the normal
components of $(0,h_{ab})$ give the first two formulas. Taking the
metric trace of $A$ gives the third. In particular
\begin{align*}
    g^{ab}=\delta_{ab}-\frac{h_a h_b}{1+|Dh|^2},\qquad
    \frac{|\xi|^2}{1+|Dh|^2}\leq g^{ab}\xi_a\xi_b\leq|\xi|^2,
\end{align*}
where we sum over $a,b$ in the quadratic form. Since the angle
between the two normals is at most $1/5$, we have
$|Dh|\leq\tan(1/5)$. On the other hand,
$|A_{ab}|\leq |A|\sqrt{g_{aa}g_{bb}}$ for each $a,b$, which,
together with the above formulas, implies that $|D^2h|\leq C B$.
Consequently the equation for $h$ is uniformly elliptic with
Lipschitz coefficients. Since $h(0)=0$, we also have
$|h|\leq\rho\tan(1/5)$. Applying the interior Schauder estimate
with $\alpha=1/2$, we obtain a bound for the $C^{2,\alpha}$
norm of $h$ on a smaller disk. Differentiating the equation with
respect to the $c$-th variable yields
\begin{align*}
    \sum_{a,b} g^{ab}\partial_{ab}h_c
    =-\sum_{a,b}(\partial_c g^{ab})h_{ab}.
\end{align*}
Since the right hand side is bounded in $C^{0,\alpha}$, applying
the same estimate to $h_c$ gives a bound for all third derivatives
of $h$. Differentiating the expression for $A_{ab}$ and
subtracting the Christoffel terms, we obtain
$|\nabla A|(p)\leq C(B)$, as desired. Repeating this argument gives
bounds for the derivatives of $h$ of any prescribed order on
smaller disks.

We now prove compactness for both choices of $w$. In either case
we have
\begin{align*}
    |d\log w_j|_{\widehat g_j}=|dw_j|_{g_j}\leq1,\qquad
    ds_{g_j}=w_j\,ds_{\widehat g_j}.
\end{align*}
Integrating on a minimizing $\widehat g_j$-geodesic from $p_j$
to $q\in B_H^{\widehat g_j}(p_j)$, we obtain
\begin{align*}
    e^{-H}w_j(p_j)\leq w_j(q)\leq e^H w_j(p_j),\qquad
    |X_j(q)-X_j(p_j)|\leq He^H w_j(p_j).
\end{align*}
Hence on $B_{H+1}^{\widehat g_j}(p_j)$ the images stay in a compact
subset of $D$ and $0<a_H\leq w_j\leq b_H$ uniformly for large $j$.

Fix $q\in B_H^{\widehat g_j}(p_j)$ and put $s=\min\{1,a_H/4\}$.
On every curve starting at $q$ of $g_j$-length less than $2s$,
the $1$-Lipschitz bound gives $w_j\geq a_H-2s\geq a_H/2$.
Thus its $\widehat g_j$-length is at most $4s/a_H\leq1$.
It follows that
\begin{align*}
    \overline B_s^{g_j}(q)\subset
    \overline B_1^{\widehat g_j}(q)\subset B_{H+1}^{\widehat g_j}(p_j),
    \qquad
    |A_{X_j}|\leq C_{H+1}/a_H\quad\textnormal{on }B_s^{g_j}(q).
\end{align*}
The first closed ball is compact, since it is closed in the second
one and $\widehat g_j$ is complete. This is the point at which the
argument also applies when $g_j$ is incomplete.

After translating the image of $q$ to zero and dilating by $1/s$,
the ordinary ball of radius $s$ becomes a unit ball and the curvature
is bounded by $s C_{H+1}/a_H$. The graph estimates just proved give
charts of uniform size about $q$ with bounds of all orders for $X_j$.
In these charts the metrics
\[
    (\widehat g_j)_{ab}
      =w(X_j)^{-2}\langle\partial_a X_j,\partial_b X_j\rangle
\]
are uniformly equivalent to the Euclidean metric, with all derivatives
bounded. Indeed, the graph metric is $I+Dh\otimes Dh$ in unscaled
coordinates and $w$ is smooth and positive on the common compact
subset of $D$.

We verify that the injectivity radii of $\widehat g_j$ are uniformly
bounded below on the given ball. Center the above chart at $q$.
For sufficiently small initial coordinate velocity $v$, the geodesic
stays in a smaller chart up to time one, since its metric speed is
constant and the two norms are uniformly comparable. Write
$E(v)=x(1)$, where
\[
    \dot x=u,\qquad \dot u^a=-\widehat\Gamma^a_{bc}(x)u^bu^c,
    \qquad (x(0),u(0))=(0,v).
\]
Writing the right hand side as $F(x,u)$, the first two derivatives
$J$ and $K$ of $(x,u)$ with respect to $v$ satisfy
\begin{align*}
    \dot J=DF\,J,\quad J(0)=(0,I),\qquad
    \dot K=DF\,K+D^2F[J,J],\quad K(0)=0.
\end{align*}
Since $DF,D^2F$ are uniformly bounded there, Gronwall's inequality
first bounds $J$ and then $K$. In particular $|D^2E|\leq C$.
At $v=0$ the linearized equation is $\ddot x=0$, so $DE(0)=I$.
On a fixed smaller velocity ball we therefore have
$\|DE-I\|\leq1/2$. Integrating along segments gives
$|E(v)-E(v')|\geq|v-v'|/2$. Thus the exponential map is injective
with invertible derivative on a ball of uniform metric radius.

The smooth pointed Cheeger--Gromov compactness theorem now gives
a complete connected limit $(L,\widehat g,p)$ and pointed embeddings
$\Phi_j$ of exhausting domains. Indeed, the chart bounds give uniform
bounds for the curvature of $\widehat g_j$ and each of its covariant
derivatives on every fixed pointed ball. They also bound all
$\widehat g_j$-covariant derivatives of the components of $X_j$.
Each compact subset of $L$ is contained in a compact ball about $p$.
The images of the radial minimizing geodesics in this ball have
uniformly bounded $\widehat g_j$-length by smooth convergence of
$\Phi_j^*\widehat g_j$. Thus the bounds just obtained apply on the
images of the compact subset. In fixed limit coordinates they give
bounds for all ordinary derivatives of $X_j\circ\Phi_j$. By a
diagonal application of the Arzel\`a--Ascoli theorem we get smooth
convergence on compact sets to $X:L\to D$, and
\begin{align*}
    (X_j\circ\Phi_j)^*g_{\rm E}
    =(w_j\circ\Phi_j)^2\Phi_j^*\widehat g_j
    \longrightarrow (w\circ X)^2\widehat g,
\end{align*}
where $g_{\rm E}$ is the Euclidean metric. This tensor is positive
definite, so $X$ is an immersion. Its mean curvature vanishes by
smooth convergence. Transporting a compactly supported test function
by $\Phi_j$ and extending it by zero proves the stability assertion
by passage to the limit in the induced metrics.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Curvature at the rotation scale]\label{lem-scale}
Every stable screw immersion $M^7\to\mathbb{R}^8$ of \seeitem{Definition}{def-screw} satisfies
\begin{align}\label{e15}
    (1+r)|A|+(1+r)^2|\nabla A|\leq C_\Omega.
\end{align}
\end{lemma}

\Needspace{3\baselineskip}
\begin{proof}
We proceed by contradiction. If there were no uniform bound for
$(1+r)|A|$ with $\Omega$ fixed, there would exist a sequence of
stable screw immersions $X_j$ and points $x_j$ such that
$(1+r(x_j))|A(x_j)|\longrightarrow\infty$. Let $s_j=(1+r(x_j))/4$.
On the closed intrinsic ball $\overline B_{s_j}(x_j)$ we consider
the function
\[
 (s_j-d(x,x_j))|A(x)| .
\]
Since the ball is compact by completeness, the above function attains
its maximum at some point $q_j$. Let
$\delta_j=s_j-d(q_j,x_j)$ and $\lambda_j=|A(q_j)|$.
Comparing its value at $q_j$ with that at $x_j$ and using the
fact that $r$ is $1$-Lipschitz, we obtain
\begin{align*}
    \lambda_j\delta_j\geq s_j|A(x_j)|\longrightarrow\infty,
    \qquad 1+r(q_j)\geq 4s_j-d(q_j,x_j)\geq 3s_j.
\end{align*}
For any $x\in B_{\delta_j/2}(q_j)$, we have
$s_j-d(x,x_j)\geq\delta_j/2$. By the maximality of $q_j$, this
implies that $(\delta_j/2)|A(x)|\leq\delta_j\lambda_j$, that is,
$|A(x)|\leq2\lambda_j$.

\proofpart{Claim~I.}
After rescaling about $q_j$ by $\lambda_j$ and passing to a
subsequence, we obtain a complete limiting stable minimal immersion
which has a constant unit tangent vector and whose second fundamental
form has norm one at the base point.

In fact, under the change $\widetilde X=\lambda(X-b)$, $\lambda>0$,
the unit normal remains unchanged, and we have
\begin{align*}
    \widetilde g=\lambda^2g,\quad
    \widetilde A_{ab}=\lambda A_{ab},\quad
    \widetilde\Gamma^c_{ab}=\Gamma^c_{ab},\quad
    d\widetilde\mu=\lambda^7d\mu.
\end{align*}
The second identity comes from the normal component of the second
derivative of $\widetilde X$. Squaring a tensor norm uses one
factor $\lambda^{-2}$ from the inverse metric for each covariant
index. Thus
\begin{align*}
    |\widetilde A|_{\widetilde g}^2=\lambda^{-2}|A|_g^2,\qquad
    |\widetilde\nabla\widetilde A|_{\widetilde g}^2
      =\lambda^{-4}|\nabla A|_g^2,\qquad
    |d\varphi|_{\widetilde g}^2=\lambda^{-2}|d\varphi|_g^2.
\end{align*}
Moreover, all intrinsic distances are multiplied by $\lambda$.
Applying these formulas to $\lambda_j(X_j-X_j(q_j))$, we see that
its curvature is one at $q_j$ and at most two on the intrinsic
ball of radius $\lambda_j\delta_j/2$. Since the two integrals in
the stability inequality in \seeitem{Definition}{def-poisson} are
multiplied by the same factor $\lambda_j^5$, the rescaled immersions
are stable. Recall that $\lambda_j\delta_j\longrightarrow\infty$. Hence by
\seeitem{Lemma}{lem-compact}, passing to a subsequence if necessary,
we obtain a complete connected stable minimal immersion $X$ with
curvature one at the initial point.

Furthermore, $X$ is two-sided. Otherwise there would exist a loop
along which a choice of unit normal changes sign. Since the loop
is contained in one of the exhausting domains, for all sufficiently
large $j$ the orthogonal projection identifies the two normal
bundles along this loop. This contradicts the two-sidedness of the
approximating immersions.

It remains to show that $X$ has a constant tangent direction.
Let $K_j=K(X_j(q_j))$. Passing to a further subsequence, we may
assume that $K_j/|K_j|\to T$ for some unit vector $T$. Since the
original rotating coordinate corresponding to $W$ is
$W(X_j(q_j))+W/\lambda_j$, substituting it into the expression for
$K$ gives $K_j+\Omega W/\lambda_j$. A dilation preserves tangent
subspaces. Hence the vector field
\begin{align*}
    \frac{K_j}{|K_j|}+\frac{\Omega W}{\lambda_j|K_j|}
\end{align*}
is tangent to the rescaled immersion. On the other hand, since
$\Omega$ is invertible, we have $m=\min_{|w|=1}|\Omega w|>0$.
By the orthogonality of the axial and rotating directions we obtain
\begin{align*}
    |K_j|^2=1+|\Omega W(X_j(q_j))|^2
    \geq 1+m^2r(q_j)^2
    \geq \tfrac12\min(1,m^2)(1+r(q_j))^2.
\end{align*}
Consequently $|K_j|\geq c_\Omega(1+r(q_j))\geq3c_\Omega s_j$.
Since $\lambda_j s_j\geq\lambda_j\delta_j\longrightarrow\infty$, the norm of
the derivative of the second term of the above vector field is at
most $\|\Omega\|/(\lambda_j|K_j|)\to0$. This term vanishes at the
origin, and hence the vector fields converge smoothly to $T$ on
every compact set. Passing to the limit, we conclude that $T$
is tangent to $X$ everywhere. This proves \textbf{Claim~I}.

\proofpart{Claim~II.}
The immersion $X$ is the product of a complete stable minimal
immersion of dimension six and the line parallel to $T$.

By \textbf{Claim~I} there exists a unit vector field $V$ such that
$dX(V)=T$. Let $h=X\cdot T$. Differentiating the above identities
in the direction of any tangent vector $U$ and applying the Gauss
formula, we obtain
\begin{align*}
    0=dX(\nabla_U V)+A(U,V)\nu,\qquad dh(U)=\langle V,U\rangle.
\end{align*}
Since the tangential and normal components of the first identity
vanish separately, we have $\nabla V=0$. By the second identity,
$V=\nabla h$. In particular, the integral curves of $V$ are unit
speed geodesics. By completeness its flow $\Phi_t$ exists for all
$t\in\mathbb{R}$. Moreover, this flow consists of isometries, since
\begin{align*}
    (\mathcal L_V g)(U,W_1)
    =\langle\nabla_U V,W_1\rangle+\langle U,\nabla_{W_1}V\rangle=0
\end{align*}
for any tangent vectors $U,W_1$. Since $V(h)=|V|^2=1$, integrating
along the flow gives $h(\Phi_t p)=h(p)+t$. Hence each orbit meets
the regular level $N=h^{-1}(0)$ exactly once, and the mapping
$(x,t)\mapsto\Phi_t x$ from $N\times\mathbb{R}$ onto the parameter
manifold has smooth inverse $p\mapsto(\Phi_{-h(p)}p,h(p))$.
For any $U\in T_xN$, the vector $d\Phi_t(U)$ is tangent to the
level $h=t$ and is therefore perpendicular to $V$. This, together
with the fact that $\Phi_t$ is an isometry, gives the product metric.
In particular $N$ is connected and complete. Indeed, the distance
between two points of $N\times\{0\}$ equals their distance in $N$,
since the projection of a joining curve onto $N$ can only decrease
its length.

Let $Y=X|_N$. Integrating $dX(V)=T$ along the flow, we obtain
$X(\Phi_t x)=Y(x)+tT$. A unit normal to $Y$ in $T^\perp$ is a
unit normal to the product. Since all second derivatives involving
$t$ vanish, the second fundamental form in a product frame is
$\operatorname{diag}(A_N,0)$. Hence $N$ is minimal.

To prove stability, given any $\varphi\in C_c^\infty(N)$ and
$0\ne\chi\in C_c^\infty(\mathbb{R})$, we substitute
$\varphi(x)\chi(t/L)$ into the stability inequality for $X$.
Dividing both sides by $L\int_{\mathbb{R}}\chi^2$, we obtain
\begin{align*}
    \int_N |A_N|^2\varphi^2
    \leq \int_N|\nabla\varphi|^2+
    \frac{\int_{\mathbb{R}}|\chi'|^2}{L^2\int_{\mathbb{R}}\chi^2}\int_N\varphi^2.
\end{align*}
Here the cross term in the gradient square vanishes by the product
metric. The two remaining terms integrate in $t$ using
\begin{align*}
    \int_{\mathbb{R}}\chi(t/L)^2\,dt=L\int_{\mathbb{R}}\chi^2,\qquad
    \int_{\mathbb{R}}|L^{-1}\chi'(t/L)|^2\,dt
      =L^{-1}\int_{\mathbb{R}}|\chi'|^2.
\end{align*}
Letting $L\longrightarrow\infty$, we conclude that $N$ is stable, which
proves \textbf{Claim~II}.

Since $X$ is two-sided, its unit normal along $N\times\{0\}$
takes values in $T^\perp$ and gives a global unit normal to $N$.
Thus $N^6$ is a smooth, complete, connected, two-sided stable minimal
immersion without boundary in $T^\perp\simeq\mathbb R^7$. The
theorem of Hong, Li and Wang~\cite[Theorem~1.1]{HLW} gives
$A_N=0$. Hence $X$ is flat, which contradicts
the fact that its curvature at the initial point is one. This proves
the required bound for $(1+r)|A|$.

Finally, given $p\in M$, let $s=(1+r(p))/4$. Since $1+r\geq3s$
on $B_s(p)$, by what we have just proved we have
$|A|\leq C_\Omega/(3s)$ there. Rescaling by $1/s$ and applying
the derivative estimate of \seeitem{Lemma}{lem-compact} on the
resulting unit ball, we obtain $s^2|\nabla A|(p)\leq C_\Omega$.
Since $4s=1+r(p)$, this completes the proof of \eqref{e15}.
\end{proof}

We next show that, starting at any given point $q$, we can reach
the level $r=R$ by a curve whose length is bounded by a constant
multiple of $1+R$. We shall use this estimate when comparing
intrinsic balls with different centers in \textbf{Section~\ref{sec-rigidity}}.

\Needspace{6\baselineskip}
\begin{lemma}[Reaching a prescribed rotation radius]\label{lem-escape}
For every stable screw immersion $M^7\to\mathbb{R}^8$ of \seeitem{Definition}{def-screw},
every $q\in M$ and every $R>r(q)$, there exists $p\in M$ with
\[
 r(p)=R,\qquad d_M(q,p)\leq C_\Omega(1+R) .
\]
\end{lemma}

\Needspace{3\baselineskip}
\begin{proof}
Given $x\in M$, let $h=1+r(x)$. We first show that there exist
two positive constants $c,\beta$, depending only on $\Omega$, and
a geodesic segment of length $ch$ issuing from $x$, at whose
other endpoint $x'$ we have $r(x')-r(x)\geq\beta h$.

For this purpose we consider the smooth function $Q=|W|^2$, which
is defined also on the axis. Since the coordinate functions $W_a$
are harmonic by minimality, denoting the projection of a unit normal
onto the $W$ space by $\nu_W$, we obtain
\begin{align*}
    \Delta Q=2\sum_{a=1}^k|\nabla W_a|^2=2(k-|\nu_W|^2)\geq2.
\end{align*}
Since $\Delta Q$ is the sum of the seven eigenvalues of the
Hessian of $Q$, there exists some unit vector $v\in T_xM$
such that $\nabla^2 Q(v,v)\geq2/7$. Replacing $v$ by $-v$
if necessary, we may assume that $dQ(v)\geq0$. Let $\gamma$
be the geodesic satisfying $\gamma(0)=x$ and $\gamma'(0)=v$.
Since $r$ is $1$-Lipschitz, we have
$3h/4\leq1+r(\gamma(t))\leq5h/4$ for all $0\leq t\leq h/4$.

Let $Y=X\circ\gamma$ and denote the last component of $Y$ by
$W(t)$. By the Gauss and Weingarten formulas, we have
\begin{align*}
    |Y'|=1,\qquad |Y''|\leq |A|,\qquad
    |Y'''|\leq|\nabla A|+|A|^2.
\end{align*}
Indeed $Y''=A(\gamma',\gamma')\nu$ and $\nabla_{\gamma'}\gamma'=0$
give
\begin{align*}
    Y'''=(\nabla_{\gamma'}A)(\gamma',\gamma')\nu
            +A(\gamma',\gamma')D_{\gamma'}\nu.
\end{align*}
The last derivative has norm at most $|A|$. Orthogonal projection
to the rotating coordinates does not increase lengths, so
$|W'|\leq1$, $|W''|\leq C_\Omega/h$ and
$|W'''|\leq C_\Omega/h^2$ by \eqref{e15}. Since $|W|\leq5h/4$,
differentiating $(Q\circ\gamma)''=2|W'|^2+2W\cdot W''$ gives
\begin{align*}
    |(Q\circ\gamma)'''|
    =|6W'\cdot W''+2 W\cdot W'''|\leq C_\Omega/h.
\end{align*}
Now let $F=Q\circ\gamma$ and choose $0<c\leq1/4$ depending only
on $\Omega$ such that $cC_\Omega\leq1/7$. Since $F'(0)\geq0$
and $F''(0)\geq2/7$, integrating the above inequality successively
we obtain, for all $0\leq t\leq ch$,
\begin{align*}
    F''(t)\geq F''(0)-C_\Omega t/h\geq 1/7,\qquad
    F(t)-F(0)=tF'(0)+\int_0^t(t-s)F''(s)\,ds\geq t^2/14.
\end{align*}
At $x'=\gamma(ch)$ this gives
\begin{align*}
    Q(x')-Q(x)\geq c^2 h^2/14,\qquad
    r(x')-r(x)\geq \frac{c^2 h}{14(2+c)}=:\beta h,
\end{align*}
where in the second inequality we have used
$Q(x')-Q(x)=(r(x')-r(x))(r(x')+r(x))$ and
$r(x')+r(x)\leq(2+c)h$. This proves our assertion.

Starting with $x_0=q$, we apply the above argument successively.
By completeness each geodesic segment exists, and since
$1+r(x_{a+1})\geq(1+\beta)(1+r(x_a))$, there exists a least integer
$\ell$ such that $r(x_\ell)\geq R$. On the other hand, the length
of the last segment is at most $c(1+R)$, which implies that
$r(x_\ell)\leq R+c(1+R)$. Adding the inequalities
$c(1+r(x_a))\leq(c/\beta)(r(x_{a+1})-r(x_a))$, we obtain
\begin{align*}
    \sum_{a=0}^{\ell-1}c(1+r(x_a))
    \leq\frac{c}{\beta}\big(r(x_\ell)-r(q)\big)\leq C_\Omega(1+R).
\end{align*}
Since $r(q)<R\leq r(x_\ell)$, by continuity there exists a point
$p$ on the above curve with $r(p)=R$. The required distance
estimate follows immediately.
\end{proof}

\subsection{Convergence on the parameter manifolds}

In this subsection we consider the limiting behavior of the
immersions when the rotation radius of the chosen point tends to
infinity. We shall allow translations parallel to the rotation axis,
so that the rotating coordinate is unaffected by the translation.

\Needspace{6\baselineskip}
\begin{definition}[Rescaling the immersions]\label{def-angles}
Fix $\Omega$ as in \seeitem{Definition}{def-screw}. For a sequence of stable screw
immersions $F_j:M_j\to\mathbb{R}^8$, choose vectors $b_j$ in the $(y,z)$ variables
and numbers $R_j>0$ tending to infinity. Put $X_j=(F_j-b_j)/R_j$ and equip $M_j$
with the metric induced by $X_j$.
\end{definition}

In the coordinates of \seeitem{Definition}{def-angles}, the screw
motion with parameter $tR_j$ translates by $t$ in the $z$
direction. In general its rotational part need not converge to the
identity. The following lemma shows that we may achieve both limits
by changing the parameter by $o(R_j)$.

\Needspace{6\baselineskip}
\begin{lemma}[Rotations near the identity]\label{lem-flow}
For any $R_j\longrightarrow\infty$ and $t\in\mathbb{R}$ there are $\tau_j$ with $\tau_j/R_j\to
t$ and $e^{\tau_j\Omega}\to I$.
\end{lemma}

\Needspace{3\baselineskip}
\begin{proof}
Given $t\in\mathbb{R}$, it suffices to find a sequence $s_j$
such that $s_j/R_j\to0$ and
$\|e^{s_j\Omega}-e^{-tR_j\Omega}\|\to0$.

Since $\Omega$ is skew-symmetric, the closure of
$\{e^{s\Omega}:s\in\mathbb{R}\}$ is a compact subset of the
orthogonal group. Hence for any positive integer $l$ we can
choose finitely many elements of this one-parameter group forming
a $1/l$-net of the closure in the operator norm. Denote by $D_l$
the largest of the absolute values of their parameters. For all
sufficiently large $j$, let $l_j$ be the largest integer at
most $\sqrt{R_j}$ for which $\max_{l\leq l_j}D_l\leq\sqrt{R_j}$.
Given any fixed $l$, since $R_j\longrightarrow\infty$, we have
$\max\{l,D_1,\ldots,D_l\}\leq\sqrt{R_j}$ for all sufficiently
large $j$. This implies that $l_j\longrightarrow\infty$.

Choosing $e^{s_j\Omega}$ in the above $1/l_j$-net within
$1/l_j$ of $e^{-tR_j\Omega}$ and letting $\tau_j=tR_j+s_j$,
we obtain
\begin{align*}
    \left|\frac{\tau_j}{R_j}-t\right|\leq R_j^{-1/2},\qquad
    \|e^{\tau_j\Omega}-I\|
    =\|e^{s_j\Omega}-e^{-tR_j\Omega}\|\leq 1/l_j.
\end{align*}
Here we have used the fact that multiplication by an orthogonal
matrix preserves the operator norm. Letting $j\longrightarrow\infty$, we obtain
the desired conclusion without any assumption on the rate of return
of the rotations.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Rescaled parameter manifolds]\label{lem-pointed}
Take $F_j,M_j,R_j,b_j,X_j$ as in \seeitem{Definition}{def-angles}.
Suppose $X_j(x_j)\to x\in\mathcal U$ as in \seeitem{Definition}{def-screw}.
A subsequence converges smoothly on exhausting pointed parameter
domains to a connected minimal immersion $X:(L,p)\to(\mathcal U,x)$.
It is a rotational immersion off the axis for the given $\Omega$,
and $r^{-2}g$ is complete. The embeddings take $p$ to $x_j$ and
give the approximation of \seeitem{Definition}{def-limit} by the full
$M_j$ with metrics induced by $X_j$. They map each compact subset
of $L$ into balls about $x_j$ of uniformly bounded radius in these metrics.
\end{lemma}

\Needspace{3\baselineskip}
\begin{proof}
Write $g_j$ for the metric induced by $X_j$ and $r_j=r\circ X_j$. Translation and
dilation preserve completeness, minimality and two-sidedness. They preserve scalar
stability in \seeitem{Definition}{def-poisson} since both integrals scale by $R_j^{-5}$.
As $b_j$ has no $W$ component, the field $\Omega W+R_j^{-1}Z$ is tangent to $X_j$.
By \seeitem{Lemma}{lem-scale},
\begin{align*}
    (r_j+R_j^{-1})|A_{X_j}|=(1+r\circ F_j)|A_{F_j}|\leq C_\Omega.
\end{align*}

\proofpart{Claim~I.}\phantomsection\label{calc-16}%
For all sufficiently large $j$, let $L_j$ denote the connected
component of $\{r_j>0\}$ containing $x_j$. Then
$\bar g_j=r_j^{-2}g_j$ is a complete metric on $L_j$.

The reason for considering this metric is that the preceding
curvature bound degenerates as $r_j\to0$. A curve of ordinary
length comparable to $r_j$ in a region where the radius stays
comparable to $r_j$ has bounded length in $\bar g_j$. We shall
use this metric in taking pointed balls, whereas the minimal surface
equation is always taken with respect to $g_j$.

To prove the claim, we first observe that
\begin{align*}
    |d\log r_j|_{\bar g_j}=|dr_j|_{g_j}\leq1,\qquad
    ds_{g_j}=r_j\,ds_{\bar g_j}.
\end{align*}
Indeed $\bar g_j^{-1}=r_j^2g_j^{-1}$ and $d\log r_j=dr_j/r_j$.
Integrating the first bound on a curve of conformal length $H$
starting at $p$ shows that at every point $q$ on the curve
\begin{align*}
    |\log r_j(q)-\log r_j(p)|\leq H,\qquad
    e^{-H}\leq r_j(q)/r_j(p)\leq e^H.
\end{align*}
Consequently, if a curve has finite length in $\bar g_j$, the
function $r_j$ is bounded above and bounded away from zero along
the curve. Since $ds_{g_j}=r_j\,ds_{\bar g_j}$, its length in
$g_j$ is also finite. By completeness of $M_j$ it converges to
a point with $r_j>0$, which necessarily belongs to $L_j$.
This proves \textbf{Claim~I}.

\proofpart{Claim~II.}
The immersions admit a subsequence converging in the sense of
\seeitem{Definition}{def-limit}.

In fact, $r_j|A_{X_j}|\leq C_\Omega$ and $X_j(x_j)\to x\in\mathcal U$.
Applying \seeitem{Lemma}{lem-compact} with $w=r$ to $X_j|_{L_j}$,
we obtain pointed embeddings $\Phi_j$ and a smooth minimal limit
$X:L\to\mathcal U$ with $\bar g=r^{-2}g$ complete. Locally choose
unit normals $\nu_j$
converging to $\nu$, and let $W_j$ denote the rotating component
of $X_j\circ\Phi_j$. Passing to the limit in
$\langle\nu_j,\Omega W_j\rangle=-R_j^{-1}\langle\nu_j,Z\rangle$,
we obtain $\langle\nu,\Omega W\rangle=0$. Finally, composing
$\Phi_j$ with the inclusion $L_j\hookrightarrow M_j$ gives the
approximation by the full complete immersions required in
\seeitem{Definition}{def-limit}. This proves \textbf{Claim~II}.

It remains to prove the last assertion. Given any compact subset
of $L$, we can choose a closed $\bar g$-ball of radius $H$
about the initial point containing this subset. By completeness this
ball is compact, and every point in it can be joined to the initial
point by a minimizing segment of length at most $H$ in the ball.
By smooth convergence of the pulled back metrics and the upper bound
for $r_j\circ\Phi_j$, the $g_j$-lengths of the images of all
these segments are uniformly bounded. The conclusion follows.
\end{proof}

We have seen that $\Omega W$ is tangent to the limiting immersion.
We now consider the case in which $Z$ is also tangent everywhere.

\Needspace{6\baselineskip}
\begin{lemma}[The vertical alternative]\label{lem-vanish}
Let $X:L^7\to\mathcal U$ be a rotational immersion off the axis in
the coordinates of \seeitem{Definition}{def-screw}. Assume that it
is a smooth limit of complete stable hypersurfaces in the sense of
\seeitem{Definition}{def-limit}. If $Z$ is tangent everywhere, then $X$ is flat.
\end{lemma}

\Needspace{3\baselineskip}
\begin{proof}
By the convergence in \seeitem{Definition}{def-limit}, $X$ is
minimal. Denote its induced metric by $g$, and let $V$ be the
vector field satisfying $dX(V)=Z=\partial_z$. As in the proof of
\seeitem{Lemma}{lem-scale}, by the Gauss formula we have $\nabla V=0$.
In the present case we only know that $\bar g=r^{-2}g$ is complete.
Nevertheless, since $Z$ has no rotating component, we have
\begin{align*}
    V(r)=0,\qquad |V|_{\bar g}=1/r,\qquad V(z)=1.
\end{align*}
Consequently, along each integral curve of $V$ the speed with
respect to $\bar g$ is constant. By completeness the flow $\Phi_t$
exists for all $t\in\mathbb{R}$. Since $z(\Phi_t p)=z(p)+t$,
the level $N=\{z=0\}$ is nonempty and regular, and the two maps
\begin{align*}
    (x,t)\longmapsto\Phi_t x,\qquad
    p\longmapsto(\Phi_{-z(p)}p,z(p))
\end{align*}
are inverse diffeomorphisms. Since the flow preserves $g$ and
$V$ is a unit normal to the levels in this metric, we obtain
$g=g_N+dt^2$. In particular, $N$ is connected.

Let $Y=X|_N$, which takes values in $Z^\perp$. We have
$X(\Phi_t x)=Y(x)+tZ$. Since any unit normal to $Y$ in $Z^\perp$
is a unit normal to the product and all second derivatives involving
$t$ vanish, the shape matrix in a product frame is
$\operatorname{diag}(A_N,0)$. Hence $N$ is minimal in $\mathbb{R}^7$.
Moreover, $\Omega W$ is tangent to $N$, since it is tangent to
the product and its $z$ component is zero.

It suffices to verify the completeness of $r^{-2}g_N$. In fact,
any Cauchy sequence in this metric is a Cauchy sequence in
$(L,\bar g)$, and hence converges to some point of $N$, since
$N$ is closed in $L$. As the regular level $N$ is embedded
in $L$, its induced metric gives the submanifold topology. Thus
the sequence converges in $r^{-2}g_N$ as well. The given
approximation of $X$ is precisely the approximation required for
the product in \seeitem{Lemma}{lem-product}.
By \seeitem{Proposition}{prp-vertical} we have $A_N=0$, which
implies that $X$ is flat.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[The image of a flat rotational limit]\label{lem-plane}
Let $X:L\to\mathbb{R}^8$ be a connected rotational immersion off the axis
as in \seeitem{Definition}{def-limit}, with $A=0$, in the coordinates of
\seeitem{Definition}{def-screw}. It covers $P\cap\mathcal U$ for an affine hyperplane
$P$ whose tangent space contains all $W$ directions. If $Z$ is everywhere tangent
then $P$ has equation $v_0\cdot y=c$ for some $v_0\in\mathbb{S}^{6-k}$.
\end{lemma}

\Needspace{3\baselineskip}
\begin{proof}
Since $A=0$ and $L$ is connected, by the Weingarten formula
the tangent space is constant. Hence the image of $X$ is an open
subset of some affine hyperplane $P$. Denote by $\nu=(v,a,b)$
a unit normal to $P$ in the coordinates of \seeitem{Definition}{def-screw}.
Since $\Omega W$ is tangent to $X$, we have
\begin{align*}
    0=b\cdot\Omega W=\langle(0,0,\Omega^T b),(y,z,W)\rangle
\end{align*}
on an open subset of $P$. Differentiating this identity in every
direction parallel to $P$, we conclude that $(0,0,\Omega^T b)$
is parallel to $\nu$. On the other hand, its scalar product with
$\nu$ is $b\cdot\Omega^T b=0$ by skew-symmetry. Hence
$\Omega^T b=0$, which implies $b=0$ by invertibility. If $Z$
is also tangent, we have $a=\nu\cdot Z=0$.

It remains to prove the covering assertion. Since $b=0$, the set
$P\cap\mathcal U$ is the product of an affine $(7-k)$-plane and
$\mathbb{R}^k\setminus\{0\}$. In particular it is connected, as
$k\geq2$. Dividing the two metrics by $r^2$, we obtain a local
isometry from a complete connected manifold. Hence the conclusion
follows from the complete local isometry theorem.
\end{proof}

\Needspace{7\baselineskip}

\section{Axial translations of the limiting immersion}\label{sec-translates}

In the preceding section we showed that if $Z$ is tangent everywhere
to a limiting immersion, then the immersion must be flat. In this
section we shall prove that the same conclusion holds provided no
two disks of its axial translates intersect transversely.

Throughout this section we consider one connected limiting immersion
$X$. Given any two disks which can be expressed as graphs over a
neighborhood of the same point in the $(y,W)$ space, by translating
one of them in the direction of $Z$ we may assume that the two
graphs intersect at a point over the given point. By our assumption
they must have the same tangent plane there. Hence the differentials
of the two functions agree on their common domain. In order to obtain
a global graph, we need to determine where the tangent plane is
vertical and to show that the integral of the above differential is
independent of the path.

We first establish the following lemma, which will enable us to
apply the above observation also to limits of translated disks.

\Needspace{6\baselineskip}
\begin{lemma}[Closure of the translated disks]\label{lem-limit}
Let $X:L\to\mathcal U$ be any pointed limit provided by \seeitem{Lemma}{lem-pointed},
with the notation of \seeitem{Definition}{def-screw}, \seeitem{Definition}{def-angles} and
\seeitem{Definition}{def-limit}. Suppose that the disks of
\[
 X+tZ,\qquad t\in\mathbb{R},
\]
have no transverse intersections with one another, including for equal values of $t$. Take the relative closure
\begin{align*}
    \mathcal L=\overline{\bigcup_{t\in\mathbb{R}}(X(L)+tZ)}^{\,\mathcal U}.
\end{align*}
This set is invariant under axial translations and the rotations $e^{\tau\Omega}$.
Through every point of $\mathcal L$ there is a connected rotational immersion satisfying
\seeitem{Definition}{def-limit} and obtained there by smooth convergence on compact
domains from complete stable hypersurfaces. We may take these immersions to include $X$
and its translates. Their images lie in $\mathcal L$, their disks at each point give a
unique germ, and their unoriented tangent planes vary continuously on $\mathcal L$. The
translations and rotations carry these germs to the corresponding germs.
\end{lemma}

\Needspace{3\baselineskip}
\begin{proof}
Denote by $g$ the metric induced by $X$. By
\seeitem{Lemma}{lem-pointed}, $X$ is minimal and $\bar g=r^{-2}g$
is complete. Since the norm of the lift of $\Omega W$ with respect
to $\bar g$ is $|\Omega W|/r\leq\|\Omega\|$, its flow exists for
all $\tau\in\mathbb{R}$. By uniqueness for the corresponding ordinary
differential equation, this flow induces the rotations $e^{\tau\Omega}$.
Since the rotations commute with axial translations, the family of
translated disks and its relative closure are invariant under both
actions.

\proofpart{Claim~I.}
For each $x\in\mathcal L$ there exists a connected rotational
immersion through $x$, each of whose disks is locally a smooth
limit of translated disks of $X$.

In fact, by the definition of $\mathcal L$ there exist $v_i\in L$
and $t_i\in\mathbb{R}$ such that $X(v_i)+t_iZ\to x$. We consider
the pointed manifolds $(L,\bar g,v_i)$ with the maps $X+t_iZ$.
The estimate of \seeitem{Lemma}{lem-scale} passes to $X$. Indeed,
under the rescaling of \seeitem{Definition}{def-angles} we have
\begin{align*}
    r(X_j)|A_{X_j}|
       =R_j^{-1}r(F_j)\,R_j|A_{F_j}|\leq C_\Omega.
\end{align*}
Taking limits on compact subsets gives $r(X)|A_X|\leq C_\Omega$.
Axial translation changes neither $r$ nor the induced metric.
Since $\bar g$ is complete and $r(x)>0$, we may therefore apply
\seeitem{Lemma}{lem-compact} with $w=r$ to the translated immersions.
The limit is minimal and complete in the conformal metric. It is
tangent to $\Omega W$ by smooth convergence of the tangent spaces.
This proves \textbf{Claim~I}.

We next verify that the immersion just obtained satisfies the
approximation condition of \seeitem{Definition}{def-limit}. Denote
it by $Y$ and the corresponding embeddings into $L$ by $\psi_i$.
Passing to a subsequence if necessary, we may choose compact domains
$K_i$ exhausting the new limit such that $\psi_i$ is defined on
a neighborhood of $K_i$. For each fixed $i$, on a compact
neighborhood of $\psi_i(K_i)$ in $L$ we have
$X_j\circ\Phi_j\to X$ smoothly, where $\Phi_j$ are the embeddings
of \seeitem{Lemma}{lem-pointed}. Hence we can choose a strictly
increasing sequence $j(i)$ such that
\begin{align*}
    \big\|X_{j(i)}\circ\Phi_{j(i)}\circ\psi_i-X\circ\psi_i\big\|_{C^i(K_i)}<1/i
\end{align*}
with respect to a fixed smooth metric on the new limit. Adding
$t_iZ$ to both maps leaves their difference unchanged. Thus, given
any fixed compact set $K$ and any nonnegative integer $m$, for
$i\geq m$ sufficiently large that $K\subset K_i$, we have
\begin{align*}
    &\|(X_{j(i)}+t_i Z)\circ\Phi_{j(i)}\circ\psi_i-Y\|_{C^m(K)}\\
    &\qquad\leq 1/i+\|(X+t_i Z)\circ\psi_i-Y\|_{C^m(K)}
    \longrightarrow0.
\end{align*}
Since the compositions of the embeddings are embeddings and the
immersions $X_{j(i)}+t_iZ$ are complete and stable, restricting to
the interiors of $K_i$ gives the required approximation. Notice
that we choose $j(i)$ after fixing $\psi_i$. Thus we do not
require all the sets $\psi_i(K_i)$ to lie in a common compact
subset of $L$.

\proofpart{Claim~II.}
Any two disks of the above immersions passing through the same
point coincide in a neighborhood of this point.

We consider the family consisting of $X$, all its axial translates
and all the pointed limits obtained in \textbf{Claim~I}. By construction, the
image of each immersion lies in $\mathcal L$, every point of
$\mathcal L$ occurs as a base point, and the family is invariant
under the rotations and the axial translations. We first observe that no two of
these disks can intersect transversely. Otherwise, the differential
of the difference of their local parametrizations would be onto at
the point of intersection. Approximating the two disks separately
by translates of disks of $X$, by the implicit function theorem we
would obtain a transverse intersection of two such translates,
contrary to our assumption.

We may therefore write the two disks as graphs of $h_1,h_2$ over
their common tangent plane near the point of intersection. Let
$w=h_1-h_2$ and $P(\xi)=\xi/\sqrt{1+|\xi|^2}$. Subtracting
the two minimal surface equations, we obtain
\begin{align*}
    \operatorname{div}(aDw)=0,\qquad
    a=\int_0^1 DP(Dh_2+sDw)\,ds.
\end{align*}
Indeed, integrating the derivative of $s\mapsto P(Dh_2+sDw)$
gives $P(Dh_1)-P(Dh_2)=aDw$, and each of the two vector fields
on the left has zero divergence. Direct differentiation gives
\begin{align*}
    DP(\xi)v=\frac{v}{\sqrt{1+|\xi|^2}}
                -\frac{\xi(\xi\cdot v)}{(1+|\xi|^2)^{3/2}}.
\end{align*}
It follows that the eigenvalues in the directions perpendicular
and parallel to $\xi\ne0$ are $(1+|\xi|^2)^{-1/2}$ and
$(1+|\xi|^2)^{-3/2}$, respectively, and $DP(0)=I$.
Taking a smaller ball on which $|Dh_1|,|Dh_2|\leq M$, we have
$|Dh_2+sDw|\leq M$ for all $0\leq s\leq1$. Hence
\begin{align*}
    (1+M^2)^{-3/2}|v|^2\leq v\cdot a v\leq |v|^2.
\end{align*}
Thus the equation satisfied by $w$ is uniformly elliptic.

If \textbf{Claim~II} were false, by the strong maximum principle $w$ would
assume both positive and negative values in every neighborhood of
the given point. Indeed, if $w$ had one sign in such a neighborhood,
the value zero would be a local extremum, implying that $w\equiv0$
on a smaller ball. Choose $x_+$ with $w(x_+)>0$ sufficiently
close to the given point that the closed ball with center $x_+$
and radius $d=\operatorname{dist}(x_+,\{w=0\})$ lies in the chart.
Then $w>0$ in the interior of the ball and there exists some $x_0$
on its boundary with $w(x_0)=0$. By the Hopf boundary point lemma,
$Dw(x_0)\ne0$, that is, $Dh_1(x_0)\ne Dh_2(x_0)$. Since the
two graph normals are proportional to $(-Dh_1,1)$ and $(-Dh_2,1)$,
respectively, the two disks intersect transversely there. This
contradiction proves \textbf{Claim~II}.

Finally, let $x_i\to x$ in $\mathcal L$. By smooth approximation
of the disks, for each $i$ we may choose a point of an original
translate at distance less than $1/i$ from $x_i$, whose tangent
plane is within $1/i$ of the plane at $x_i$ in the Grassmannian.
By the proof of \textbf{Claim~I} every subsequence has a further pointed
limit passing through $x$. By \textbf{Claim~II} its tangent plane at $x$
is uniquely determined. Hence the tangent planes at $x_i$ converge
to that at $x$. The invariance of the germs follows from the
invariance of the family and \textbf{Claim~II}. This completes the proof.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Graphs between vertical planes}

In this subsection we first consider a minimal graph defined over a
strip from which the axis has been removed. We shall show that under
the boundary conditions specified below the strip must be the whole
base off the axis and the graph must be affine. For this purpose we
shall prove that the subgraph, suitably extended, minimizes perimeter.

Recall that for a measurable set $E$ the distributional derivative
of its characteristic function is defined by
\begin{align*}
    \langle D\mathbf1_E,V\rangle=-\int_E\operatorname{div}V
    \qquad (V\in C_c^\infty(\mathbb{R}^8,\mathbb{R}^8)).
\end{align*}
When this derivative is a locally finite vector measure, the perimeter
in an open set $U$ is its total variation $|D\mathbf1_E|(U)$.
For a smooth boundary the divergence theorem identifies this measure
with boundary area, and $D\mathbf1_E$ is minus the outward unit
normal times that area. The advantage of the measure formulation is
that we can work across the missing axis before knowing anything
about the graph there.

\Needspace{6\baselineskip}
\begin{lemma}[A graph over a punctured strip]\label{lem-strip}
Let $k\in\{2,4,6\}$ and use $x=(y,W)\in\mathbb{R}^{7-k}\times\mathbb{R}^k$. Let
$D=J\times\mathbb{R}^{6-k}\times(\mathbb{R}^k\setminus\{0\})$ in $(y,W)$, where $J$ is
a nonempty open interval, possibly unbounded at either or both ends, in a fixed
orthonormal coordinate $y_1$. Suppose $z=f(x)$ is a smooth minimal graph on $D$. At
each finite endpoint assume that $f$ tends to $+\infty$ or $-\infty$. Assume also
that the upward normal tends to a fixed unit vector perpendicular to that wall. Both
limits are locally uniform along the wall away from $W=0$. Then $J=\mathbb{R}$ and
$f$ is affine.
\end{lemma}

\Needspace{3\baselineskip}
\begin{proof}
Let $E$ coincide with the subgraph $\{z<f(x)\}$ over $D$.
If $f$ tends to $+\infty$ at a finite endpoint of $J$, we
include in $E$ the whole half-space exterior to that wall. If
$f$ tends to $-\infty$, we leave the corresponding half-space
empty. Since we consider sets up to sets of measure zero, the values
on the walls and on the axis are immaterial.

\proofpart{Claim~I.}
The upward unit normal to the graph admits an extension $B$ of
unit length satisfying $\operatorname{div}B=0$ in the sense of
distributions on $\mathbb{R}^8$.

In fact, we extend the upward normal along the vertical lines over
$D$, and beyond each wall we take its constant limiting value.
Thus in the coordinates $(x,z)$ we have over $D$
\[
 B=\frac{(-D_xf,1)}{\sqrt{1+|D_xf|^2}} .
\]
By our assumption $B$ is continuous off the axis. Let
$v=(1+|Df|^2)^{1/2}$. Since $B$ is independent of $z$ over
$D$, by the minimal surface equation we obtain
\begin{align*}
    \operatorname{div} B
      =-\sum_{i=1}^{7}\partial_i(f_i/v)
      =-\frac{1}{v}\sum_{i,j=1}^{7}
          \left(\delta_{ij}-\frac{f_if_j}{v^2}\right)f_{ij}=0.
\end{align*}
We next verify the equation across a wall away from the axis.
Let $s$ be the signed distance to this wall and let $a$ be the
unit vector in the direction of increasing $s$. Given a smooth
test function $\phi$ supported near this wall off the axis,
integrating $B\cdot D\phi$ over the two regions $s<-\delta$
and $s>\delta$ and adding the resulting identities, we obtain
\begin{align*}
    \int_{s=-\delta}\phi B\cdot a
       -\int_{s=\delta}\phi B\cdot a.
\end{align*}
By locally uniform convergence of the traces the two integrals
have the same limit as $\delta\downarrow0$. Moreover, the volume
of the omitted slab on the support of $\phi$ tends to zero. Hence
$\operatorname{div}B=0$ distributionally off the axis.

It remains to verify the equation across the axis. Let $\xi_\epsilon$
be a smooth cutoff equal to zero for $|W|\leq\epsilon$ and one for
$|W|\geq2\epsilon$, with $|D\xi_\epsilon|\leq C/\epsilon$.
Since $k\geq2$, for any bounded set $K$ we have
\begin{align*}
    \int_K|D\xi_\epsilon|
    \leq \frac C\epsilon\,|K\cap\{|W|\leq2\epsilon\}|
    \leq C_K\epsilon^{k-1}\longrightarrow0.
\end{align*}
Testing with $\xi_\epsilon\phi$ for $\phi$ supported in $K$ gives
\begin{align*}
    \left|\int \xi_\epsilon B\cdot D\phi\right|
      =\left|\int\phi B\cdot D\xi_\epsilon\right|
      \leq \|\phi\|_\infty C_K\epsilon^{k-1}.
\end{align*}
Letting $\epsilon\downarrow0$ and applying the dominated convergence
theorem, we obtain $\int B\cdot D\phi=0$. This proves \textbf{Claim~I}.

\proofpart{Claim~II.}\phantomsection\label{calc-17}%
The set $E$ is locally perimeter minimizing in $\mathbb{R}^8$.

To begin with, we show that no perimeter occurs on the walls away
from the axis. In fact, given a point of a wall with $W\ne0$ and
height $z_0$, if $f$ tends to $+\infty$ at this wall, then
$f>z_0+1$ in a sufficiently small neighborhood on the strip side.
Since we included the exterior half-space in $E$, the set $E$
has full measure near the given point. Similarly, if $f$ tends
to $-\infty$, then $E$ has measure zero near this point.

Consequently, off the axis the perimeter measure of $E$ is precisely
the area measure $\sigma$ of the graph with outward unit normal
$B$. We extend $\sigma$ by zero on the axis. Denote a smooth
mollification of $B$ by $B_\delta$. By \textbf{Claim~I} we have
$\operatorname{div}B_\delta=0$ and $|B_\delta|\leq1$.
Given any $0\leq\eta\in C_c^\infty(\mathbb{R}^8)$, integrating by
parts off the axis yields
\begin{align*}
    \int\eta\xi_\epsilon B_\delta\cdot B\,d\sigma
    =\int_E B_\delta\cdot D(\eta\xi_\epsilon)\,dx\,dz
    \leq\int |D(\eta\xi_\epsilon)|.
\end{align*}
Here $B_\delta=\rho_\delta*B$ for a nonnegative smooth kernel
of integral one supported in the ball of radius $\delta$.
Convolution commutes with distributional divergence, and the triangle
inequality gives $|B_\delta|\leq1$. At fixed $\epsilon$ the
support of $\eta\xi_\epsilon$ stays off the axis, so $B_\delta$
converges uniformly to $B$ there. Sending $\delta\downarrow0$
first replaces $B_\delta\cdot B$ by one. On the right we have
\begin{align*}
    \int |D(\eta\xi_\epsilon)|
    \leq\int |D\eta|+\|\eta\|_\infty
         \int_{\operatorname{supp}\eta}|D\xi_\epsilon|.
\end{align*}
By the estimate in the proof of \textbf{Claim~I}, the last term tends to
zero as $\epsilon\downarrow0$. Applying Fatou's lemma on the left,
without assuming beforehand that the graph has locally finite area,
we obtain
\[
 \int\eta\,d\sigma\leq\int|D\eta| .
\]
In particular, $\sigma$ is locally finite. We now claim that
$D\mathbf1_E=-B\sigma$ on the whole space. In fact, for any smooth
compactly supported vector field $V$, integrating by parts with
$\xi_\epsilon V$ gives
\begin{align*}
    \int_E \xi_\epsilon\operatorname{div}V
      =\int \xi_\epsilon V\cdot B\,d\sigma
          -\int_E V\cdot D\xi_\epsilon.
\end{align*}
Letting $\epsilon\downarrow0$, the last term tends to zero by the
same cutoff estimate and the other terms converge by dominated
convergence. This proves the asserted identity. Since $|B|=1$
on the graph, it follows that $|D\mathbf1_E|=\sigma$.

We shall use $B$ as a calibration, that is, its flux gives precisely
the area of the graph, whereas the flux across a competitor is at
most the perimeter of the competitor. Let $U$ be a bounded open
set and $F$ a set of locally finite perimeter agreeing with $E$
outside a compact subset of $U$. Choose
$0\leq\eta\leq1$ smooth with compact support in $U$ and equal to
one on a neighborhood of this compact subset. Since
$\operatorname{div}(\eta B_\delta)=0$ wherever $E$ and $F$
differ, we have
\begin{align*}
    \int\eta B_\delta\cdot B\,d\sigma
    =\int_E\operatorname{div}(\eta B_\delta)
    =\int_F\operatorname{div}(\eta B_\delta)
    \leq\int\eta\,d|D\mathbf1_F|.
\end{align*}
Here in the last inequality we have used $|B_\delta|\leq1$ and the
definition of the distributional derivative, namely,
\begin{align*}
    \int_F\operatorname{div}(\eta B_\delta)
       =-\int\eta B_\delta\cdot dD\mathbf1_F
       \leq\int\eta |B_\delta|\,d|D\mathbf1_F|.
\end{align*}
By using the smooth field $B_\delta$ we avoid assigning values to
$B$ on the boundary of a possibly nonsmooth competitor. Letting
$\delta\downarrow0$, by dominated convergence on the graph we obtain
$\int\eta\,d\sigma\leq\int\eta\,d|D\mathbf1_F|$. On the other hand,
since the perimeter measures agree where $\eta\ne1$, we have
$\int_U(1-\eta)\,d\sigma=\int_U(1-\eta)\,d|D\mathbf1_F|$.
Adding these two relations yields $\sigma(U)\leq |D\mathbf1_F|(U)$,
which proves \textbf{Claim~II}.

\proofpart{Claim~III.}
For any smooth graph point $q$, the density ratio
$\sigma(B_R(q))/(\omega_7 R^7)$ tends to one as $R\longrightarrow\infty$.

In the following all balls are Euclidean ambient balls. In the
estimate for $\int\eta\,d\sigma$ obtained above, we choose
$\eta=1$ on $B_R(q)$ with support in $B_{2R}(q)$ and
$|D\eta|\leq C/R$. Since $|B_{2R}(q)|\leq C R^8$, we obtain
$\sigma(B_R(q))\leq CR^7$. By \textbf{Claim~II} and the monotonicity formula,
the density ratio has a finite limit $\Theta_\infty\geq1$.

Let $E_R=(E-q)/R$. Changing variables in the definition of the
distributional derivative yields
\begin{align*}
    \int_{E_R}\operatorname{div}V(x)\,dx
      =R^{-7}\int_E\operatorname{div}_y\big[V((y-q)/R)\big]\,dy.
\end{align*}
Taking the supremum over test fields of norm at most one supported
in $B_s(0)$ yields
$|D\mathbf1_{E_R}|(B_s(0))=R^{-7}\sigma(B_{sR}(q))$.

It follows that the sets $E_R$ have uniformly bounded perimeter
on each fixed ball. Hence by compactness for locally perimeter-minimizing
sets~\cite[Sections~21.4--21.5]{Maggi}, there exists a sequence
$R_j\longrightarrow\infty$ such that $E_{R_j}$ converge locally in $L^1$
to a minimizing set $E_\infty$, and their perimeter measures converge
weakly to $|D\mathbf1_{E_\infty}|$. Consequently, at each continuity
radius $s>0$, we have
\begin{align*}
    \frac{|D\mathbf1_{E_\infty}|(B_s(0))}{\omega_7s^7}
    =\lim_{j\longrightarrow\infty}\frac{\sigma(B_{sR_j}(q))}{\omega_7(sR_j)^7}
    =\Theta_\infty\geq1.
\end{align*}
Write $\mu_\infty=|D\mathbf1_{E_\infty}|$ and define the
measure-theoretic outward normal $\nu_\infty$ by
$D\mathbf1_{E_\infty}=-\nu_\infty\mu_\infty$.
It has norm one $\mu_\infty$-almost everywhere by the definition
of total variation. This gives a normal wherever the integral needs
one, even before we know the regularity of the cone.
A continuity radius is
one for which $\mu_\infty(\partial B_s)=0$, as needed to pass from
weak convergence to convergence of ball measures. At most countably
many radii fail this condition because the spheres are disjoint and
the measure is locally finite. The boundary is stationary since the
set minimizes perimeter under compactly supported deformations. For
two continuity radii $0<a<b$, the stationary monotonicity formula
at the origin reads
\begin{align*}
    \frac{\mu_\infty(B_b)}{b^7}-\frac{\mu_\infty(B_a)}{a^7}
     =\int_{B_b\setminus B_a}
        \frac{|x\cdot\nu_\infty(x)|^2}{|x|^9}\,d\mu_\infty(x).
\end{align*}
Since both ratios on the left hand side are equal to
$\omega_7\Theta_\infty$, the integral on the right hand side must
vanish. Letting $a\downarrow0$ and $b\longrightarrow\infty$ through continuity
radii, we obtain $x\cdot\nu_\infty(x)=0$ for $\mu_\infty$-almost
every $x$. In other words, if $\chi=\mathbf1_{E_\infty}$, then
$x\cdot D\chi=0$ in the sense of distributions.

We now show that $E_\infty$ is a cone. Given any
$\phi\in C_c^\infty(\mathbb{R}^8)$, let
$I(t)=\int\chi(tx)\phi(x)\,dx$ for $t>0$. Changing variables
before differentiating, so that we differentiate only smooth
functions of $t$, we obtain
\begin{align*}
    I(t)&=t^{-8}\int\chi(y)\phi(y/t)\,dy,\\
    I'(t)&=-t^{-9}\int\chi(y)
          \big[8\phi(y/t)+(y/t)\cdot D\phi(y/t)\big]\,dy.
\end{align*}
The bracket is $\operatorname{div}_y(y\phi(y/t))$. Hence
\begin{align*}
    \frac{d}{dt}\int_{\mathbb{R}^8}\chi(tx)\phi(x)\,dx
    =t^{-9}\big\langle x\cdot D\chi,\phi(\cdot/t)\big\rangle=0.
\end{align*}
Hence $I(t)=I(1)$ for all $t>0$. Since $\phi$ is arbitrary,
we have $\chi(tx)=\chi(x)$ almost everywhere for each fixed $t>0$.
Taking the points of density one as the representative of $E_\infty$
gives exact invariance under dilations, since a ball about $x$
dilates to a ball about $tx$ with the same proportion of its volume
in the set. Moreover, this representative is open by the two-sided
density estimates for perimeter minimizers~\cite[Section~21.4]{Maggi}.
Since its perimeter is positive on a ball, $E_\infty$ can be
neither empty nor the whole space up to a set of measure zero.

On the other hand, by the definition of $E$, on almost every
vertical line $\mathbf1_E$ is nonincreasing in $z$. Thus its
averages over balls of a given radius are nonincreasing as their
centers move upward. The same holds for each $E_{R_j}$. Passing
to the limit in these averages by local $L^1$ convergence, we
conclude that $E_\infty$ is directed in the positive $z$ direction.
By Schn\"urer~\cite[Corollary~4.6]{Sch}, any nontrivial directed
minimizing cone in ambient dimension at most eight is a half-space.
Consequently $\Theta_\infty=1$, which proves \textbf{Claim~III}.

We are now in a position to finish the proof. Since $q$ is a smooth
point of the graph, the density ratio tends to one also as $R\downarrow0$.
By \textbf{Claim~III} and monotonicity, the ratio must be identically one for
all $R>0$. Arguing as above, we conclude that $E$ is a cone about
$q$ up to a set of measure zero.

Translating $q$ to the origin, for each point $x$ of the perimeter
support we have $tx$ in the support for all $t>0$. Letting
$t\downarrow0$ along this ray, we see that $x$ lies in the tangent
plane at the origin. Conversely, near the origin the support is a
smooth graph over a disk in this plane. Since it lies in the plane,
it contains the disk itself, and by dilation it contains the whole
plane. Hence the original graph lies in an affine hyperplane which
is nonvertical at $q$, that is, $f$ is affine on $D$. If $J$
had a finite endpoint, this would contradict the assumed divergence
of $f$ at the corresponding wall. Therefore $J=\mathbb{R}$.
\end{proof}

Combining the preceding two lemmas with the vertical case considered
in \textbf{Section~\ref{sec-geometry}}, we can now prove the main result of
this section.

\Needspace{6\baselineskip}
\begin{proposition}[Axial translates of a nonflat limit must cross]\label{prp-flat-limit}
Let $X$ be a pointed limit as in \seeitem{Lemma}{lem-pointed}. Suppose no two disks in
the family of \seeitem{Lemma}{lem-limit} meet transversely. Then $X$ is flat. In fact,
every disk of the resulting $\mathcal L$ lies in an affine hyperplane containing the
$W$ directions in its tangent space. Each connected parameter immersion furnished by
\seeitem{Lemma}{lem-limit} maps by a covering onto the part of one such plane in $\mathcal U$.
\end{proposition}

\Needspace{3\baselineskip}
\begin{proof}
Let $\mathcal L$ be as in \seeitem{Lemma}{lem-limit}. For each
local choice of unit normal $\nu$, let $u=\nu\cdot Z$, where
$Z=\partial_z$. By the uniqueness and continuity of the tangent
planes, $|u|$ is well defined and continuous on $\mathcal L$.
Moreover, since the tangent planes are preserved by axial translations,
$|u|$ depends only on $(y,W)$.

\proofpart{Claim~I.}
On each connected parameter immersion of \seeitem{Lemma}{lem-limit}
we have either $u\equiv0$ or $|u|>0$ everywhere.

In fact, by the Jacobi equation for translations we have
$\Delta u+S u=0$ on each disk, where $S$ is as in
\seeitem{Definition}{def-poisson}. It suffices to show that $u$
has one weak sign in a neighborhood of any given point. For this
purpose, writing the disk as a graph of $h$ over its tangent plane,
we denote by $e$ a unit normal to this plane and decompose
$Z=Z_T+(Z\cdot e)e$. Then the height of the translated disk is
\[
 h_t(\xi)=h(\xi-tZ_T)+t Z\cdot e .
\]
By \seeitem{Lemma}{lem-limit}, whenever $h_t=h$ at a point, the
two functions must agree in a neighborhood of that point. Hence on
a fixed smaller ball, for each sufficiently small $t>0$, the zero
set of $h_t-h$ is both open and closed. Consequently either
$h_t\equiv h$, or $h_t>h$ everywhere, or $h_t<h$ everywhere
on this ball. Choosing a sequence $t\downarrow0$ along which the
differences have the same weak sign and observing that
\begin{align*}
    \lim_{t\downarrow0}\frac{h_t-h}{t}
    =Z\cdot e-Dh\cdot Z_T
    =\sqrt{1+|Dh|^2}\,u
\end{align*}
for the normal pointing toward $e$, we conclude that $u$ has one
weak sign on the ball. By Harnack's inequality applied to $u$ or
$-u$, if $u$ vanishes at an interior point, it vanishes in a
neighborhood of this point. Thus its zero set is open and closed
on each connected parameter immersion, which proves \textbf{Claim~I}.

If $u\equiv0$, then $Z$ is tangent everywhere. By
\seeitem{Lemma}{lem-vanish} and \seeitem{Lemma}{lem-plane}, the
immersion is flat and its image is the entire part in $\mathcal U$
of a vertical plane $v_0\cdot y=c$, where $v_0\in\mathbb{S}^{6-k}$.

\proofpart{Claim~II.}\phantomsection\label{calc-18}%
Each connected component of the projection of $\{|u|>0\}$ onto
the $(y,W)$ space is a strip $D$ as in \seeitem{Lemma}{lem-strip}.
Moreover, there exists a smooth minimal graph over $D$ such that
every disk over $D$ agrees locally with an axial translate of this
graph.

Since we may translate each point of $\mathcal L$ to the level
$z=0$, its projection onto
$\mathbb{R}^{7-k}\times(\mathbb{R}^k\setminus\{0\})$ is relatively
closed. By \textbf{Claim~I} and the above discussion the projection of the
zero set of $|u|$ is a relatively closed union of full plane sections.
These sections must be parallel. Otherwise two of them would intersect
off the axis and have different tangent planes at their point of
intersection, contrary to \seeitem{Lemma}{lem-limit}. On the other
hand, by the implicit function theorem the projection of $\{|u|>0\}$
is open, and it is relatively closed in the complement of these
sections. Hence, choosing $y_1$ perpendicular to the sections,
we see that each component is a whole complementary strip $D$,
possibly the entire base.

Over $D$ each disk is locally the graph of a function of $(y,W)$.
Given two such functions, at any point of their common domain we can
translate one graph in the direction of $Z$ so that the graphs
intersect over this point. By the uniqueness of the tangent plane
the differentials of the two functions agree there. Hence these
differentials define a single smooth closed one-form $\alpha$ on
$D$.

We assert that $\alpha$ is exact. Indeed, contracting the $y$
coordinates and normalizing $W$, we see that $D$ retracts onto a
copy of $\mathbb{S}^{k-1}$. If $k\geq4$, then $D$ is simply
connected. If $k=2$, it suffices to verify that the integral of
$\alpha$ along a generating circle vanishes. A vector $(v,s)$
in base and height coordinates is tangent precisely when
$s=\alpha(v)$. By tangency of $\Omega W$, we have
$\alpha(0,\Omega W)=0$. In coordinates in which
$\Omega(w_1,w_2)=\omega(-w_2,w_1)$, $\omega\ne0$, let
$\gamma(\theta)=(y,r\cos\theta,r\sin\theta)$ with $y,r$ fixed.
Since $\gamma'=(0,\Omega W/\omega)$, we obtain
\begin{align*}
    \int_\gamma\alpha=\omega^{-1}\int_0^{2\pi}
                     \alpha_{\gamma(\theta)}(0,\Omega W)\,d\theta=0.
\end{align*}
By Stokes' theorem the integral of a closed one-form is invariant
under homotopy of loops. Thus for $k=2$ every period is an integer
multiple of the above integral, whereas for $k\geq4$ every loop
contracts to a point. In either case all periods vanish. Fixing
$x_0\in D$ and integrating $\alpha$ from $x_0$ to $x$, we
therefore obtain a smooth function $f(x)$ independent of the path,
with $df=\alpha$. On any connected graph chart with height $h$,
we have $d(f-h)=0$. Hence $f-h$ is constant there. In particular,
the graph of $f$ is minimal. This proves \textbf{Claim~II}.

It remains to show that $f$ satisfies the boundary conditions of
\seeitem{Lemma}{lem-strip} whenever the interval $J$ has a finite
endpoint. Denote the inward unit normal of the corresponding wall
in the base by $a$. By continuity of the unoriented tangent planes,
the upward graph normals $\nu$ approach the line spanned by
$(a,0)$. In particular, in a sufficiently thin connected
neighborhood of any compact connected patch of the wall,
$|\nu\cdot(a,0)|>1/2$, so the sign of this component is constant.
Since the wall off the axis is connected, considering overlapping
patches we obtain the same limiting sign along the whole wall,
with locally uniform convergence. On the other hand, we have
\begin{align*}
    \partial_a f=-\frac{\nu\cdot(a,0)}{\nu\cdot Z}
\end{align*}
in the $(x,z)$ coordinates. Since the numerator tends to $1$
or $-1$ and the denominator tends to zero through positive values,
$\partial_a f$ has a fixed sign near each compact patch and
$|\partial_a f|\longrightarrow\infty$.

We now show that the height must tend to $+\infty$ or $-\infty$
at this wall. Fix an inward normal segment and denote by $h(s)$
the height at distance $s>0$ from the wall. By the monotonicity
of $h$ near zero, $\lim_{s\downarrow0}h(s)$ exists in the extended
real line. Suppose that this limit is finite. Then for all
sufficiently small $0<s<s'$ we have
\begin{align*}
    \int_s^{s'}\sqrt{1+|h'(t)|^2}\,dt
    \leq s'-s+|h(s')-h(s)|.
\end{align*}
In fact, since $h'$ has one sign, we have
$\int_s^{s'}|h'|=|h(s')-h(s)|$, and the above inequality follows
from $\sqrt{1+b^2}\leq1+|b|$. In particular, the length tends to
zero as $s,s'\downarrow0$. Notice that an unbounded derivative
can be integrable, so that $|h'|\longrightarrow\infty$ alone does not imply
divergence of $h$.

Since every point of $D$ belongs to the projection of $\mathcal L$
and $\mathcal L$ is invariant under axial translations, the whole
graph of $f$ lies in $\mathcal L$. Starting at a point of this
graph, we lift the segment toward the wall to the connected parameter
immersion through that point.
By \textbf{Claim~II} and the fact that $|u|>0$, the lift exists locally.
Since $r=|W|$ is a positive constant along the segment, dividing
the above length estimate by $r$ shows that the lift is Cauchy at
the lower endpoint of its maximal interval of existence. Hence it
converges by completeness of the conformal metric. If this endpoint
were an interior point of the strip, we would have $|u|>0$ there
and could continue the lift by the implicit function theorem.
Consequently the endpoint must be on the wall, where $u=0$. This
contradicts \textbf{Claim~I}, since $|u|>0$ at the initial point.

Therefore $\lim_{s\downarrow0}h(s)=-\infty$ if $h'>0$ near zero,
and $\lim_{s\downarrow0}h(s)=+\infty$ if $h'<0$ near zero.
By monotonicity and Dini's theorem applied to the arctangent of the
height, the convergence is uniform on each compact patch of the wall.
Thus all the assumptions of \seeitem{Lemma}{lem-strip} are satisfied.
It follows that $f$ is affine. By \textbf{Claim~II} every disk over $D$
is flat. Combining this with the case $u\equiv0$ and applying
\seeitem{Lemma}{lem-plane}, we obtain the desired conclusion.
\end{proof}

\Needspace{7\baselineskip}

\section{Multiplicity of a flat limiting immersion}\label{sec-cover}

By the preceding section, under the assumption that the translated
disks do not intersect transversely, the limiting immersion is a
covering of the part of an affine hyperplane off the axis. In this
section we shall show that this covering must be one-to-one. For
this purpose the estimate \eqref{e8} on the parameter manifold will
play an important role.

In fact, if the covering were nontrivial, we could find a function
$u\in W^{1,2}(L)$ such that $\Delta u\in L^2(L)$, whereas one
of its second derivatives fails to be square integrable. The idea
is to choose the angular dependence of $u$ in such a way that the
singular radial second derivative cancels with the other terms in
the Laplacian. The admissible angular frequencies depend on the
number of sheets.

\begin{lemma}\label{lem-no-cover}
Let $X:L^7\to\mathcal U$ be a flat rotational immersion as in
\seeitem{Definition}{def-limit}. Suppose it is a smooth limit on
compact parameter domains of complete stable minimal immersions.
Then $X$ maps $L$ one-to-one onto $P\cap\mathcal U$, where
$P$ is its affine hyperplane.
\end{lemma}

\begin{proof}
By \seeitem{Lemma}{lem-plane}, $L$ is a connected cover of
\begin{align*}
    P\cap\mathcal U
    \simeq \mathbb{R}^{7-k}\times(\mathbb{R}^k\setminus\{0\}).
\end{align*}
If $k\geq4$, the above space is simply connected and the assertion
follows immediately. In the following we assume that $k=2$. Since
the fundamental group of the target is $\mathbb{Z}$, its subgroups
are $m\mathbb{Z}$, $m\geq1$, and the zero subgroup. Hence, by the
classification of connected covering spaces, in the ordinary induced
metric we have
\begin{align*}
    L=\mathbb{R}^5_Y\times(0,\infty)_r\times T_\theta,\qquad
    g=|dY|^2+dr^2+r^2d\theta^2,
\end{align*}
where $T=\mathbb{R}/(2\pi m\mathbb{Z})$ or $T=\mathbb{R}$.
Indeed, in the last two Euclidean coordinates the universal covering
map is given by $(r,\theta)\mapsto(r\cos\theta,r\sin\theta)$,
$\theta\in\mathbb{R}$. Since one turn about the origin increases
the lifted angle by $2\pi$, for the subgroup $m\mathbb{Z}$ the
first return occurs after $m$ turns, whereas for the zero subgroup
there is no return. Differentiating the above map with respect to
$r$ and $\theta$, we obtain $(\cos\theta,\sin\theta)$ and
$r(-\sin\theta,\cos\theta)$, respectively. These two vectors are
orthogonal and of lengths $1$ and $r$, which gives the asserted
expression for $g$.

Consequently $d\mu=r\,dY\,dr\,d\theta$ and
\begin{align*}
    \Delta=\Delta_Y+\partial_{rr}+r^{-1}\partial_r+r^{-2}\partial_{\theta\theta},
    \qquad \nabla^2u(\partial_r,\partial_r)=\partial_{rr}u.
\end{align*}
Indeed the determinant of the metric is $r^2$, and the inverse
angular entry is $r^{-2}$. Thus
\begin{align*}
    |\nabla u|^2
      &= |D_Yu|^2+|u_r|^2+r^{-2}|u_\theta|^2,\\
    \Delta u
      &=\Delta_Yu+\frac1r\partial_r(r u_r)
                            +\frac1r\partial_\theta(r^{-1}u_\theta).
\end{align*}
Moreover, since the radial coordinate curves are unit speed straight
lines, $\nabla_{\partial_r}\partial_r=0$. Computing the squared norm
of the Hessian in the orthonormal frame consisting of the $Y$
directions, $\partial_r$ and $r^{-1}\partial_\theta$, we obtain
$|\nabla^2u|^2\geq |u_{rr}|^2$. Hence by \eqref{e8}, whenever
$u\in W^{1,2}(L)$ and $\Delta u\in L^2(L)$, we must have
$\partial_{rr}u\in L^2(L)$. Applying this observation separately
to the real and imaginary parts, we see that the same conclusion
holds for complex-valued functions.

We proceed by contradiction. Assume that the covering is nontrivial.
We divide the proof into the following two cases.

\proofpart{Case~I.}\phantomsection\label{calc-19}%
Suppose that $T=\mathbb{R}/(2\pi m\mathbb{Z})$ for some integer $m\geq2$.

Let $\alpha=1/m$ and choose $0\ne\psi\in C_c^\infty(\mathbb{R}^5)$.
Let $\chi$ be a smooth function of $r$ satisfying $\chi=1$
for $r\leq1$ and $\chi=0$ for $r\geq2$. We define
\begin{align*}
    u=\psi(Y)\chi(r)r^\alpha e^{i\alpha\theta}.
\end{align*}
Since $e^{2\pi i m\alpha}=1$, the above function is single-valued
on $L$. To see the reason for choosing the same exponent in the
radial and angular factors, let $v=r^\beta e^{i\alpha\theta}$.
By direct differentiation we have
\begin{align*}
    v_r&=\beta r^{\beta-1}e^{i\alpha\theta},&
    v_{rr}&=\beta(\beta-1)r^{\beta-2}e^{i\alpha\theta},\\
    v_\theta&=i\alpha v,& v_{\theta\theta}&=-\alpha^2v.
\end{align*}
Substituting these expressions into the polar part of the Laplacian,
we obtain $(\beta^2-\alpha^2)r^{\beta-2}e^{i\alpha\theta}$.
Thus we may take $\beta=\alpha$ or $\beta=-\alpha$ to make
this expression vanish. We choose the positive root so that the
gradient is square integrable near the axis. With $\beta=\alpha$,
by the product rule we have
\begin{align*}
    \Delta(\psi\chi v)
      =(\Delta_Y\psi)\chi v
        +\psi\left(\chi''+\frac{1+2\alpha}{r}\chi'\right)v.
\end{align*}
In particular, since $\chi=1$ for $0<r<1$ and
\[
 \alpha(\alpha-1)+\alpha-\alpha^2=0,
\]
we obtain in this region
\begin{align*}
    \Delta u&=(\Delta_Y\psi)r^\alpha e^{i\alpha\theta},\\
    |\nabla u|^2&=|D\psi|^2r^{2\alpha}
               +2\alpha^2|\psi|^2r^{2\alpha-2},\\
    |\partial_{rr}u|^2&=\alpha^2(1-\alpha)^2|\psi|^2r^{2\alpha-4}.
\end{align*}
Since $T$ is compact and $\psi$ has compact support, all the
terms on $1\leq r\leq2$ are square integrable. Moreover,
$\int_0^1r^{2\alpha-1}\,dr=1/(2\alpha)<\infty$. Integrating the
above formulas with respect to $r\,dY\,dr\,d\theta$, we conclude
that $u\in W^{1,2}(L)$ and $\Delta u\in L^2(L)$. Here the axis
$r=0$ lies outside $L$, so no distributional boundary term occurs
there. On the other hand, we have
\begin{align*}
    \int_{\{r<1\}}|\partial_{rr}u|^2\,d\mu
    =2\pi m\alpha^2(1-\alpha)^2\|\psi\|_2^2
      \int_0^1 r^{2\alpha-3}\,dr=\infty.
\end{align*}
In fact, $\int_0^1 r^a\,dr<\infty$ if and only if $a>-1$.
Since $0<\alpha<1$, we have $2\alpha-1>-1$ for the gradient,
whereas $2\alpha-3<-1$ for the radial second derivative and
$\alpha(\alpha-1)\ne0$. This contradicts \eqref{e8}.

Notice that for $m=1$ the first positive angular frequency is
$1$, in which case the coefficient $\alpha(\alpha-1)$ vanishes.
Indeed $re^{i\theta}$ is linear in the two Cartesian coordinates.

\proofpart{Case~II.}\phantomsection\label{calc-20}%
Suppose that $T=\mathbb{R}$.

In this case the function $e^{i\alpha\theta}$ is no longer square
integrable in $\theta$. We shall therefore consider a superposition
of the functions used in \textbf{Case~I}, with frequencies in the interval
$(1/4,3/4)$. Let $\psi,\chi$ be as above. Denoting by
$\widehat u$ the unitary Fourier transform of $u$ with respect
to $\theta$, we define $u$ by
\begin{align*}
    \widehat u(Y,r,\xi)=\psi(Y)\chi(r)b(\xi)r^\xi,\qquad
    0\ne b\in C_c^\infty((1/4,3/4)).
\end{align*}
In other words,
\begin{align*}
    u(Y,r,\theta)=\frac{\psi(Y)\chi(r)}{\sqrt{2\pi}}
          \int_{\mathbb{R}} b(\xi)r^\xi e^{i\theta\xi}\,d\xi.
\end{align*}
Since the support of $b$ is a compact subset of $(1/4,3/4)$,
on any compact interval of positive radii the derivatives of the
integrand with respect to $r,\theta$ of any fixed order are bounded
uniformly on this support. Differentiating under the integral sign,
we see that $u$ is smooth for $r>0$. Moreover, as in \textbf{Case~I} the
polar part of the Laplacian vanishes for $0<r<1$, since
\begin{align*}
    (\partial_{rr}+r^{-1}\partial_r-\xi^2r^{-2})r^\xi=0.
\end{align*}
Hence, fixing $Y$ and $0<r<1$, by Plancherel's theorem in the
angular variable we obtain
\begin{align*}
    \int_{\mathbb{R}}|\nabla u|^2\,d\theta
      &=\int_{\mathbb{R}}|b(\xi)|^2
        \left(|D\psi|^2 r^{2\xi}
               +2\xi^2|\psi|^2 r^{2\xi-2}\right)\,d\xi,\\
    \int_{\mathbb{R}}|\Delta u|^2\,d\theta
      &=|\Delta_Y\psi|^2\int_{\mathbb{R}}|b(\xi)|^2 r^{2\xi}\,d\xi.
\end{align*}
Here the factor $2$ in the first identity comes from the equal
contributions of $\partial_r$ and $r^{-1}\partial_\theta$,
whose respective multipliers on $r^\xi e^{i\theta\xi}$ are
$\xi/r$ and $i\xi/r$. For all $\xi$ in the support of $b$
we have
\begin{align*}
    \int_0^1 r^{2\xi+1}\,dr\leq\int_0^1r^{2\xi-1}\,dr
    =\frac1{2\xi}\leq2.
\end{align*}
Integrating the preceding identities with respect to $r\,dr\,dY$
and applying Plancherel's theorem also to $u$, we obtain the
required integrability on $0<r<1$. On $1\leq r\leq2$ we use the
product formula of \textbf{Case~I} with $\alpha=\xi$, whose coefficients
are bounded uniformly on the support of $b$. Consequently,
$u\in W^{1,2}(L)$ and $\Delta u\in L^2(L)$.

On the other hand, we have $\partial_{rr}r^\xi=\xi(\xi-1)r^{\xi-2}$.
We first apply Plancherel's theorem at each fixed positive radius,
so that we need not assume beforehand that $\partial_{rr}u$ is
square integrable on $L$. Applying Tonelli's theorem to the
resulting nonnegative integrand, we obtain
\begin{align*}
    \int_{\{r<1\}}|\partial_{rr}u|^2\,d\mu
    =\|\psi\|_2^2\int_{\{b\ne0\}}\!|b(\xi)|^2\xi^2(1-\xi)^2
          \left(\int_0^1r^{2\xi-3}\,dr\right)d\xi=\infty.
\end{align*}
Indeed, whenever $b(\xi)\ne0$ we have $0<\xi<1$, and hence the
inner integral diverges. Since $b$ is smooth and not identically
zero, the set of such frequencies has positive measure. This again
contradicts \eqref{e8}. Combining Cases I and II, we conclude that
the covering must have degree one, as desired.
\end{proof}

\Needspace{7\baselineskip}

\section{Volume estimates for intrinsic balls}\label{sec-volume}

In this section we study the volume of an intrinsic ball of the
rescaled hypersurface under the assumption that the limiting
immersion is flat. By \seeitem{Lemma}{lem-no-cover}, we know that
this immersion covers the punctured hyperplane exactly once.
However, since the convergence is obtained by considering the
metric $r^{-2}g$, there may still be points of the intrinsic ball
which do not belong to the domains on which we have smooth convergence.
In fact, since the length of a curve in the metric $r^{-2}g$ is at
least the absolute change of $\log r$, any curve approaching the
axis has infinite length in this metric, whereas its length in the
induced metric $g$ may be finite.

We are going to show that for any fixed radius the volume of the
whole intrinsic ball tends to that of the Euclidean ball of the same
radius. For this purpose we first establish a monotonicity formula
and an estimate for the Dirichlet integral of a function which
separates two sets of positive volume. We then apply this estimate
to a function which equals one on the given sheet away from the
axis and vanishes off the sheet.

\subsection{Intrinsic monotonicity}
We write $B_s(p)$ for the intrinsic ball with center $p$ and
radius $s$. We will need the equality case of the intrinsic
monotonicity formula.

\begin{lemma}\label{lem-mono}
Let $X:M^n\to\mathbb{R}^{n+1}$ be a smooth minimal immersion.
Suppose that $M$ is connected, complete and without boundary.
Then for each $p\in M$, $|B_s(p)|/s^n$ is a nondecreasing
function of $s$ on $(0,\infty)$, and we have
$|B_s(p)|/s^n\geq\omega_n$ for all $s>0$. Moreover, if there
exists some $p\in M$ such that $|B_s(p)|/s^n=\omega_n$ for
all $s>0$, then the image of $X$ is an affine hyperplane.
\end{lemma}

\begin{proof}
Fix $p\in M$ and put $d(x)=d_M(x,p)$, $V(s)=|B_s(p)|$.
After translating $X(p)$ to the origin, we apply the intrinsic
monotonicity formula of Florit-Simon~\cite[Lemma~2.1]{FS}.
Since $M$ is complete without boundary, the formula holds for
all $0<a<b<\infty$. The mean curvature term vanishes. Dropping
the nonnegative square in that formula, we obtain
\begin{align*}
    \frac{V(b)}{b^n}-\frac{V(a)}{a^n}
    \geq\int_{B_b(p)\setminus B_a(p)}
       \frac{d(x)-|X(x)-X(p)|}{d(x)^{n+1}}\,d\mu(x)\geq0.
\end{align*}
The last inequality follows by comparing the length of a minimizing
geodesic with the length of the chord joining the images of its
endpoints. In normal coordinates centered at $p$, we have
\begin{align*}
    \frac{V(a)}{a^n}
      =\int_{|v|<1}\sqrt{\det g(av)}\,dv\longrightarrow\omega_n
      \qquad\textnormal{as }a\downarrow0.
\end{align*}
This proves the first assertion.

Suppose now that $V(s)=\omega_n s^n$ for every $s>0$. The integral
above vanishes on each annulus. Its integrand is continuous and
nonnegative away from $p$. Thus
$d(x)=|X(x)-X(p)|$ for all $x\in M$.
Let $\gamma$ be any unit speed minimizing geodesic starting from
$p$, of length $\ell>0$. Denote $c=X\circ\gamma$ and
$e=(c(\ell)-c(0))/\ell$. Since $|c'|=|e|=1$, we have
\begin{align*}
    \int_0^\ell |c'(t)-e|^2\,dt
     =2\ell-2\langle c(\ell)-c(0),e\rangle=0.
\end{align*}
It follows that $c'(t)=e$ for all $0\leq t\leq\ell$, that is,
$c(t)=X(p)+t\,dX_p(\gamma'(0))$. Since by the Hopf--Rinow
theorem any point of $M$ can be joined to $p$ by such a
geodesic, we have $X(M)\subset X(p)+dX_p(T_pM)$.

Conversely, for any $w\in dX_p(T_pM)$, choose $v\in T_pM$
such that $dX_p(v)=w$. By completeness the geodesic with initial
data $(p,v)$ exists for all $0\leq t\leq1$. Since $X$ is a local
isometry into the above plane, it preserves the geodesic equation.
Hence the image of this geodesic is $X(p)+tw$, $0\leq t\leq1$.
In particular $X(p)+w\in X(M)$, which proves the assertion.
\end{proof}

\subsection{A lower bound for the Dirichlet integral}
In this subsection we establish the following estimate of~\cite{Gap}.
Observe that the second factor in \eqref{eq-sep} depends on the
integral of $f^2$ over $B_R(p)$. Hence for any given $R>0$,
even when we have no upper bound for the volume of $B_R(p)$, we
can still obtain a lower bound for the Dirichlet integral if the
integral of $f^2$ is bounded and \eqref{eq-phases} holds. We
include the proof for completeness.

\begin{proposition}\label{prp-packet}
Fix $n\geq3$, $\sigma=1/32$ and $\kappa=10(n+2)$.
For every sufficiently small $\gamma>0$ there is
$\epsilon=\epsilon(n,\gamma)>0$ with the following property.
Let $X:M^n\to\mathbb{R}^{n+1}$ be a smooth two-sided stable minimal
immersion of a complete connected manifold without boundary.
Let $f:B_R(p)\to[0,1]$ be locally Lipschitz. If
\begin{align}\label{eq-phases}
    \min\bigl\{|B_{\sigma R}(p)\cap\{f\leq1/4\}|,
                 |B_{\sigma R}(p)\cap\{f\geq3/4\}|\bigr\}
    \geq \gamma R^n,
\end{align}
then
\begin{align}\label{eq-sep}
    \left(R^{2-n}\int_{B_R(p)}|df|^2\right)
    \left(1+R^{-n}\int_{B_R(p)} f^2\right)^\kappa\geq\epsilon.
\end{align}
\end{proposition}

\begin{proof}
We proceed by contradiction. In the following we denote by
$E=R^{2-n}\int_{B_R}|df|^2$ the normalized Dirichlet integral
and put $V=1+R^{-n}\int_{B_R}f^2$, where $B_R=B_R(p)$.
We may assume that $E<\infty$, since otherwise the assertion
follows immediately. Suppose that \eqref{eq-phases} holds and
$EV^\kappa<\epsilon$, where $0<\epsilon\leq1$ will be chosen
sufficiently small depending only on $n$ and $\gamma$.

We are going to show that there exist a ball of radius $R/4$
and a function on this ball satisfying \eqref{eq-phases} with the
same $\gamma$, for which the corresponding quantity is at most
$EV^\kappa/2$. Observe that if we simply restrict $f$ to a
smaller ball, its normalized Dirichlet integral may increase by
a factor of $4^{n-2}$. For this reason we first modify $f$
so that its differential vanishes outside a set of small volume.
By considering the orthogonal projection of a suitable one-form
onto the closure of the space of gradients, we can further decrease
the Dirichlet integral while preserving the two inequalities on
the values of $f$ in \eqref{eq-phases} except on a set of small
volume. We will then choose the center of the smaller ball so that
both sets satisfy the required volume estimates. Repeating this
argument, we will obtain a contradiction to the Poincar\'e inequality
in a coordinate neighborhood.

We divide the proof into five steps. In the following $C$ denotes
a positive constant depending only on $n$, which may vary from
line to line.

\proofpart{Step~1.}
We first derive a differential inequality for the volume of a set
of locally finite perimeter in $B_t(p)$. Let $q=n/(n-1)$ and
$2^*=2n/(n-2)$. Since $M$ is minimal, by the Michael--Simon
inequality~\cite{MS} we have
\begin{align*}
    \|g\|_q\leq S_n\int_M|dg|,\qquad \|g\|_{2^*}\leq C\|dg\|_2
\end{align*}
for any compactly supported Lipschitz function $g$ on $M$.
The second inequality is the consequence of the first one obtained
in \seeitem{Definition}{def-poisson}.

We shall also use the first inequality for compactly supported
functions of bounded variation. Since $M$ is complete, by
G\"uneysu and Pallara~\cite[Theorem~2.12]{GP} we may choose
$g_i\in C_c^\infty(M)$ with $g_i\to g$ in $L^1$ and
$\int_M|dg_i|\to |Dg|(M)$. Passing to an almost everywhere
convergent subsequence and applying Fatou's lemma, we obtain
\[
    \|g\|_q\leq\liminf_i\|g_i\|_q
         \leq S_n\lim_i\int_M|dg_i|=S_n|Dg|(M).
\]
For the product rule and the coarea formula we refer to
Maggi~\cite{Maggi}. In local coordinates one uses the Riemannian
norm and volume density.

Let $F$ be a set of locally finite perimeter in $B_b(p)$, that
is, the distributional derivative of $\mathbf1_F$ is a vector-valued
measure of locally finite total variation. For $0<t<b$, let
$m_F(t)=|F\cap B_t(p)|$. We denote by $P(F;B)=|D\mathbf1_F|(B)$
the perimeter of $F$ in an open ball $B$. In particular, if
$F$ has a smooth boundary, then $P(F;B)$ is the area of
$\partial F\cap B$, and the part of $\partial F$ on $\partial B$
does not contribute to this perimeter.

For any $0<t<t+h<b$, let $\eta$ be the function which equals
one on $B_t$, decreases linearly to zero between the radii $t$
and $t+h$, and vanishes outside $B_{t+h}$. By the product
rule, we have
\begin{align*}
    |D(\eta\mathbf1_F)|(M)
    &\leq \int_{B_b}\eta\,d|D\mathbf1_F|
                +\int_{F\cap B_b}|d\eta|\,d\mu\\
    &\leq P(F;B_{t+h})+h^{-1}|F\cap(B_{t+h}\setminus B_t)|.
\end{align*}
Since $\eta\mathbf1_F=1$ on $F\cap B_t$, applying the first
Sobolev inequality to $\eta\mathbf1_F$ yields
\begin{align*}
    m_F(t)^{1/q}\leq S_n\left(P(F;B_{t+h})+
                       \frac{m_F(t+h)-m_F(t)}{h}\right).
\end{align*}
By the coarea formula $m_F$ is locally absolutely continuous on
$(0,b)$. Moreover, since the spheres $\partial B_t$ are mutually
disjoint and the perimeter measure is finite in each smaller ball,
there exist at most countably many $t$ for which
$|D\mathbf1_F|(\partial B_t)>0$. At all other radii, by continuity
of the measure from above, we have
$\lim_{h\downarrow0}P(F;B_{t+h})=P(F;B_t)$. Consequently, letting
$h\downarrow0$ in the above inequality at such a radius where
$m_F$ is differentiable, we obtain
\begin{align}\label{eq-bv}
    m_F(t)^{1/q}\leq S_n\big(P(F;B_t)+m_F'(t)\big)
    \quad\textnormal{for almost every }0<t<b.
\end{align}

\proofpart{Step~2.}\phantomsection\label{calc-21}%
After normalizing $R=1$, we will show that there exists a
subinterval $I_0$ of $(1/3,2/3)$ such that the volume of
$B_{3/4}(p)\cap\{f\in I_0\}$ satisfies \eqref{eq-thin} below.

By considering $X/R$, without loss of generality we may assume
that $R=1$. In fact, in the metric $\widetilde g=R^{-2}g$ the
ball $B_R(p)$ becomes the unit ball. Since the inverse metric is
multiplied by $R^2$ and the volume element by $R^{-n}$, we have
\begin{align*}
    \int_{B_1^{\widetilde g}(p)} |df|_{\widetilde g}^2\,d\mu_{\widetilde g}
      &=R^{2-n}\int_{B_R^g(p)}|df|_g^2\,d\mu_g=E,\\
     \int_{B_1^{\widetilde g}(p)} f^2\,d\mu_{\widetilde g}
      &=R^{-n}\int_{B_R^g(p)}f^2\,d\mu_g=V-1.
\end{align*}
Hence $E$ and $V$ remain unchanged, and each of the two sets in
\eqref{eq-phases} has volume at least $\gamma$ in the ball of
radius $\sigma$ in the new metric. Moreover, both terms of the
stability inequality are multiplied by $R^{2-n}$, so the rescaled
immersion is still stable. In the following we take $R=1$ and
denote $B_t=B_t(p)$.

Let $m=\lceil C_0 V\rceil$, where $C_0$ is a sufficiently large
constant depending only on $n$ to be determined later. We divide
$(1/3,2/3)$ into $m$ open intervals of equal length, omitting
their endpoints. Since $1\leq9f^2$ on $\{f>1/3\}$, the sum of
the volumes of the inverse images of these disjoint intervals is
at most $9(V-1)$, independently of the volume of $B_1$.
Consequently, there exists at least one such interval $I$ for
which
\[
 |B_1\cap\{f\in I\}|\leq9V/m .
\]
Denote by $I_0=[a,b]$ the closed middle third of $I$. For
either of the other two thirds $J$, by the coarea formula we have
\begin{align*}
    \int_J P(\{f>t\};B_1)\,dt
          =\int_{B_1\cap\{f\in J\}} |df|\,d\mu.
\end{align*}
Here we can first apply the formula on a smaller ball and then let
its radius increase to one. Since $|J|=1/(9m)$, there exists some
$t\in J$ such that $P(\{f>t\};B_1)$ is at most $9m$ times
the right hand side. Moreover, we may exclude the countably many
levels of positive volume in choosing $t$. Denote the two levels
so obtained by $t_-$ and $t_+$, where $t_-<a<b<t_+$, and let
$F=\{t_-<f<t_+\}$ in $B_1$. Since $\mathbf1_F$ equals the
difference of the two superlevel indicators almost everywhere, by
the triangle inequality for total variation and the Cauchy--Schwarz
inequality we obtain
\begin{align*}
    P:=P(F;B_1)
    \leq C m\int_{\{f\in I\}}|df|
    \leq C m\sqrt{VE}\leq C V^{3/2}\sqrt E.
\end{align*}
Here $\int_{\{f\in I\}}|df|\leq|\{f\in I\}|^{1/2}E^{1/2}
\leq3\sqrt{VE}$ and $C_0V\leq m\leq (C_0+1)V$.
It follows from $m\geq C_0V$ and $F\subset\{f\in I\}$ that
$|F|\leq9V/m\leq9/C_0$. We now use the estimate for $P$ to
obtain a bound tending to zero with $\epsilon$.

We claim that $|F\cap B_{3/4}|\leq(2S_nP)^q$. If the above assertion
were false, since $m_F$ is nondecreasing, we would have
$m_F(t)^{1/q}>2S_nP$ for all $3/4<t<1$. Hence, by \eqref{eq-bv}
and $P(F;B_t)\leq P$, for almost every $3/4<t<1$ we would have
\begin{align*}
    m_F'(t)\geq S_n^{-1}m_F(t)^{1/q}-P
             \geq (2S_n)^{-1}m_F(t)^{1/q}.
\end{align*}
Since $1/n-1=-1/q$, this implies
\begin{align*}
    \frac{d}{dt}m_F(t)^{1/n}
    =\frac{m_F'(t)}{n\,m_F(t)^{1/q}}\geq\frac1{2nS_n}
\end{align*}
for almost every $3/4<t<1$. Integrating this inequality from
$3/4$ to $t$ and then letting $t\uparrow1$ yields
\begin{align*}
    |F|^{1/n}\geq m_F(3/4)^{1/n}+\frac{1-3/4}{2nS_n}
    \geq (8nS_n)^{-1}.
\end{align*}
On the other hand, by taking $C_0>9(8nS_n)^n$, we have
$|F|\leq9/C_0<(8nS_n)^{-n}$, a contradiction. This proves our
claim. Since $\{f\in I_0\}\subset F$, we conclude that
\begin{align}\label{eq-thin}
    H:=|B_{3/4}\cap\{f\in I_0\}|
    \leq C(V^{3/2}\sqrt E)^q.
\end{align}
Now define $v=\min\{1,\max\{0,(f-a)/(b-a)\}\}$. Since
$1/4<a<b<3/4$, we have $v=0$ on $\{f\leq1/4\}$ and $v=1$
on $\{f\geq3/4\}$. Moreover, $dv=0$ almost everywhere outside
$\{f\in I_0\}$. Since $b-a=1/(9m)$, by the chain rule we have
\begin{align*}
    dv=9m\,\mathbf1_{\{a<f<b\}}df,
    \qquad \int_{B_1}|dv|^2\leq81m^2 E\leq CV^2E.
\end{align*}

\proofpart{Step~3.}\phantomsection\label{calc-22}%
We next construct a locally Lipschitz function $f'$ on $B_{1/2}$
satisfying $\int_{B_{1/2}}|df'|^2\leq CH^{1/n}V^2E$. Moreover,
for each $a<t<b$, the function $f'$ will agree almost everywhere
with $\mathbf1_{\{f>t\}}$ except on a set of small volume.

Let $\chi$ be a Lipschitz function equal to one on $B_{1/2}$
with support in $B_{3/4}$ and $|d\chi|\leq C$. Observe that
$d(\chi v)=\chi\,dv+v\,d\chi$, where the second term may be
nonzero even on the set where $v$ is identically one. For this
reason we consider the one-form $\alpha=\chi\,dv$, extended by
zero to $M$. Since this one-form need not be a gradient, we have
to estimate its component orthogonal to the space of gradients.

By \seeitem{Definition}{def-poisson}, $u\mapsto du$ is an isometry
of $\mathcal D(M)$ onto a closed subspace of $L^2(T^*M)$. The
orthogonal projection of $\alpha$ onto this subspace is $du$, where
$u=R_M h$ and
\begin{align*}
    h(\varphi)=\int_M\langle\alpha,d\varphi\rangle,\qquad
    |h(\varphi)|\leq\|\alpha\|_2\|\nabla\varphi\|_2.
\end{align*}
Indeed, the equation defining $R_M h$ gives
$\int_M\langle\alpha-du,d\varphi\rangle=0$ for every
$\varphi\in\mathcal D(M)$.

Let $\beta=\alpha-du$. Then
$\|\alpha\|_2^2=\|du\|_2^2+\|\beta\|_2^2$. Combining this
with the estimate
for $dv$ in \textbf{Step~2}, we obtain
\begin{align*}
    \|u\|_{2^*}\leq C\|du\|_2\leq C\|\alpha\|_2\leq C V\sqrt E,\qquad
    \delta\beta=0,\qquad d\beta=d\chi\wedge dv.
\end{align*}
Here the last equality follows from $d(du)=d(dv)=0$ in the
sense of distributions. Since $\chi$ vanishes in a neighborhood
of $\partial B_1$, the extension by zero contributes no boundary
term. In particular, we have
\begin{align*}
    \|d\beta\|_2
      \leq \|d\chi\|_\infty\|dv\|_{L^2(B_1)}
      \leq CV\sqrt E.
\end{align*}
Since $M$ is complete and stable, we may apply
\seeitem{Lemma}{lem-forms}. By \eqref{eq-hodge} we have $\|\beta\|_{2^*}\leq CV\sqrt E$.
On the other hand, since $\beta$ is orthogonal to $du$, we have
$\|\beta\|_2^2=\langle\beta,\alpha\rangle_{L^2}$. This equality
allows us to use the fact that $\alpha$ vanishes almost everywhere
outside $B_{3/4}\cap\{f\in I_0\}$, even though $\beta$ may be
nonzero there. Applying H\"older's inequality to $|\beta|$,
$|\alpha|$ and $\mathbf1_{B_{3/4}\cap\{f\in I_0\}}$ with
reciprocal exponents $(n-2)/(2n)$, $1/2$ and $1/n$,
respectively, we obtain
\begin{align}\label{eq-beta}
    \|\beta\|_2^2=\langle\beta,\alpha\rangle_{L^2}
    \leq H^{1/n}\|\beta\|_{2^*}\|\alpha\|_2
    \leq C H^{1/n} V^2 E.
\end{align}
Since $\chi=1$ on $B_{1/2}$, we have $d(v-u)=\beta$ and
hence $-\Delta(v-u)=\delta d(v-u)=0$ weakly in $B_{1/2}$.
By interior regularity $v-u$ has a smooth representative there.
Using this representative, we define the locally Lipschitz function
\[
 f'=\min\{1,\max\{0,2(v-u)-1/2\}\}.
\]
Here $f'$ denotes the new function. Since the truncation in the
above definition is $2$-Lipschitz and is constant on each of
$(-\infty,1/4]$ and $[3/4,\infty)$, by \eqref{eq-beta} we have
$\int_{B_{1/2}}|df'|^2\leq4\|\beta\|_2^2\leq CH^{1/n}V^2 E$.

We claim that for any $a<t<b$ we have
$f'=\mathbf1_{\{f>t\}}$ almost everywhere in $B_{1/2}$ outside
the set
\begin{align*}
    D=B_{1/2}\cap\big(\{f\in I_0\}\cup\{|u|>1/4\}\big).
\end{align*}
In fact, on $B_{1/2}\setminus D$ we have $|u|\leq1/4$ and
either $f<a$ or $f>b$. If $f<a$, then $v=0$, which implies
that $v-u=-u\leq1/4$ and $f'=0$ almost everywhere on this set.
If $f>b$, then $v=1$, which implies that $v-u=1-u\geq3/4$
and $f'=1$ almost everywhere on this set. This proves our claim.

Moreover, by Chebyshev's inequality and the estimate for
$\|u\|_{2^*}$, we obtain
\begin{align*}
    |D|\leq H+4^{2^*}\|u\|_{2^*}^{2^*}
    \leq H+C(V^2E)^{n/(n-2)}.
\end{align*}
Here we have used $2^*/2=n/(n-2)$. Since $V\geq1$,
$\kappa>3$ and $EV^\kappa<\epsilon$, we have
\begin{align*}
    V^{3/2}\sqrt E\leq\sqrt\epsilon\,V^{(3-\kappa)/2}\leq\sqrt\epsilon,
    \qquad V^2E\leq\epsilon V^{2-\kappa}\leq\epsilon.
\end{align*}
Combining these inequalities with \eqref{eq-thin}, we obtain
$|D|\leq C(\epsilon^{q/2}+\epsilon^{n/(n-2)})$, which tends to
zero as $\epsilon\downarrow0$ independently of $V$. Since
$0\leq f'\leq1$ and for almost every point outside $D$ we have
$f'>0$ only if $f>t>1/3$, we also have
\begin{align*}
    \int_{B_{1/2}}(f')^2\leq|\{f>1/3\}|+|D|\leq9V+|D|\leq CV.
\end{align*}

\proofpart{Step~4.}
Let $R'=1/4$ and $s=\sigma R'$. We are going to show that there
exists some $p'\in B_\sigma$ such that $f'$ satisfies
\eqref{eq-phases} on $B_{R'}(p')$. To this end we first find
two balls of radius $s$, one for each of the two sets, and then
apply the intermediate value theorem by varying the center of the
ball.

Choose $0<c_0<\omega_n$ sufficiently small such that
$2^n S_n c_0\leq c_0^{1/q}/2$. This is possible since
$c_0/c_0^{1/q}=c_0^{1/n}$. We further assume that $\gamma$ is
sufficiently small so that
\begin{align*}
    2\gamma(R')^n<c_0(s/10)^n,\qquad
    4\gamma(R')^n<\omega_n s^n.
\end{align*}
Since $b-a=1/(9m)$ and $|\{f\in I_0\}|\leq9V$, applying the
coarea formula on $(a,b)$ as in \textbf{Step~2}, we can choose some
$a<t<b$ such that the set $A_0=\{f>t\}$ satisfies
\begin{align*}
    P(A_0;B_{3/4})\leq (b-a)^{-1}\int_{\{f\in I_0\}}|df|
    \leq C V^{3/2}\sqrt E.
\end{align*}
Denote by $A_*$ either $A_0$ or $B_1\setminus A_0$.
Since the sum of their characteristic functions is identically
one in $B_{3/4}$, these two sets have the same perimeter there.
Moreover, since $1/4<a<t<b<3/4$, by \eqref{eq-phases} we have
$|A_*\cap B_\sigma|\geq\gamma$ in both cases.

We claim that for each of these two choices of $A_*$ there exists
some $x\in B_\sigma$ such that
\[
 |A_*\cap B_s(x)|\geq2\gamma(R')^n .
\]
If the above assertion were false for one of these sets, then
for all $x\in B_\sigma$ we would have
$|A_*\cap B_s(x)|<2\gamma(R')^n<c_0(s/10)^n$.
On the other hand, by the differentiation theorem, almost every
$x\in A_*\cap B_\sigma$ is a point of density one. At each such
point we have $\lim_{r\downarrow0}|A_*\cap B_r(x)|/|B_r(x)|=1$.
Since $\lim_{r\downarrow0}|B_r(x)|/r^n=\omega_n$, it follows that
$\lim_{r\downarrow0}|A_*\cap B_r(x)|/r^n=\omega_n>c_0$, whereas
the value of this ratio at $r=s$ is less than $c_0/10^n$.

By the coarea formula, $|A_*\cap B_r(x)|$ depends continuously on
$r$. Hence there exists a largest $0<r\leq s$ such that
$|A_*\cap B_r(x)|=c_0r^n$. Since
$c_0r^n\leq|A_*\cap B_s(x)|<c_0(s/10)^n$, we must have $r<s/10$.
Moreover, by the maximality of $r$, we have
\begin{align*}
    |A_*\cap B_\rho(x)|\leq c_0\rho^n\qquad(r\leq\rho\leq s).
\end{align*}
As in \textbf{Step~1}, applying the first Sobolev inequality to the product
of $\mathbf1_{A_*}$ and a cutoff function which decreases linearly
from one to zero between the radii $r$ and $2r$, we obtain
\begin{align*}
    c_0^{1/q}r^{n-1}
    &\leq S_n\big(P(A_*;B_{2r}(x))+r^{-1}|A_*\cap B_{2r}(x)|\big)\\
    &\leq S_n P(A_*;B_{2r}(x))+\tfrac12 c_0^{1/q}r^{n-1}.
\end{align*}
Here the left hand side is $(c_0r^n)^{1/q}$. Taking
$\rho=2r$ in the preceding volume estimate, we see that the
cutoff term is bounded by $2^n S_n c_0r^{n-1}$, which by our
choice of $c_0$ is at most $c_0^{1/q}r^{n-1}/2$. Hence
\begin{align*}
    r^{n-1}\leq 2S_n c_0^{-1/q}P(A_*;B_{2r}(x)).
\end{align*}
By the $5r$ covering lemma, we can choose a family of mutually
disjoint balls $B_{2r_i}(x_i)$ such that the balls
$B_{10r_i}(x_i)$ cover all the above points of density one.
In fact, we divide the balls of radius $2r$ into classes
according as $2^{-l-1}s<2r\leq2^{-l}s$, $l=0,1,\ldots$.
Starting with $l=0$, in each class we choose a maximal disjoint
subfamily among the balls disjoint from those chosen previously.
Then each ball which has not been chosen intersects a chosen ball
whose radius is at least half of its own radius. By the triangle
inequality the former is contained in the fivefold enlargement of
the latter. The chosen family is countable by separability.

Since $10r_i<s$ for every $i$, the volume estimate with
$\rho=10r_i$ applies to each of the enlarged balls, although
they may overlap. On the other hand, since the balls
$B_{2r_i}(x_i)$ are mutually disjoint and contained in
$B_{\sigma+s}\subset B_{3/4}$, by $r_i^n\leq sr_i^{n-1}$ and
the preceding perimeter estimate we obtain
\begin{align*}
    \sum_i r_i^n\leq Cs\sum_i P(A_*;B_{2r_i}(x_i))
                 \leq CsP(A_*;B_{3/4}).
\end{align*}
Combining the above estimates and using $EV^\kappa<\epsilon$
and $V\geq1$, we have
\begin{align*}
    \gamma
    &\leq \sum_i|A_*\cap B_{10r_i}(x_i)|
    \leq C\sum_i r_i^n\leq C s P(A_*;B_{3/4})\\
    &\leq C s V^{3/2}\sqrt E
    \leq C s\sqrt\epsilon.
\end{align*}
Since $\gamma>0$ is fixed, by taking $\epsilon$ sufficiently
small we obtain a contradiction. This proves our claim.

We now join the two centers so obtained to $p$ by minimizing
geodesics. The resulting path joining the two centers lies in
$B_\sigma$. As $x$ varies along this path, both
$|A_0\cap B_s(x)|$ and $|(B_1\setminus A_0)\cap B_s(x)|$
vary continuously. In fact, if $h=d_M(x,x')<s$, then the
symmetric difference of the two balls is contained in
$B_{s+h}(x)\setminus B_{s-h}(x)$. Since $\partial B_s(x)$
has zero volume, the volume of this annulus tends to zero as
$h\downarrow0$.

If at one of the two endpoints both volumes are at least
$2\gamma(R')^n$, we take this endpoint as $p'$. Otherwise
the difference of the two volumes has opposite signs at the
endpoints. By the intermediate value theorem there exists some
$p'$ on the path at which they are equal. Since their sum is
$|B_s(p')|\geq\omega_n s^n>4\gamma(R')^n$ by
\seeitem{Lemma}{lem-mono} and the choice of $\gamma$, in this
case each volume is greater than $2\gamma(R')^n$.

Since $\sigma+R'<1/2$, we have $B_{R'}(p')\subset B_{1/2}$.
By \textbf{Step~3} we can take $\epsilon$ sufficiently small such that
$|D|\leq\gamma(R')^n$. Removing $D$ from each of the two sets
in $B_s(p')$, the volume of each remaining set is at least
$2\gamma(R')^n-|D|\geq\gamma(R')^n$. Since $f'$ equals one
almost everywhere on the remainder of $A_0$ and zero almost
everywhere on the remainder of its complement, we conclude that
$f'$ satisfies \eqref{eq-phases} on $B_{R'}(p')$.

\proofpart{Step~5.}\phantomsection\label{calc-23}%
Denote by $E'$ and $V'$ the quantities corresponding to $f'$
on $B_{R'}(p')$. We will show that $E'(V')^\kappa\leq EV^\kappa/2$.
In fact, since $R'=1/4$ and $B_{R'}(p')\subset B_{1/2}$, by
the estimates in \textbf{Step~3} we have
\begin{align*}
    V'&=1+4^n\int_{B_{R'}(p')}(f')^2
           \leq 1+4^nCV\leq CV,\\
    E'&=4^{n-2}\int_{B_{R'}(p')}|df'|^2
           \leq 4^{n-1}\|\beta\|_2^2\leq C H^{1/n}V^2 E.
\end{align*}
Since $q/n=1/(n-1)$ and $EV^\kappa<\epsilon$, by \eqref{eq-thin}
we obtain
\begin{align*}
    H^{1/n}\leq C(V^{3/2}\sqrt E)^{1/(n-1)}
    \leq C\epsilon^{1/(2(n-1))}V^{(3-\kappa)/(2(n-1))}.
\end{align*}
Combining the above inequalities yields
\begin{align*}
    E'(V')^\kappa
    &\leq C^{\kappa+1}V^2(V^{3/2}\sqrt E)^{1/(n-1)}EV^\kappa\\
    &\leq C^{\kappa+1}\epsilon^{1/(2(n-1))}
          V^{\,2+(3-\kappa)/(2(n-1))}EV^\kappa
    \leq \tfrac12 EV^\kappa.
\end{align*}
To verify the last inequality, observe that since $\kappa=10(n+2)$
we have $2+(3-\kappa)/(2(n-1))=(4n-1-\kappa)/(2(n-1))<0$.
Hence the corresponding power of $V$ is bounded above by one,
since $V\geq1$. It suffices therefore to take $\epsilon$ so
small that $C^{\kappa+1}\epsilon^{1/(2(n-1))}\leq1/2$.
All the preceding conditions on $\epsilon$ depend only on $n$
and $\gamma$.

Since $f'$ satisfies \eqref{eq-phases} with the same $\gamma$
and $E'(V')^\kappa<\epsilon$, we can repeat the above argument.
Returning to the original metric, we obtain a sequence of balls
$B_i=B_{R_i}(p_i)$ and functions $f_i$ satisfying
\eqref{eq-phases} on $B_i$, where $R_i=4^{-i}R$,
$p_0=p$ and $f_0=f$. Denoting the corresponding quantities
by $E_i,V_i$, we have $E_iV_i^\kappa\leq2^{-i}EV^\kappa$
for all $i\geq0$. Moreover, since the center chosen in \textbf{Step~4}
belongs to $B_\sigma$ in the normalized metric, we have
$d_M(p_i,p_{i+1})\leq\sigma R_i$, which implies that
\begin{align*}
    d_M(p,p_i)\leq\sigma R\sum_{l=0}^{i-1}4^{-l}\leq 4\sigma R/3.
\end{align*}
By completeness all the points $p_i$ belong to a fixed compact
ball. Since the injectivity radius has a positive lower bound
on this compact set and $R_i\to0$, for all sufficiently large
$i$ we can take normal coordinates on $B_i$ in which the
metric is uniformly comparable to the Euclidean metric on the
coordinate ball of radius $R_i$. Denote by $\bar f_i$ the
average of $f_i$ over $B_i$ with respect to the Riemannian
volume and by $c_i$ its average with respect to the Euclidean
volume in these coordinates. By the Poincar\'e inequality we have
\begin{align*}
    \int_{B_i}|f_i-\bar f_i|^2\,d\mu
    &\leq \int_{B_i}|f_i-c_i|^2\,d\mu
    \leq C\int_{|x|<R_i}|f_i-c_i|^2\,dx\\
    &\leq CR_i^2\int_{|x|<R_i}|D f_i|^2\,dx
    \leq CR_i^2\int_{B_i}|df_i|^2\,d\mu.
\end{align*}
Here the first inequality follows from the fact that
$\int_{B_i}|f_i-c|^2\,d\mu$, as a function of $c$, attains
its minimum at $c=\bar f_i$. By making the change of variables
$x=R_i y$ in the Euclidean Poincar\'e inequality on the unit
ball we obtain the factor $R_i^2$. In particular, the constant
in the above inequality can be taken independently of $i$.

On the other hand, if $\bar f_i\geq1/2$, then we have
$|f_i-\bar f_i|\geq1/4$ on $\{f_i\leq1/4\}$. If
$\bar f_i<1/2$, the same inequality holds on $\{f_i\geq3/4\}$.
In either case, by \eqref{eq-phases} the volume of the corresponding
set in $B_{\sigma R_i}(p_i)$ is at least $\gamma R_i^n$. Hence
\begin{align*}
    \frac{\gamma R_i^n}{16}
    \leq\int_{B_i}|f_i-\bar f_i|^2
    \leq C R_i^2\int_{B_i}|df_i|^2=C R_i^n E_i.
\end{align*}
Dividing by $R_i^n$, we obtain $\gamma/16\leq CE_i$ for all
sufficiently large $i$, which contradicts the fact that
$E_i\leq E_iV_i^\kappa\leq2^{-i}EV^\kappa\to0$. This completes
the proof.
\end{proof}

\subsection{Convergence of the intrinsic volume ratio}

\begin{proposition}\label{prp-ratio}
Let $X_j$ be the rescaled immersions in
\seeitem{Definition}{def-angles}. Suppose that $X_j(p_j)\to p$
with $r(p)=1$ and that the pointed limit obtained in
\seeitem{Lemma}{lem-pointed} is flat. Then along this convergent
sequence, for any given $L>0$, we have
\begin{align}\label{e16}
    \frac{|B_L^{M_j}(p_j)|}{L^7}\longrightarrow\omega_7.
\end{align}
Here $M_j$ carries the metric induced by $X_j$.
\end{proposition}

\begin{proof}
We proceed by contradiction. Since by \seeitem{Lemma}{lem-mono}
we have $|B_L^{M_j}(p_j)|/L^7\geq\omega_7$ for all $L>0$ and
all $j$, if \eqref{e16} were false, there would exist some
$L>0$, $\epsilon_0>0$ and a subsequence, still denoted by
$X_j$, such that
\begin{align*}
    |B_L^{M_j}(p_j)|\geq\omega_7L^7+\epsilon_0.
\end{align*}
By \seeitem{Lemma}{lem-plane} and \seeitem{Lemma}{lem-no-cover}
we can identify the limit with $P^\circ=P\cap\mathcal U$, where
$P$ is an affine hyperplane passing through $p$ and containing
all the $W$ directions in its tangent space. Denote by $\Phi_j$
the embeddings of the exhausting domains of $P^\circ$ into $M_j$.
Then $\Phi_j(p)=p_j$ and $X_j\circ\Phi_j$ converges smoothly to
the inclusion on each compact subset of $P^\circ$.

For simplicity, let $B_s^j=B_s^{M_j}(p_j)$ and $R=32L$.
Then $B_L^j=B_{\sigma R}^j$, where $\sigma$ is the constant
in \seeitem{Proposition}{prp-packet}. We first construct functions
$f_j$ on $B_R^j$ which vanish off the sheet given by $\Phi_j$.
By the smooth convergence on compact subsets of $P^\circ$ we can
bound the integral of $f_j^2$ independently of the volume of
$B_R^j$. Since $P\cap\{W=0\}$ has codimension $k\geq2$ in $P$,
we can also make the Dirichlet integral arbitrarily small.

\phantomsection\label{calc-24}%
For any fixed $0<\delta<1/4$, since the domains of $\Phi_j$
exhaust $P^\circ$, for all sufficiently large $j$ the domain
of $\Phi_j$ contains a neighborhood of the compact set
\begin{align*}
    K_\delta=\{x\in P:|x-p|\leq R+2,\ r(x)\geq\delta^2/2\}.
\end{align*}
In the following $r$ denotes the radius on the limiting
hyperplane. To see how to choose the function $f_j$, we first
consider the case $k=2$. For a radial function $h$ the radial
integral in the Dirichlet integral is $\int |h'(r)|^2r\,dr$.
By making the change of variables $t=\log r$ and letting
$u(t)=h(e^t)$, we obtain $\int |h'(r)|^2r\,dr=\int |u'(t)|^2\,dt$.
If $u$ increases linearly from zero to one on
$[2\log\delta,\log\delta]$, its slope is $1/|\log\delta|$
and the integral on this interval equals $1/|\log\delta|$.
This suggests the following choice of $f_j$ for all $k$.
For $\Phi_j(x)\in B_R^j\cap\Phi_j(K_\delta)$ we define
\[
 f_j(\Phi_j(x))=
 \begin{cases}
 0,&r(x)\leq\delta^2,\\
 \log(r(x)/\delta^2)/|\log\delta|,&\delta^2<r(x)<\delta,\\
 1,&r(x)\geq\delta .
 \end{cases}
\]
\par\medskip
\noindent\begin{minipage}[c]{.53\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \fill[ink!9] (1.6,0) rectangle (4.45,1.65);
 \draw[->] (0,-.1) -- (0,2.05) node[left] {$f_j$};
 \draw[->] (-.08,0) -- (6.2,0) node[right] {$t$};
 \draw[black!50,dashed] (0,1.65) node[left,black] {$1$}
   -- (4.45,1.65) -- (4.45,0);
 \draw[ink,very thick] (.05,0) -- (1.6,0) -- (4.45,1.65) -- (5.98,1.65);
 \draw (1.6,.06) -- (1.6,-.06) node[below] {$2\log\delta$};
 \draw (4.45,.06) -- (4.45,-.06) node[below] {$\log\delta$};
 \draw[<->,ink] (1.6,-.85) -- (4.45,-.85)
   node[midway,below] {$\lvert\log\delta\rvert$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.44\linewidth}
\small\raggedright
\textit{The cutoff in logarithmic coordinates.}
Here $t=\log r$ increases to the right. The vertical axis is drawn
at an arbitrary point to the left of the transition.
Only the shaded interval contributes to the energy. As $\delta$
decreases, the interval grows in $t$ even though the annulus
shrinks in $r$.
\end{minipage}
\par\medskip
For all other points of $B_R^j$ we let $f_j=0$.
We claim that the function $f_j$ so defined on the parameter
manifold is locally Lipschitz. In fact, since $\Phi_j$ is an
embedding between manifolds of the same dimension, it is a local
diffeomorphism in a neighborhood of $K_\delta$. Hence it suffices
to consider the two portions of the boundary of $K_\delta$.
Near $r=\delta^2/2$ the function $f_j$ vanishes identically.
On the other hand, if $|x-p|=R+2$, then for all sufficiently
large $j$ we have
\begin{align*}
    d_{M_j}(\Phi_j(x),p_j)
    \geq |X_j(\Phi_j(x))-X_j(p_j)|\geq R+2-o_j(1)>R.
\end{align*}
Thus the image of this portion of the boundary does not intersect
$B_R^j$, which proves our claim.

Denote by $g_P$ the Euclidean metric on $P$ and by $g_j$ the
metric on $M_j$ induced by $X_j$. Since $\Phi_j^*g_j$ converges
uniformly to $g_P$ on $K_\delta$ for each fixed $\delta$, we
have, for all sufficiently large $j$,
\begin{align*}
    \tfrac12 g_P\leq\Phi_j^*g_j\leq 2g_P,\qquad
    J_j:=\frac{d\mu_{\Phi_j^*g_j}}{d\mu_{g_P}}=1+o_j(1).
\end{align*}
Here $J_j$ is the square root of the determinant of $\Phi_j^*g_j$
with respect to a $g_P$-orthonormal frame. In particular, for all
sufficiently large $j$, depending on $\delta$, we have
$1/2\leq J_j\leq2$ and $|dr|_{\Phi_j^*g_j}^2\leq2|dr|_{g_P}^2=2$
on $K_\delta$. Since $0\leq f_j\leq1$ and $f_j$ vanishes off
$\Phi_j(K_\delta)$, it follows that $\int_{B_R^j} f_j^2\leq
2|K_\delta|_{g_P}\leq2\omega_7(R+2)^7$.

To estimate the Dirichlet integral, write
$P\simeq\mathbb{R}^{7-k}\times\mathbb{R}^k$. The Euclidean volume
element in polar coordinates in the second factor is
$dY\,r^{k-1}dr\,d\theta$, where $Y\in\mathbb{R}^{7-k}$ and
$\theta\in\mathbb{S}^{k-1}$. Since the projection of $K_\delta$
onto the first factor lies in a ball of radius $R+2$, the
integrals in $Y$ and $\theta$ contribute at most
$\omega_{7-k}(R+2)^{7-k}|\mathbb{S}^{k-1}|$. Moreover, by the
definition of $f_j$, the square of its radial derivative equals
$r^{-2}|\log\delta|^{-2}$ for $\delta^2<r<\delta$ and vanishes
almost everywhere elsewhere. Combining these estimates, we obtain
\begin{align*}
    \int_{B_R^j} f_j^2&\leq C_R,\\
    \int_{B_R^j}|df_j|^2
    &\leq\frac{C_R}{|\log\delta|^2}\int_{\delta^2}^{\delta}r^{k-3}\,dr
    \leq\frac{C_R}{|\log\delta|}.
\end{align*}
In fact, integrating with respect to $r$ yields
\[
 \int_{\delta^2}^{\delta}r^{k-3}\,dr
 =\begin{cases}
   |\log\delta|, & k=2,\\[2pt]
   (\delta^{k-2}-\delta^{2(k-2)})/(k-2), & k>2 .
 \end{cases}
\]
Since $r^{k-3}\leq r^{-1}$ for $k\geq2$ and $0<r<1$, in both
cases the integral is bounded by $|\log\delta|$. Notice that the
constant $C_R$ in the above estimates is independent of $\delta$,
although the choice of a sufficiently large $j$ may depend on it.

We next show that $f_j$ satisfies \eqref{eq-phases} for some
$\gamma>0$ independent of $\delta$. Let $\rho=\min\{L/4,1/4\}$.
Since $r(p)=1$ and $r$ is $1$-Lipschitz, we have $r(x)\geq3/4$
for all $x\in B_\rho^P(p)$. Consequently $B_\rho^P(p)\subset
K_\delta$. For any such $x$, the line segment joining $p$ to
$x$ lies in $B_\rho^P(p)$. Since $\Phi_j^*g_j\leq2g_P$, the
length of its image under $\Phi_j$ is at most
$\sqrt2|x-p|\leq\sqrt2\rho<L$. Hence $\Phi_j(B_\rho^P(p))\subset
B_L^j$ and $f_j=1$ on this set. Integrating $J_j\geq1/2$ over
$B_\rho^P(p)$ yields
\[
 |B_L^j\cap\{f_j=1\}|\geq\omega_7\rho^7/2 .
\]
On the other hand, if $f_j>0$ at some point of $B_L^j$, then
by the definition of $f_j$ this point must be of the form
$\Phi_j(x)$ for some $x\in K_\delta$. Since $\Phi_j(p)=p_j$,
we have
\begin{align*}
    |x-p|\leq |X_j(\Phi_j(x))-X_j(p_j)|+o_j(1)\leq L+o_j(1).
\end{align*}
Here the error is bounded by $2\sup_{K_\delta}|X_j\circ\Phi_j-
\mathrm{id}|$, where $\mathrm{id}$ denotes the inclusion into
the ambient space. For each fixed $\delta$ this bound tends to
zero as $j\longrightarrow\infty$. Observe that we have only used the fact
that the length of any curve joining the two points is at least
the length of the chord. In particular, the curve need not lie in
the given sheet.

It follows that the inverse image of $B_L^j\cap\{f_j>0\}$ under
$\Phi_j$ is contained in the Euclidean ball of radius $L+o_j(1)$
centered at $p$ in $P$. Since $\Phi_j$ is one-to-one,
integrating $J_j=1+o_j(1)$ on this inverse image yields
\begin{align*}
    |B_L^j\cap\{f_j>0\}|\leq (1+o_j(1))\omega_7(L+o_j(1))^7.
\end{align*}
Combining this with our assumption on $|B_L^j|$, we obtain
\begin{align*}
    |B_L^j\cap\{f_j=0\}|
    &=|B_L^j|-|B_L^j\cap\{f_j>0\}|\\
    &\geq(\omega_7L^7+\epsilon_0)-(\omega_7L^7+o_j(1))
    \geq\epsilon_0/2
\end{align*}
for all sufficiently large $j$. In deriving this inequality we
have made no assumption on the number of the other sheets or on
the volume of any one of them.

Now choose $\gamma>0$ sufficiently small so that
\seeitem{Proposition}{prp-packet} applies and
$2\gamma R^7<\min\{\epsilon_0,\omega_7\rho^7\}$.
Since $\sigma R=L$, the two estimates just proved imply
\eqref{eq-phases} with this choice of $\gamma$, independently
of $\delta$. Since the immersions $X_j$ are complete and stable,
applying \eqref{eq-sep} with $n=7$, $2-n=-5$ and
$\kappa=10(7+2)=90$, we obtain
\begin{align*}
    0<\epsilon(7,\gamma)
    \leq \left(R^{-5}\int_{B_R^j}|df_j|^2\right)
          \left(1+R^{-7}\int_{B_R^j}f_j^2\right)^{90}
    \leq \frac{C_L}{|\log\delta|}.
\end{align*}
Since $C_L$ and $\epsilon(7,\gamma)>0$ are independent of
$\delta$, we can first take $0<\delta<1/4$ sufficiently small
so that $C_L/|\log\delta|<\epsilon(7,\gamma)$, and then take
$j$ sufficiently large for all the preceding estimates to hold.
This contradicts the above inequality and proves \eqref{e16}.
\end{proof}

\Needspace{7\baselineskip}

\section{Proof of \texorpdfstring{\textbf{Theorem~\ref*{thm-screw-flat}}}{Theorem A}}\label{sec-rigidity}

In this section, we give the proof of \seeitem{Theorem}{thm-screw-flat}.
In order to apply the results in the preceding sections, we first recall
the following elementary fact.

\begin{lemma}\label{lem-proper}
A connected smooth properly embedded hypersurface without boundary
in Euclidean space is complete and two-sided.
\end{lemma}

\begin{proof}
Let $\{p_i\}$ be a Cauchy sequence in $M$ with respect to the
induced metric. Since $|p_i-p_j|\leq d_M(p_i,p_j)$, there exists
some $R>0$ such that $p_i\in\overline B_R(0)$ for all $i$.
By the properness of the embedding, $M\cap\overline B_R(0)$ is
compact in $M$. Hence a subsequence of $\{p_i\}$ converges in $M$.
Since the Riemannian distance induces the manifold topology, the whole
sequence converges. This proves the completeness of $M$.

For two-sidedness we use Chodosh, Ketover and Maximo
\cite[Lemma~C.1]{CKM}. To apply their statement in the unit ball,
consider the diffeomorphism
\begin{align*}
    \Psi:\mathbb R^{n+1}\longrightarrow B_1(0),\qquad
    \Psi(x)=\frac{x}{\sqrt{1+|x|^2}},\qquad
    \Psi^{-1}(y)=\frac{y}{\sqrt{1-|y|^2}},
\end{align*}
where $n=\dim M$. For every compact $K\subset B_1(0)$, the set
$M\cap\Psi^{-1}(K)$ is compact. Hence $\Psi(M)$ is properly
embedded in the open ball and admits a global unit normal $N$.
For $v\in T_xM$ we have
\[
    \langle D\Psi(x)^T N(\Psi(x)),v\rangle
       =\langle N(\Psi(x)),D\Psi(x)v\rangle=0.
\]
Since $D\Psi(x)$ is invertible, the vector on the left is nonzero.
Normalizing it gives a global unit normal to $M$.
\end{proof}

We are now in a position to prove \seeitem{Theorem}{thm-screw-flat}.

\begin{proof}[Proof of \seeitem{Theorem}{thm-screw-flat}]
Let $F:M\hookrightarrow\mathbb{R}^8$ be the inclusion. By
\seeitem{Lemma}{lem-proper}, $M$ is complete and two-sided, and
hence the stability assumption gives \eqref{eq-stability}. Moreover,
since $\mathscr S_\tau(x)\in M$ for all $\tau\in\mathbb{R}$ and
$x=(y,z,W)\in M$, differentiating with respect to $\tau$ at
$\tau=0$, we obtain
\begin{align*}
    \left.\frac{d}{d\tau}\right|_{\tau=0}\mathscr S_\tau(x)
      =(0,1,\Omega W)=K(x)\in T_xM.
\end{align*}
Consequently, $F$ is a stable screw immersion in the sense of
\seeitem{Definition}{def-screw}.

Fix any $q\in M$. In view of \seeitem{Lemma}{lem-mono}, it suffices
to show that
\begin{align*}
    |B_s^M(q)|=\omega_7s^7\qquad\textnormal{for all }s>0.
\end{align*}
In order to prove this equality, we first consider intrinsic balls
centered at points whose distances to the rotation axis tend to infinity.
Let $\{R_j\}$ be any sequence satisfying $R_j>1+r(q)$ and
$R_j\longrightarrow\infty$. By \seeitem{Lemma}{lem-escape}, for each $j$
there exists some $p_j\in M$ such that
\begin{align*}
    r(p_j)=R_j,\qquad d_M(q,p_j)\leq C_\Omega(1+R_j)\leq C_1R_j.
\end{align*}
Write $F(p_j)=(y_j,z_j,W_j)$ and set
\begin{align*}
    b_j=(y_j,z_j,0),\qquad X_j=\frac{F-b_j}{R_j},\qquad
    X_j(p_j)=(0,0,W_j/R_j).
\end{align*}
Notice that the $W$ component of $b_j$ is zero, so the rotation
axis is unchanged under this translation. Since $|W_j/R_j|=1$,
passing to a subsequence if necessary, we may assume that
$X_j(p_j)\to p$ with $r(p)=1$. It follows from
\seeitem{Lemma}{lem-pointed} that there exists a connected limiting
immersion $X:\Sigma\to\mathcal U$. We denote by $\Phi_j$ the
embeddings of the exhausting domains of $\Sigma$ into $M$ such
that $X_j\circ\Phi_j\to X$ smoothly on compact subsets of $\Sigma$.

\proofpart{Claim~I.}
For any $t_1,t_2\in\mathbb{R}$, no two local disks of $X+t_1Z$
and $X+t_2Z$ intersect transversely.

We proceed by contradiction. Translating both disks by $-t_1Z$
and setting $t=t_2-t_1$, we may assume that there exist two local
parametrizations $D_1,D_2$ of $X$ satisfying
\begin{align*}
    D_1(0)=D_2(0)+tZ,\qquad
    \operatorname{im}dD_1(0)+\operatorname{im}dD_2(0)=\mathbb{R}^8.
\end{align*}
Here we allow $t=0$. By restricting the domains of $D_1,D_2$
to sufficiently small balls about the origin in $\mathbb{R}^7$,
we may assume that their closures are contained in the corresponding
coordinate neighborhoods. Using the same coordinates for
$X_j\circ\Phi_j$, we obtain two parametrizations $D_{1,j},D_{2,j}$
converging smoothly to $D_1,D_2$, respectively.

By \seeitem{Lemma}{lem-flow}, we can choose a sequence
$\{\tau_j\}\subset\mathbb{R}$ such that
\begin{align*}
    \frac{\tau_j}{R_j}\longrightarrow t,\qquad
    e^{\tau_j\Omega}\longrightarrow I.
\end{align*}
In the rescaled coordinates the screw motion $\mathscr S_{\tau_j}$
is given by
\begin{align*}
    T_j(y,z,W)=(y,z+\tau_j/R_j,e^{\tau_j\Omega}W).
\end{align*}
Since $T_j((x-b_j)/R_j)=(\mathscr S_{\tau_j}x-b_j)/R_j$, we have
$T_j(X_j(M))=X_j(M)$. Moreover, for any $x=(y,z,W)$ with
$|W|\leq C$, we have
\begin{align*}
    |T_j(x)-(x+tZ)|&\leq|\tau_j/R_j-t|+C\|e^{\tau_j\Omega}-I\|,\\
    \|DT_j-I\|&=\|e^{\tau_j\Omega}-I\|.
\end{align*}
Hence $T_j$ converges to the translation $x\mapsto x+tZ$ in
$C^1$ on compact sets. We emphasize that only the convergence on the
two disks is needed here. In particular, we have made no assumption
concerning the invariance of $X(\Sigma)$ under axial translations.

In order to see that the intersection persists, put
\begin{align*}
    H_j(a,b)=D_{1,j}(a)-T_jD_{2,j}(b),\qquad
    H(a,b)=D_1(a)-D_2(b)-tZ.
\end{align*}
Since $H(0,0)=0$ and $dH(0,0)$ is onto, we can fix six
coordinates at zero so that in the remaining eight variables the
derivative $B$ of the restriction $h$ of $H$ is invertible at zero.
Let $h_j$ be the same restriction of $H_j$. By $C^1$ convergence,
for some $\rho>0$ and all sufficiently large $j$,
\begin{align*}
    \sup_{|u|\leq\rho}\|I-B^{-1}Dh_j(u)\|\leq\tfrac12,\qquad
    |B^{-1}h_j(0)|\leq\rho/2.
\end{align*}
Thus $u\mapsto u-B^{-1}h_j(u)$ is a contraction of
$\overline B_\rho(0)$ into itself, since its norm is at most
$|u|/2+\rho/2$ there. At its fixed point we have $h_j=0$ and
$Dh_j$ invertible by the first inequality. Hence $D_{1,j}$ and
$T_jD_{2,j}$ intersect transversely. On the other hand, both disks
are contained in the same smooth embedded hypersurface $X_j(M)$.
Their tangent spaces at the point of intersection must therefore
coincide with the tangent space of $X_j(M)$, a contradiction.
This proves \textbf{Claim~I}.

\proofpart{Claim~II.}\phantomsection\label{calc-25}%
For every $s>0$, we have $|B_s^M(q)|=\omega_7s^7$.

The family in \seeitem{Lemma}{lem-limit} consists of the disks of
$X+tZ$ for all $t\in\mathbb R$. By \textbf{Claim~I} its members
have no transverse intersection, including when the two translation
parameters agree. Thus \seeitem{Proposition}{prp-flat-limit} shows
that $X$ is flat. Hence we can apply
\seeitem{Proposition}{prp-ratio} to the entire intrinsic ball
centered at $p_j$. Denoting by $g_j=R_j^{-2}g_M$ the metric
induced by $X_j$, we have $d_{g_j}=R_j^{-1}d_M$ and
$d\mu_{g_j}=R_j^{-7}d\mu_M$. It follows that
\begin{align*}
    B_L^{g_j}(p_j)=B_{LR_j}^{M}(p_j),\qquad
    \frac{\operatorname{vol}_{g_j}(B_L^{g_j}(p_j))}{L^7}
    =\frac{R_j^{-7}|B_{LR_j}^M(p_j)|}{L^7}.
\end{align*}
Combining the above equalities with \eqref{e16}, we obtain
\begin{align}\label{e19}
    \lim_{j\longrightarrow\infty}
    \frac{|B_{L R_j}^M(p_j)|}{(L R_j)^7}=\omega_7
    \quad\textnormal{for each fixed }L>0.
\end{align}
Notice that the preceding limit holds along the same subsequence
for every fixed $L>0$. Now fix $s>0$ and $L>C_1$. Since
$d_M(q,p_j)\leq C_1 R_j$, for all sufficiently large $j$ we have
$s<(L-C_1)R_j$ and
\begin{align*}
    B_{(L-C_1)R_j}^M(q)\subset B_{LR_j}^M(p_j).
\end{align*}
Indeed, for $x$ in the ball on the left the triangle inequality gives
\begin{align*}
    d_M(x,p_j)\leq d_M(x,q)+d_M(q,p_j)
    < (L-C_1)R_j+C_1R_j=LR_j.
\end{align*}
By \seeitem{Lemma}{lem-mono},
\begin{align*}
    \omega_7\leq\frac{|B_s^M(q)|}{s^7}
    \leq\frac{|B_{(L-C_1)R_j}^M(q)|}{((L-C_1)R_j)^7}
    \leq\left(\frac{L}{L-C_1}\right)^7
                  \frac{|B_{LR_j}^M(p_j)|}{(LR_j)^7}.
\end{align*}
Letting $j\longrightarrow\infty$ and applying \eqref{e19}, we have
\begin{align*}
    1\leq\frac{|B_s^M(q)|}{\omega_7s^7}\leq(1-C_1/L)^{-7}
    \qquad\textnormal{for all }L>C_1.
\end{align*}
Since the middle term is independent of $L$, letting
$L\longrightarrow\infty$ yields the desired equality. This proves
\textbf{Claim~II}.

By \textbf{Claim~II} and \seeitem{Lemma}{lem-mono}, $M$ is an affine
hyperplane. It remains to determine its normal direction. Let
$\nu_0=(v,b,\eta)$ be a constant unit normal to $M$.
Since $\mathscr S_\tau(M)=M$, the linear part of $\mathscr S_\tau$
maps $\nu_0$ to either $\nu_0$ or $-\nu_0$. By continuity in
$\tau$ and the fact that $\mathscr S_0$ is the identity, we have
\begin{align*}
    (v,b,e^{\tau\Omega}\eta)=\nu_0
    \qquad\textnormal{for all }\tau\in\mathbb{R}.
\end{align*}
Differentiating at $\tau=0$, we obtain $\Omega\eta=0$.
Since $\Omega$ is invertible, $\eta=0$. Hence for any $x\in M$,
\begin{align*}
    0=\langle\nu_0,\mathscr S_\tau(x)-x\rangle=b\tau.
\end{align*}
Consequently, $b=0$ and $|v|=1$. Thus for some
$v\in\mathbb{S}^{6-k}$ and $c\in\mathbb{R}$, we have
\[
 M=\{(y,z,W):v\cdot y=c\}.
\]
When $k=6$, the two unit normals in the $y$ direction correspond
to the two elements of $\mathbb{S}^0$. Conversely, since
$\mathscr S_\tau$ leaves $y$ unchanged, every hyperplane of the
above form is invariant under $\mathscr S_\tau$ for all real $\tau$.
This completes the proof of \seeitem{Theorem}{thm-screw-flat}.
\end{proof}

\Needspace{8\baselineskip}

\section{Sharpness in higher dimensions}\label{sec-sharp}

After splitting off the translation direction, we have $n$ coordinates
at our disposal. For $n\geq8$ we can choose eight of them in such a
way that the rotations preserve two orthogonal four-dimensional spaces.

\begin{proof}[Proof of \seeitem{Proposition}{prp-sharp}]
\phantomsection\label{calc-26}%
On $Z^\perp$ the rotation group is the identity on $\mathbb R^{n-k}$
and acts by rotations on $k/2$ mutually orthogonal two-planes
in $\mathbb R^k$, by the normal form of a skew-symmetric matrix.
Pairing the fixed coordinate directions, we obtain altogether
\[
    \frac{k}{2}+\left\lfloor\frac{n-k}{2}\right\rfloor
    =\left\lfloor\frac n2\right\rfloor\geq4
\]
mutually orthogonal invariant two-planes. Let $U$ be the sum of the
first two and $V$ the sum of the next two. Thus
\begin{align*}
    \mathbb R^{n+1}=U\oplus V\oplus E,\qquad
    \dim U=\dim V=4,\quad \dim E=n-7,\quad Z\in E.
\end{align*}
The orthogonal complement $E$ is invariant as well. In particular,
the construction applies when $k=n$ and there are no fixed directions
in $Z^\perp$.

Consider the Simons cone
\[
    C=\{(u,v)\in U\oplus V:|u|=|v|\}.
\]
It is area minimizing by Bombieri, De Giorgi and Giusti~\cite{BDG}
and is smooth away from the origin, since the gradient of
$|u|^2-|v|^2$ is $(2u,-2v)$. By the foliation theorem of Hardt
and Simon~\cite{HS}, we may take a smooth, properly embedded
area minimizing boundary $\Sigma^7$ on the side $|u|>|v|$,
at distance one from the origin. Its dilations foliate this side
and the radial vector is transverse to $\Sigma$. The leaf is
$O(U)\times O(V)$ invariant by uniqueness with this normalization.
For these conclusions in the case of the Lawson cones see also
Agudelo and Rizzi~\cite[Theorems~1.1 and~1.2]{AR} with $m=n=4$.

Indeed, each ray on this side meets $\Sigma$ exactly once, since
each point belongs to exactly one dilate. Thus radial projection
is a bijective local diffeomorphism onto
\[
   \{(u,v)\in\mathbb S^7:|u|>|v|\}
    =\{(\sqrt{1-|v|^2}\,\theta,v):
           \theta\in\mathbb S^3,\ |v|<1/\sqrt2\}.
\]
In particular $\Sigma$ is connected. It is two-sided as a smooth
boundary, and it is stable by area minimality. It cannot be flat.
Otherwise, by connectedness and properness it would be an affine
hyperplane, since its image would be open and closed in that plane.
The invariance under $(u,v)\mapsto(-u,-v)$ would force the plane
to contain the origin, contrary to the normalization.

\phantomsection\label{calc-28}%
Set $M=\Sigma\times E$. In the above splitting every screw motion
in \seeitem{Definition}{def-screw} has the form
\[
    (u,v,w)\longmapsto
      (P_\tau u,Q_\tau v,T_\tau w+\tau Z),
      \qquad (P_\tau,Q_\tau,T_\tau)\in O(U)\times O(V)\times O(E).
\]
Hence $\mathscr S_\tau M=M$. The product is connected, smooth,
properly embedded and without boundary. For the unit normal
$(\nu_\Sigma,0)$ we have
\begin{align*}
    A_M=A_\Sigma\oplus0,\qquad
    \operatorname{tr}A_M=0,\qquad |A_M|^2=|A_\Sigma|^2.
\end{align*}
Thus $M$ is minimal and nonflat. For any $\varphi\in C_c^\infty(M)$,
Fubini's theorem and the stability of $\Sigma$ give
\begin{align*}
    Q_M(\varphi)
    =\int_E Q_\Sigma(\varphi(\cdot,w))\,dw
       +\int_M|\nabla_E\varphi|^2\,d\mu\geq0.
\end{align*}

Finally, write $\Sigma=\partial F$ for the minimizing set in
$U\oplus V$. Fix $a\in\Sigma$ and write $B_s=B_s^{\mathbb R^8}(a)$.
For almost every $s>0$ the sphere is transverse to $\Sigma$.
Comparing $F$ with $F\setminus\overline B_s$ in $B_{2s}$ and
canceling their common perimeter outside $\overline B_s$, we obtain
\begin{align*}
    \mathcal H^7(\Sigma\cap B_s)
      \leq\mathcal H^7(F\cap\partial B_s)\leq 8\omega_8s^7.
\end{align*}
The intersection of the two boundaries has dimension six and
contributes no perimeter. Taking such radii decreasing to $R$ gives
the same bound on $B_R$. For $p=(a,w_0)\in M$ an ambient ball is
contained in the product of the two ambient balls of radius $R$.
By \seeitem{Lemma}{lem-mono} and completeness, we conclude that
\begin{align*}
    \omega_n R^n
    \leq |B_R^M(p)|
    \leq\mathcal H^n(M\cap B_R^{\mathbb R^{n+1}}(p))
    \leq 8\omega_8R^7\,\omega_{n-7}R^{n-7}.
\end{align*}
Here completeness follows from properness by \seeitem{Lemma}{lem-proper}.
This proves the proposition.
\end{proof}

\clearpage
\section*{Notation and index of computations}\label{calc-index}
\begingroup
\setlength{\parskip}{0pt}
\renewcommand{\baselinestretch}{1.00}\selectfont
\newcommand{\calcentry}[2]{%
  \par\noindent\hyperref[#1]{#2}\nobreak\dotfill
  \nobreak\hbox to 1.6em{\hfil\pageref{#1}}\par}
\newcommand{\calcgroup}[1]{%
  \par\smallskip\noindent\textsc{#1}\par\nobreak}
\begingroup
\small
\renewcommand{\arraystretch}{1.06}
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}l@{}}
$X\colon M^n\to\mathbb{R}^{n+1}$ & Immersion of the parameter manifold $M$\\
$g,\ d\mu,\ d_M$ & Induced metric, volume measure and intrinsic distance\\
$\nu,\ A,\ S=|A|^2$ & Local unit normal, second fundamental form and its squared norm\\
$W,\ r=|W|$ & Rotating coordinates and distance to the axis\\
$Z,\ K=Z+\Omega W$ & Axial unit vector and infinitesimal screw motion\\
$G=R_Lh$ & Energy solution of $-\Delta_L G=h$ on $L$
\end{tabular*}
\endgroup

\small
\calcgroup{Preliminaries}
\calcentry{calc-1}{Screw symmetry and transverse double points}
\calcentry{calc-2}{The second variation and the ambient Ricci tensor}
\calcentry{calc-3}{Ricci curvature and the translation Jacobi fields}
\calcentry{calc-4}{Simons, Bochner and Weitzenb\"ock identities}
\calcentry{def-poisson}{Sobolev exponents and the energy solution of $-\Delta G=h$}
\calcgroup{Weighted estimates and the missing axis}
\calcentry{calc-5}{Integration by parts with the weight $\chi^2G^p$}
\calcentry{calc-6}{Derivation of the factor $9/7$ in the gradient inequality}
\calcentry{calc-7}{The curvature estimate and the constant $27/28$}
\calcentry{calc-8}{The two cutoff parameters and the order of their limits}
\calcentry{calc-9}{Controlling the Hessian by $\|u-\Delta u\|_2$}
\calcentry{calc-10}{Transferring the weighted estimate to a six-dimensional factor}
\calcgroup{Rigidity in dimension six}
\calcentry{calc-11}{Completing the tensor squares and removing their traces}
\calcentry{calc-12}{Mixed coefficients and the four determinant calculations}
\calcentry{calc-13}{Canceling the differentiated source in the divergence}
\calcentry{calc-14}{Estimating the error from the corrected Hessian}
\calcentry{calc-15}{Iterating past the optimal stability constant $\lambda_*$}
\calcgroup{Geometry of the limit}
\calcentry{lem-scale}{A constant tangent vector obtained by rescaling}
\calcentry{lem-escape}{Reaching $r=R$ by a controlled path}
\calcentry{lem-flow}{Approximating axial translations without a common period}
\calcentry{calc-16}{Convergence of the parameter manifolds in the metric $r^{-2}g$}
\calcentry{calc-17}{Calibrating a subgraph across the missing axis}
\calcentry{calc-18}{Vanishing of the angular period and the behavior at a wall}
\calcentry{calc-19}{Fractional angular modes on a finite cover}
\calcentry{calc-20}{Plancherel's theorem on the infinite cover}
\calcgroup{Recovering volume and constructing examples}
\calcentry{lem-mono}{Intrinsic volume monotonicity and its equality case}
\calcentry{calc-21}{Choosing levels by coarea and estimating the transition set}
\calcentry{calc-22}{Projecting a one-form to lower the energy}
\calcentry{calc-23}{The exponents in the iteration and the final Poincar\'e inequality}
\calcentry{calc-24}{Recovery of the volume of an intrinsic ball from a single sheet}
\calcentry{calc-25}{Comparing intrinsic balls with moving centers}
\calcentry{calc-26}{Choosing two invariant four-dimensional subspaces}
\calcentry{calc-28}{Minimality, stability and growth of the product examples}
\endgroup


\clearpage


\begin{thebibliography}{CLMS}
\raggedright
\bibitem[AR]{AR}
O.~Agudelo and M.~Rizzi,
\emph{The Jacobi operator of some special minimal hypersurfaces},
\href{https://doi.org/10.1007/s10231-024-01536-x}{Ann. Mat. Pura Appl. (4) \textbf{204} (2025), 1493--1524}.
See \href{https://arxiv.org/pdf/2408.08728\#page=5}{Theorems~1.1 and~1.2 in the preprint}.

\bibitem[BDG]{BDG}
E.~Bombieri, E.~De Giorgi and E.~Giusti,
\emph{Minimal cones and the Bernstein problem},
\href{https://doi.org/10.1007/BF01404309}{Invent. Math. \textbf{7} (1969), 243--268}.

\bibitem[C]{Chodosh}
O.~Chodosh,
\href{https://web.stanford.edu/~ochodosh/Math286-min-surf.pdf\#page=64}{\emph{Introduction to minimal surfaces}},
Math~286 lecture notes, Stanford University, Winter 2025, Theorem~23.4 and Open Question~5.

\bibitem[CKM]{CKM}
O.~Chodosh, D.~Ketover and D.~Maximo,
\emph{Minimal hypersurfaces with bounded index},
\href{https://doi.org/10.1007/s00222-017-0717-5}{Invent. Math. \textbf{209} (2017), 617--664}.
See \href{https://arxiv.org/pdf/1509.06724\#page=32}{Lemma~C.1}.

\bibitem[CL]{CL}
O.~Chodosh and C.~Li,
\emph{Stable minimal hypersurfaces in \(\mathbb R^4\)},
\href{https://arxiv.org/abs/2108.11462}{Acta Math. \textbf{233} (2024), no.~1, 1--31}.

\bibitem[CLMS]{CLMS}
O.~Chodosh, C.~Li, P.~Minter and D.~Stryker,
\emph{Stable minimal hypersurfaces in \(\mathbb R^5\)},
\href{https://doi.org/10.4007/annals.2026.204.1.5}{Ann. of Math. (2) \textbf{204} (2026), no.~1, 423--453}.

\bibitem[dCP]{dCP}
M.~do Carmo and C.~K.~Peng,
\emph{Stable complete minimal surfaces in \(\mathbb R^3\) are planes},
\href{https://doi.org/10.1090/S0273-0979-1979-14689-5}{Bull. Amer. Math. Soc. (N.S.) \textbf{1} (1979), 903--906}.

\bibitem[FCS]{FCS}
D.~Fischer-Colbrie and R.~Schoen,
\emph{The structure of complete stable minimal surfaces in \(3\)-manifolds
of non-negative scalar curvature},
\href{https://doi.org/10.1002/cpa.3160330206}{Comm. Pure Appl. Math. \textbf{33} (1980), 199--211}.

\bibitem[FS]{FS}
E.~Florit-Simon,
\emph{Equivalence of intrinsic and extrinsic area bounds for minimal surfaces},
\href{https://arxiv.org/pdf/2605.06468\#page=2}{arXiv:2605.06468} (2026), Lemma~2.1.
\bibitem[G]{Gap}
\emph{A logarithmic growth gap for properly embedded stable minimal hypersurfaces in dimension seven},
research draft, December 2026, proposition on the energy of a localized separator on an intrinsic ball.

\bibitem[GP]{GP}
B.~G\"uneysu and D.~Pallara,
\emph{Functions with bounded variation on a class of Riemannian manifolds
with Ricci curvature unbounded from below},
\href{https://arxiv.org/pdf/1211.6863\#page=13}{arXiv:1211.6863}, Theorem~2.12.

\bibitem[HS]{HS}
R.~Hardt and L.~Simon,
\emph{Area minimizing hypersurfaces with isolated singularities},
\href{https://doi.org/10.1515/crll.1985.362.102}{J. Reine Angew. Math. \textbf{362} (1985), 102--129}.

\bibitem[HLW]{HLW}
H.~Hong, H.~Li and G.~Wang,
\emph{The stable Bernstein theorem in \(\mathbb R^7\)},
\href{https://arxiv.org/pdf/2609.15720v4}{arXiv:2609.15720v4} (2026),
Theorem~1.1, Corollary~1.2, Proposition~2.2 and Sections~5--7.

\bibitem[M]{Maggi}
F.~Maggi, \emph{Sets of Finite Perimeter and Geometric Variational Problems},
\href{https://doi.org/10.1017/CBO9781139108133}{Cambridge University Press}, 2012.

\bibitem[Ma]{Maz}
L.~Mazet,
\emph{Stable minimal hypersurfaces in \(\mathbb R^6\)},
\href{https://arxiv.org/abs/2405.14676}{arXiv:2405.14676} (2024).

\bibitem[MS]{MS}
J.~H.~Michael and L.~M.~Simon,
\emph{Sobolev and mean-value inequalities on generalized submanifolds of \(\mathbb R^n\)},
\href{https://doi.org/10.1002/cpa.3160260305}{Comm. Pure Appl. Math. \textbf{26} (1973), 361--379}.

\bibitem[Pe]{Petersen}
P.~Petersen,
\href{https://www.math.ucla.edu/~petersen/BLWformulas.pdf\#page=3}{\emph{Demystifying the Weitzenb\"ock curvature operator}},
Theorem~1.1.

\bibitem[P]{Pog}
A.~V.~Pogorelov,
\emph{On the stability of minimal surfaces},
\href{https://www.mathnet.ru/eng/dan44703}{Dokl. Akad. Nauk SSSR \textbf{260} (1981), no.~2, 293--295} (Russian).

\bibitem[Sc]{Sch}
O.~C.~Schn\"urer,
\href{https://www.math.uni-konstanz.de/~schnuere/hd/002.Schnuerer.Regularity-of-directed-minimal-cones.pdf\#page=16}{\emph{Regularity of directed minimal cones}},
Corollary 4.6, p.~16 of the author's manuscript.

\bibitem[SS]{SS}
R.~Schoen and L.~Simon, \emph{Regularity of stable minimal hypersurfaces},
\href{https://doi.org/10.1002/cpa.3160340603}{Comm. Pure Appl. Math. \textbf{34} (1981), 741--797}.

\bibitem[SSY]{SSY}
R.~Schoen, L.~Simon and S.-T.~Yau,
\emph{Curvature estimates for minimal hypersurfaces},
\href{https://doi.org/10.1007/BF02392104}{Acta Math. \textbf{134} (1975), 275--288}.

\bibitem[Si]{Sim}
J.~Simons, \emph{Minimal varieties in Riemannian manifolds},
\href{https://annals.math.princeton.edu/1968/88-1/p04}{Ann. of Math. (2) \textbf{88} (1968), 62--105}.

\bibitem[T]{TTWW}
C.-J.~Tsai, M.-P.~Tsui, J.~Wan and M.-T.~Wang,
\emph{Stability and area-minimizing property of higher-dimensional helicoids},
\href{https://arxiv.org/abs/2609.11481}{arXiv:2609.11481} (2026).

\bibitem[Z]{Zhao}
M.~Zhao, \emph{Proper stable minimal immersions with super-Euclidean volume growth},
\href{https://hexagonmath.org/pdf/2612.06992v1}{Hexagon 2612.06992v1} (2026), Theorem~1.1 and Section~1.3.
\end{thebibliography}
\end{document}